\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\GG}{\mathbb{G}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cH}{\mathcal{H}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cA}{\mathcal{A}}

\newcommand{\cI}{\mathcal{I}}
\newcommand{\Om}{\Omega^1}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\Fv}[1]{#1^{[p]}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\wt}[1]{\widetilde{#1}}
\newcommand{\mm}{\mathfrak{m}}
\newcommand{\nn}{\mathfrak{n}}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Alb}{Alb}

\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\trdeg}{tr.deg}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ann}{ann}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\Hilb}{Hilb}

\allowdisplaybreaks[2]
\hypersetup{pdftitle={Frobenius liftings, minimal rational curves and toric fibrations},
 pdfsubject={AI-generated candidate proof of the AWZ conjecture for independent review}}
\title[Frobenius liftings and minimal rational curves]{Frobenius liftings, minimal rational curves\\ and toric fibrations}
\author{zihan xiang}

\date{16 December 2026}
\begin{document}
\begin{abstract}
We present a proposed proof of the conjecture of Achinger, Witaszek
and Zdanowicz on smooth projective varieties with a lifting of
Frobenius modulo $p^2$. Principal parts control the inertia of fixed
covectors. For a minimal family on a rationally chain connected variety,
Euler extensions on intermediate Frobenius models give a dimension
bound without requiring separability of the tangent map. A successive
quotient construction for symmetric tensors provides the coordinate
splittings used in the two branches of the dimension induction.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:intro}
Let $k$ be an algebraically closed field of characteristic $p>0$.
A variety is an integral separated scheme of finite type. A smooth
$k$-variety $X$ is \emph{$F$-liftable} if it admits a flat lifting
$\wt X$ to $W_2(k)$ and an endomorphism $\wt F_X$ over the Witt
Frobenius reducing to the absolute Frobenius $F_X$.
Achinger, Witaszek and Zdanowicz predict that every smooth projective
$F$-liftable variety admits a connected finite \'etale Galois cover
whose Albanese morphism is a toric fibration
\cite[Conjecture~1]{AWZ1}. Our proposed conclusion also specifies that
the Albanese variety is ordinary. We use their definition of a toric
fibration. In particular, the bundle associated to a split torus torsor
by its action on a fixed toric variety gives such a fibration.

For homogeneous spaces the conjecture follows from \cite[Theorem~1]{AWZ1}.
The numerically trivial case follows from their logarithmic structure
theorem with empty boundary. The linked version of
\cite[Theorem~1]{AWZ2} treats surfaces and, under a boundedness
hypothesis, Fano threefolds in sufficiently large characteristic.
A free rational curve is a nonconstant morphism
$f:\PP^1\to X$ with $f^*T_X$ generated by global sections.

\begin{theorem}\label{thm:picard-one}
Suppose that $X$ is smooth, projective and $F$-liftable of dimension
$n\ge1$, with Picard number one. If $X$ is Fano, then $X\simeq\PP^n$.
Otherwise $K_X\equiv0$ and $X$ admits a connected finite \'etale Galois
cover by an ordinary abelian variety.
\end{theorem}

The argument in Section~\ref{sec:picard-one} removes the nefness
assumption on $T_X$ in the rank-one argument of
\cite[Proposition~6.3.2]{AWZ1}. It separates descent of a subspace from
descent of its individual vectors. The distinction matters even on
$\PP^1\times\PP^1$. For the coordinate lifting and the first ruling,
the trivial part of the cotangent bundle on a line comes from
$\operatorname{pr}_2^*\Omega^1_{\PP^1}$. The determinant of its divided
differential vanishes along the two coordinate fibres of the second
projection, both disjoint from a general line of the first ruling.

\subsection{The higher-rank reduction}
Write RCC for rationally chain connected. In the RCC case fix a
component of free curves of least positive degree for an ample
polarization. Let $C$ be its class, $d=-K_X\cdot C$, and $m$ the
number of positive summands in $f^*T_X$. Two-point bend and break gives
a proper swept locus of dimension $d-1$. The difficulty is to show
that this number is $m$ in positive characteristic.

We keep $d$ and $m$ separate until Section~\ref{sec:block-P}.
For the Picard torsor $P$ let $S$ denote the subring of its functions
of $C$-degree zero. The relative Euler calculation is designed to prove
\[
             \trdeg_{\Frac S} k(P) \le d.
\]
The reverse inequality uses the swept locus and one dimension for
scaling. Equality identifies a proper generic fibre. Its cotangent
bundle then recovers the missing lower bound on $m$.

\begin{remark}[Why degree divisibility matters]\label{rem:cusp}
In the argument with a cuspidal plane cubic $D$ in
\cite[\S2.2.2 of the linked preprint]{Keb02}, one must check the dependence of
$\OO_D(a y)$ on the smooth point $y$. Fixing $y_0$ identifies the
degree-zero difference with $a[y-y_0]$ in
$\Pic^0(D)\simeq\GG_a$. Indeed, on the normalization the quotient of
local unit groups at the cusp records the linear coefficient modulo
the conductor $(t^2)$. Multiplying by $a$ kills this group if $p\mid a$.
For example, on the cubic parametrized by $[s^3:s^2t:t^3]$ in
characteristic three the hyperplane $t^3=0$ cuts out three times a
smooth point, hence $\OO_D(1)\simeq\OO_D(3y)$ for every smooth $y$.
This observation limits that argument. It does not by itself disprove
a tangent-map theorem for minimal free curves on a smooth variety.
\end{remark}

\subsection{Statement and organization of the proposed proof}
\begin{theorem}[Proposed main result]\label{thm:awz-general}
Let $X$ be a smooth projective $F$-liftable variety over an
algebraically closed field of characteristic $p>0$. There exists a
connected finite \'etale Galois cover $Y\to X$ such that $\Alb(Y)$ is
ordinary and the Albanese morphism of $Y$ is a toric fibration.
\end{theorem}

We organize the proof as strong induction on the dimension, with the
ground field allowed to vary. Sections~\ref{sec:picard-one}--\ref{sec:block-V}
do not use the induction hypothesis. The tower in
Section~\ref{sec:blocks-FJQ} is constructed by increasing height.
The right inverses in Lemma~\ref{lem:tensor-split} are constructed by
decreasing rank of the tensor space. These are separate arguments.
The dimension induction enters in Section~\ref{sec:block-W} for
the coordinate slice and Section~\ref{sec:blocks-AC} for the fibres
of the rational chain quotient.

\section{Principal parts along nonfree divisors, covector descent, and \texorpdfstring{$\rho(X)=1$}{Picard rank one}}\label{sec:picard-one}

Throughout this section, $X$ denotes a smooth projective variety of dimension $n \ge 1$
over an algebraically closed field $k$ of characteristic $p > 0$, equipped with a fixed
Frobenius lifting $(\wt{X}, \wt{F}_X)$. Put $E := \Om_{X/k}$. Its divided differential is
the $\OO_X$-linear morphism
\begin{equation}\label{eq:xi-basic}
 \xi \colon F_X^* E \longrightarrow E, \qquad \xi\big(\Fv{(dz)}\big) = z^{p-1}\,dz + dh_z,
\end{equation}
where $\Fv{v} := 1 \otimes v \in F_X^* E$ (so $\Fv{(av)} = a^p \Fv{v}$ for $a \in \OO_X$)
and $\wt{F}_X^*\wt{z} = \wt{z}^{\,p} + p\wt{h}_z$ for any local lift $\wt{z} \in
\OO_{\wt{X}}$ of $z \in \OO_X$. By \cite[Proposition~3.2.1]{AWZ1}, $\xi$ is injective and
its adjoint $\Om_X\to F_{X*}Z^1_X$ splits the Cartier operator, and $\det(\xi) \in H^0(X,
\omega_X^{\otimes(1-p)})$ corresponds to a global Frobenius splitting $\sigma_X \colon
F_{X*}\OO_X \to \OO_X$. Consequently, the zero divisor $R := \Div(\det \xi)$ is effective
and satisfies
\begin{equation}\label{eq:R-bound}
 R \sim -(p - 1)K_X, \qquad \ord_D(R) \le p - 1 \quad \text{for every prime divisor } D \subset X.
\end{equation}
Indeed, if $\det \xi$ were divisible by $t^p$ for a local uniformizer $t$ of $D$, then
$\sigma_X(F_{X*}\OO_X) \subseteq (t)$ by Frobenius linearity, contradicting $\sigma_X(1) =
1$. Set $U := X \setminus \supp(R)$, the dense open subscheme on which $\xi$ is an
isomorphism.

For each integer $0 \le m < p$, consider the $\OO_X$-linear jet map
\[
 J_m \colon F_X^* E \longrightarrow \cP^m_X(E), \qquad J_m(\Fv{v}) := j^m\big(\xi(\Fv{v})\big),
\]
where $\cP^m_X(E) = p_{1*}\big(p_2^* E \otimes \OO_{X \times X} / \cI_\Delta^{m+1}\big)$
is the bundle of $m$-jets of $E$ using the first projection for the $\OO_X$-module
structure. This map is $\OO_X$-linear precisely because $m < p$: for $a \in \OO_X$, $1
\otimes a^p - a^p \otimes 1 = (1 \otimes a - a \otimes 1)^p \in \cI_\Delta^p \subseteq
\cI_\Delta^{m+1}$. Using jets on the ambient variety $X$ (before restricting to curves)
provides the exact sequences
\begin{equation}\label{eq:jet-seq}
 0 \longrightarrow \Sym^m(E) \otimes_{\OO_X} E \longrightarrow \cP^m_X(E) \longrightarrow
\cP^{m-1}_X(E) \longrightarrow 0 \qquad (1 \le m < p),
\end{equation}
identifying leading symbols with homogeneous Taylor terms in the displacement of the second point from the first.

\subsection{The leading symbol on a nonfree curve}
\begin{lemma}\label{lem:jet}
Let $f \colon \PP^1 \to X$ be a nonfree morphism, so the largest degree occurring in the
Grothendieck splitting of $f^* E = f^* \Om_X$ is $a > 0$, and write $L \simeq
\OO_{\PP^1}(a)^{\oplus s} \subseteq f^* E$ ($s \ge 1$) for the full summand of degree $a$.
Then
\[
 (f^* J_{p-2})(F_{\PP^1}^* L) = 0 \qquad \text{and} \qquad (f^* J_{p-1})(F_{\PP^1}^* L)
\subseteq \Sym^{p-1}(L) \otimes_{\OO_{\PP^1}} L.
\]
When $s = 1$, at each closed point of $\PP^1$ and for any generator $v$ of the fiber of
$L$, the symbol $(f^* J_{p-1})(\Fv{v})$ equals $v^{p-1} \otimes v$.
\end{lemma}

\begin{proof}
Every summand of $F_{\PP^1}^* L \simeq \OO_{\PP^1}(pa)^{\oplus s}$ has degree $pa$,
whereas the maximal degree of any summand of $\Sym^m(f^* E) \otimes f^* E$ is $(m + 1)a$.
Starting with $J_0 = \xi$ ($m = 0$, maximal degree $a < pa$) and inducting on $m$ via
\eqref{eq:jet-seq}, we see that $f^* J_m$ vanishes on $F_{\PP^1}^* L$ for all $0 \le m \le
p - 2$ (for $p = 2$, this says $(f^* \xi)(F_{\PP^1}^* L) = 0$), and at $m = p - 1$ its
image lands inside the unique summand of degree $pa$ in $\Sym^{p-1}(f^* E) \otimes f^* E$,
which is $\Sym^{p-1}(L) \otimes L$. When $s = 1$, choose local parameters $z_1, \ldots,
z_n$ on $X$ centered at $f(t_0)$ with $dz_1|_{f(t_0)} = v$; by \eqref{eq:xi-basic},
$\xi(\Fv{(dz_1)}) = z_1^{p-1}\,dz_1 + dh_{z_1}$, and the homogeneous degree-$(p-1)$ Taylor
coefficient of $z_1^{p-1}\,dz_1$ in any exact form $dh_{z_1}$ is $\frac{\partial}{\partial
z_1}(c z_1^p)\,dz_1 = 0$ in characteristic $p$, giving symbol $v^{p-1} \otimes v$.
\end{proof}

\begin{prop}\label{prop:div-log}
Suppose a prime divisor $D \subset X$ contains a dense set of closed points lying on
images of nonfree morphisms $\PP^1 \to X$. Then $\ord_D(R) = p - 1$, and on a dense open
neighborhood $W_D \subseteq X$ of the generic point of $D$ (with $D \cap W_D$ smooth),
$\xi$ induces an isomorphism
\[
 \xi_{\log} \colon F_{W_D}^* \Om_{W_D}(\log(D \cap W_D)) \xrightarrow{\ \sim\ } \Om_{W_D}(\log(D \cap W_D)).
\]
Consequently, inertia at $D$ acts trivially on the finite-dimensional $\FF_p$-vector space
of $\xi$-fixed covectors at a geometric generic point of $X$.
\end{prop}

\begin{proof}
At any point $x \in D(k)$ lying on a nonfree curve $f \colon \PP^1 \to X$ as in
Lemma~\ref{lem:jet}, choose a local frame of $E$ near $x$ whose first $s$ basis sections
evaluate at $x$ to a basis of $L_{t_0} \subseteq E_x$. By Lemma~\ref{lem:jet}, the $0$-
through $(p-2)$-jets of the first $s$ columns of $\xi$ in the corresponding
Frobenius-pullback frame vanish at $x$, so those $s$ columns lie in $\mm_{X, x}^{p-1} E_x$
and $\det \xi \in \mm_{X, x}^{s(p-1)}$. On the dense smooth open of $D$ avoiding all other
prime components of $R$, we have $\det \xi = (\text{unit}) \cdot t^{\ord_D(R)}$ for a
local equation $t$ of $D$, so $s(p - 1) \le \ord_D(R)$. Combined with \eqref{eq:R-bound},
this forces $s = 1$ at all such dense points and $\ord_D(R) = p - 1$. The same column
estimate shows $\dim_k \ker J_{p-2}(x) \le 1$ there; shrinking to a smooth open
neighborhood of the generic point of $D$, $\ker(J_{p-2}|_D) \subseteq (F_X^* E)|_D$ is a
line subbundle $\mathcal{A}$.

To see that $\mathcal{A}$ descends along Frobenius on $D$, contract the first tensor
factor of $J_{p-1}(\mathcal{A}) \subseteq (\Sym^{p-1}(E) \otimes E)|_D$ against
$(\Sym^{p-1}(E)|_D)^\vee$. At each point of our dense set on $D$, Lemma~\ref{lem:jet} ($s
= 1$) shows that the image of this contraction is the $1$-dimensional line $k \cdot v
\subset E_x$. Hence the contraction has generic rank $1$ on $D$ and defines a line
subbundle $\mathcal{B} \subseteq E|_D$ on a dense open of $D$. Since $\Fv{\mathcal{B}} =
F_D^* \mathcal{B} \subseteq (F_X^* E)|_D$ agrees with $\mathcal{A}$ on a dense set of
points of $D$, separatedness of $\PP((F_X^* E)|_D)$ yields $\mathcal{A} = F_D^*
\mathcal{B}$ and $J_{p-1}(\mathcal{A}) \subseteq \Sym^{p-1}(\mathcal{B}) \otimes
\mathcal{B}$ generically along $D$.

Choose a local uniformizer $t$ of $D$ and a local section $\beta$ of $E$ restricting on
$D$ to a generator of $\mathcal{B}$. Put $\alpha := \xi(\Fv{\beta})$. Since
$J_{p-2}(\Fv{\beta})|_D = 0$, $\alpha$ is divisible by $t^{p-1}$ (if $\alpha = t^b
\gamma_0$ with $0 \le b \le p - 2$ and $\gamma_0|_D \neq 0$, then at general closed points
of $D$ the degree-$b$ Taylor term $(dt)^b \otimes \gamma_0|_D$ would be nonzero,
contradicting $J_b(\Fv{\beta})|_D = 0$). Writing $\alpha = t^{p-1}\gamma$, its $(p-1)$-jet
along $D$ has leading symbol $(dt|_D)^{p-1} \otimes \gamma|_D \neq 0$ (as $\ord_D(\det
\xi) = p - 1$ prevents $t^p \mid \alpha$). Comparing $(dt|_D)^{p-1} \otimes \gamma|_D$
with $\Sym^{p-1}(\mathcal{B}) \otimes \mathcal{B}$ forces $\mathcal{B} = \OO_D \cdot
(dt|_D)$ and $\gamma|_D \in \mathcal{B}$. Writing $dt = u \beta + t \lambda$ with $u \in
\OO_{X, D}^\times$ and $\lambda \in E_D$, $\OO_X$-linearity of $\xi$ gives $\xi(\Fv{(dt)})
= u^p t^{p-1}\gamma + t^p \xi(\Fv{\lambda})$, so
\begin{equation}\label{eq:xi-dt}
 \xi\big(\Fv{(dt)}\big) \in t^{p-1} \OO_{X, D}\,dt + t^p E_D.
\end{equation}
Dividing by $t^p$ (as $\Fv{(dt/t)} = t^{-p}\Fv{(dt)}$) shows that $\xi$ preserves the
logarithmic lattice $\Om_X(\log D)$ near the generic point of $D$, where its determinant
$t^{-(p-1)} \det \xi$ is a unit since $\ord_D(R) = p - 1$.

Finally, for any vector bundle $\mathcal{L}$ of rank $n$ over a scheme $S$ equipped with
an isomorphism $M \colon F_S^* \mathcal{L} \xrightarrow{\sim} \mathcal{L}$, the
fixed-vector equations $v_i = \sum_j M_{ij} v_j^p$ (equivalently $v_i^p = \sum_j
(M^{-1})_{ij} v_j$) define a finite \'{e}tale $S$-scheme (finite and finitely presented
with invertible Jacobian $-\mathrm{Id}_n$). Applying this to $\mathcal{L} =
\Om_{W_D}(\log(D \cap W_D))$ over $\OO_{X, D}$ extends the geometric generic $\xi$-fixed
covector space across $D$ without ramification.
\end{proof}

\subsection{Evaluation and descent}
Assume $X$ contains at least one nonconstant free rational curve, fix an ample divisor $H$
on $X$, and let $d_H > 0$ be the minimum of $H \cdot f_*[\PP^1]$ over all nonconstant free
morphisms $f \colon \PP^1 \to X$. Any free morphism $f \colon \PP^1 \to X$ achieving $H
\cdot f_*[\PP^1] = d_H$ is birational onto its image: by L\"uroth's theorem the
normalization of $f(\PP^1)$ is $\PP^1$, and any finite morphism $\PP^1 \to \PP^1$ of
degree $e > 1$ multiplies all splitting degrees by $e$, so the normalization map into $X$
would still be free and would have smaller $H$-degree. Let $Z_{\mathrm{nf}} \subseteq X$
be the closure of the union of images of all nonfree morphisms $\PP^1 \to X$ of positive
$H$-degree at most $d_H$. By \cite[Lemma~6.2.1(a)]{AWZ1}, $Z_{\mathrm{nf}} \subseteq X
\setminus U$, and deleting other irreducible components shows that every divisorial
component $D$ of $Z_{\mathrm{nf}}$ satisfies the hypothesis of
Proposition~\ref{prop:div-log}. Set $X_0 := X \setminus Z_{\mathrm{nf}} \supseteq U$.

\begin{lemma}\label{lem:eval}
Over $X_0$, the evaluation morphism $\mathrm{ev} \colon \overline{\cM}_{0, 1}(X,
d_H)|_{X_0} \to X_0$ from the stack of $1$-pointed genus-zero stable maps of $H$-degree
$d_H$ is representable by a smooth proper algebraic space over $X_0$, and every geometric
point over $X_0$ has smooth irreducible source $\PP^1$ with free map birational onto its
image.
\end{lemma}

\begin{proof}
Replacing $H$ by a very ample multiple scales $d_H$ by the same factor without changing
the locus. Properness over $X_0$ holds in arbitrary characteristic by the stable-map
compactification of Abramovich and Oort \cite[Theorem~2.8 and \S 2.5]{AO01}. Take any
geometric point $(C_0, z_0, f_0)$ over $x \in X_0$. Following any contracted tree from
$z_0$ to a first nonconstant component $C_1 \simeq \PP^1$ passing through $x \in X_0$, the
restriction $f_0|_{C_1}$ cannot be nonfree (by definition of $X_0 = X \setminus
Z_{\mathrm{nf}}$), so $f_0|_{C_1}$ is free and therefore consumes the entire minimal
$H$-degree $d_H$. Hence $C_1$ is the unique nonconstant component, and stability with only
one marked point forbids any contracted rational twig, proving $C_0 = C_1 \simeq \PP^1$
with $f_0$ free and birational onto its image.

Because $f_0 \colon \PP^1 \to f_0(\PP^1)$ is birational (an isomorphism over a dense open
of its image), its scheme-theoretic automorphism stabilizer fixing $z_0$ is trivial
(including infinitesimally). Thus near $(C_0, z_0, f_0)$, the stack is the free quotient
of the scheme of $1$-pointed parameterized morphisms by the connected smooth group
$\Aut(\PP^1, z_0)$, hence an algebraic space. Since $f_0$ is free, $H^1(\PP^1, f_0^*
T_X(-z_0)) = 0$, so evaluation on parameterized $1$-pointed maps—and therefore on the
quotient—is smooth over $X_0$.
\end{proof}

Fix an irreducible component of the space of $H$-degree-$d_H$ free morphisms meeting $U$,
and let $\mathrm{ev} \colon V \to X_0$ be the corresponding component of $1$-pointed maps
in Lemma~\ref{lem:eval}; write $C := f_*[\PP^1]$ for its curve class. Note that $V$ is
smooth, integral, and proper over $X_0$, dominating $X_0$ (its image in $X_0$ is nonempty,
open by smoothness, and closed by properness). By \cite[Proposition~6.2.2]{AWZ1}, $r :=
h^0(\PP^1, f^* \Om_X)$ is constant across all members $f$ meeting $U$. We now formulate a
general fixed-plane descent criterion on big open subsets of $X$, which will serve both
right away for $\Om_X$ and in Section~\ref{sec:block-P} for relative Euler extensions.

\begin{prop}[Unified fixed-plane criterion]\label{prop:unified-plane}
 Assume $\pi_1^{\et}(X) = 1$. Let $X^\circ \subseteq X$ be an open subscheme with
$\codim_X(X \setminus X^\circ) \ge 2$, and let $\cE$ be a vector bundle of rank $N$ on
$X^\circ$ equipped with an $\OO_{X^\circ}$-linear map $\xi_\cE \colon F_{X^\circ}^* \cE
\to \cE$ that is generically an isomorphism. Put $R_\cE := \overline{\Div_{X^\circ}(\det
\xi_\cE)}$ on $X$. Assume:
\begin{enumerate}[(i)]
 \item for a general member $f \colon \PP^1 \to X$ of $V$ (which lies inside $X^\circ$ and
meets $X^\circ \setminus \supp(R_\cE)$), every summand in the Grothendieck splitting of
$f^* \cE$ has degree $\le 0$, with trivial summand of rank $s := h^0(\PP^1, f^* \cE)$;
 \item every prime component $D$ of $R_\cE$ satisfies $D \cdot C > 0$; and
 \item at the generic point of every divisorial component $D$ of $X \setminus X_0$, there
exists an $\OO_{X, D}$-lattice $\cE_{\log, D} \subset \cE \otimes_{\OO_{X^\circ}} k(X)$
preserved by $\xi_\cE$ on which $\xi_\cE \colon F^* \cE_{\log, D} \xrightarrow{\sim}
\cE_{\log, D}$ is an isomorphism.
\end{enumerate}
Then the space of global $\xi_\cE$-fixed sections $H^0(X^\circ, \cE)^{\xi_\cE}$ has
$\FF_p$-dimension $s$, and $H^0(X^\circ, \cE)^{\xi_\cE} \otimes_{\FF_p} \OO_{X^\circ}$
generates a rank-$s$ subbundle $\cW_\cE \subseteq \cE$ over a big open $X_1 \subseteq
X^\circ$ ($\codim_X(X \setminus X_1) \ge 2$) restricting along general $f$ in $V$ to
$\im(H^0(\PP^1, f^* \cE) \otimes \OO_{\PP^1} \to f^* \cE)$.
\end{prop}

\begin{proof}
Let $K = k(X)$, choose a geometric generic point $\bar{\eta}$ of $X$, and set
$\cH_{\bar{\eta}}(\cE) := \{v \in \cE_{\bar{\eta}} : \xi_\cE(\Fv{v}) = v\}$, an
$N$-dimensional $\FF_p$-vector space spanning $\cE_{\bar{\eta}}$ over $\overline{K}$.
Because $V \to X_0$ is smooth, every connected component of the geometric generic fiber
$V_{\bar{\eta}}$ is smooth and hence irreducible. In $V_{\bar{\eta}}$, the curves $f$
avoiding the codimension-$\ge 2$ locus $X \setminus X^\circ$ (recall that evaluation on
parameterized $1$-pointed free curves is smooth, so the preimage of $X \setminus X^\circ$
has codimension $\ge 2$ and forgetting the mark loses at most $1$ in codimension) and
meeting the dense open $X^\circ \setminus \supp(R_\cE)$ form a dense open subset
$V_{\bar{\eta}}^\circ \subseteq V_{\bar{\eta}}$. Shrink this open further so that the
splitting has its generic type. This is possible on every component since the Galois group
permutes the components transitively. By cohomology and base change, evaluation of
sections at the mark defines a morphism to $\Gr_s(\cE_{\bar\eta})$. Its image consists of
$\xi_\cE$-stable planes. Indeed Frobenius pulls the constant summand to itself and no map
from this summand to a negative summand is nonzero. The induced map on the constant
summand is invertible at the mark. In a fixed basis the stable planes are defined over
$\FF_p$, so they form a finite set. The morphism is constant on each irreducible component
of the open. This gives a Galois-equivariant map
\begin{equation}\label{eq:galois-planes}
 \pi_0(V_{\bar{\eta}}) \longrightarrow \Gr_s\big(\cH_{\bar{\eta}}(\cE)\big)(\FF_p).
\end{equation}

Let $S_0$ be the image of \eqref{eq:galois-planes}. For every prime divisor $D$ of $X$
meeting $X_0$, Stein factorization of the smooth proper morphism $V \to X_0$ is finite
\'{e}tale \cite[Exp.~X, Proposition~1.2]{SGA1}, so inertia at $D$ acts trivially on the
source $\pi_0(V_{\bar{\eta}})$. For every remaining prime divisor $D \subseteq X \setminus
X_0$, hypothesis (iii) makes inertia at $D$ act trivially on $\cH_{\bar{\eta}}(\cE)$ and
hence on the target of \eqref{eq:galois-planes}. Thus inertia acts trivially on $S_0$ at
\emph{every} prime divisor of $X$. By Zariski--Nagata purity of the branch locus on the
smooth variety $X$ and $\pi_1^{\et}(X) = 1$, the $\Gal(K^{\mathrm{sep}} / K)$-action on
$S_0$ is trivial. Since $\Gal(K^{\mathrm{sep}} / K)$ acts transitively on
$\pi_0(V_{\bar{\eta}})$, $S_0$ consists of a single $\FF_p$-subspace, whose $K$-span
descends by Galois descent to an $s$-dimensional subspace $W_K \subseteq \cE_K$.

Let $\cW_\cE := \cE \cap W_K \subseteq \cE$ be its saturation on $X^\circ$; it is
preserved by $\xi_\cE$ (since $\cE / \cW_\cE$ is torsion-free) and is a subbundle on an
open $X_1 \subseteq X^\circ$ with $\codim_X(X \setminus X_1) \ge 2$. As before, general
members $f$ of $V$ lie inside $X_1$, where $f^* \cW_\cE$ and $\im(H^0(\PP^1, f^* \cE)
\otimes \OO_{\PP^1} \to f^* \cE)$ agree generically and hence everywhere on $\PP^1$ by
separatedness of the relative Grassmannian. Taking determinants in adapted local frames on
$X_1$ and extending across $\codim \ge 2$ shows that $R_{\cW_\cE} :=
\overline{\Div_{X_1}(\det(\xi_\cE|_{\cW_\cE}))}$ satisfies $0 \le R_{\cW_\cE} \le R_\cE$
and $R_{\cW_\cE} \sim -(p - 1)c_1(\cW_\cE)$. Since $f^* \cW_\cE \simeq \OO_{\PP^1}^{\oplus
s}$ for general $f$ covering $X$, we have $R_{\cW_\cE} \cdot C = 0$. By hypothesis (ii),
every prime component of $R_\cE$ has strictly positive intersection with $C$, forcing
$R_{\cW_\cE} = 0$. Therefore $\xi_\cE|_{\cW_\cE} \colon F_{X_1}^* \cW_\cE
\xrightarrow{\sim} \cW_\cE$ is an isomorphism everywhere on $X_1$, its fixed sections form
a rank-$s$ finite \'{e}tale $\FF_p$-local system on $X_1$, and purity ($\pi_1^{\et}(X_1) =
\pi_1^{\et}(X) = 1$) trivializes this local system globally on $X_1$ (and hence in
$H^0(X^\circ, \cE)^{\xi_\cE}$ by reflexivity of $\cE$). Conversely a global fixed vector
restricts to the trivial part on every general curve. Evaluation at the generic point
therefore bounds the dimension by $s$.
\end{proof}

\begin{cor}\label{cor:desc-cotangent}
In the setting of Lemma~\ref{lem:eval} (without assuming hypothesis (ii) of
Proposition~\ref{prop:unified-plane}), there exists a finite \'{e}tale cover of $X$ over
which, for each chosen component of the lifted family, the
trivial subbundle along its general curve comes from a corresponding
$\xi$-invariant saturated subsheaf
of the cotangent bundle. When $\pi_1^{\et}(X) = 1$, there exists a saturated subsheaf $\cW
\subseteq \Om_X$ of rank $r = h^0(\PP^1, f^* \Om_X)$ (a subbundle on $X_1 \subseteq X$
with $\codim_X(X \setminus X_1) \ge 2$) satisfying $\xi(F_X^* \cW) \subseteq \cW$, $f^*
\cW = \im(H^0(\PP^1, f^* \Om_X) \otimes \OO_{\PP^1} \to f^* \Om_X)$ for general $f$ in
$V$, and $0 \le R_\cW \le R$ with $R_\cW \cdot C = 0$.
\end{cor}

\begin{proof}
Take $X^\circ = X$ and $\cE = \Om_X$. Hypothesis (i) holds because $f$ is free, and
hypothesis (iii) holds at every divisorial component of $X \setminus X_0$ by
Proposition~\ref{prop:div-log}. In the proof of Proposition~\ref{prop:unified-plane},
hypothesis (ii) was not used until the very last step trivializing $\cW_\cE^{\xi_\cE}$ via
$R_{\cW_\cE} = 0$: before that point, Zariski--Nagata purity already shows that the
permutation action of $\Gal(K^{\mathrm{sep}} / K)$ on $S_0$ cuts out a finite \'{e}tale
cover of $X$. Each plane then gives a saturated subsheaf on the
cover, agreeing with the trivial subbundle on general members of
the corresponding component. If $X$ is simply connected the image
is a singleton, and the determinant calculation gives
$0\le R_\cW\le R$ and $R_\cW\cdot C=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:picard-one}]
Assume $X$ is Fano with $\rho(X) = 1$, and put $H = -K_X$. By bend-and-break \cite[II,
Corollary~3.5.4.2]{Kol96} and \cite[Lemma~6.2.1(a)]{AWZ1}, a rational curve passes through
a general point of $U$ and every rational curve meeting $U$ is free. Choose any
minimal-$H$-degree free curve through a general point of $U$ and let $V \to X_0$ be its
dominating $1$-pointed component as in Lemma~\ref{lem:eval}. By \cite[Lemma~6.3.1]{AWZ1},
$\pi_1^{\et}(X) = 1$ and $H^0(X, \Om_X) = 0$. Corollary~\ref{cor:desc-cotangent} gives
$\cW \subseteq \Om_X$ of rank $r$ with $0 \le R_\cW \le R$ and $R_\cW \cdot C = 0$. Since
$\rho(X) = 1$, every nonzero effective divisor on $X$ is ample and has strictly positive
intersection with $C$; thus $R_\cW = 0$ (equivalently, hypothesis (ii) of
Proposition~\ref{prop:unified-plane} holds if $R \neq 0$, and $R = 0$ is impossible on a
Fano variety). By the final step of Proposition~\ref{prop:unified-plane}, $\dim_{\FF_p}
H^0(X_1, \Om_{X_1})^\xi = r$; since $H^0(X_1, \Om_{X_1}) = H^0(X, \Om_X) = 0$ by
reflexivity ($\codim(X \setminus X_1) \ge 2$), we obtain $r = 0$. Repeating this argument
for each of the finitely many minimal components and using constancy of $r$ on members
meeting $U$, every minimal free curve through a general point of $X$ is very free, so
Mori's characterization \cite[Theorem~6.1.4]{AWZ1} yields $X \simeq \PP^n_k$.

In general, suppose $\rho(X) = \rk \operatorname{NS}(X) = 1$. If $R \neq 0$, then since
$\rho(X) = 1$ and $R \sim -(p-1)K_X$ is nonzero effective, $-K_X$ is ample, so $X$ is Fano
and the preceding argument gives $X \simeq \PP^n_k$. If $R = 0$, then $K_X \equiv 0$, so
\cite[Theorem~5.1.1]{AWZ1} gives a finite \'{e}tale cover by an ordinary abelian variety;
passing to a connected Galois closure $Y \to X$ (a connected finite \'{e}tale cover of an
ordinary abelian variety is again an ordinary abelian variety after choosing a base
point), $a_Y = \mathrm{id}_Y \colon Y \to \Alb(Y) = Y$ is a toric fibration of relative
dimension zero over an ordinary abelian variety.
\end{proof}

\subsection{Two auxiliary results independent of the induction}
The field calculation and the following descent lemma require no
rational curves, Picard-rank condition or induction hypothesis.
In the second lemma $U$ denotes the source of an arbitrary morphism.
\begin{lemma}\label{lem:relative-log}
Let $M/B$ be a finite extension of fields of characteristic $p$ with
$M^p\subset B$. Suppose that in a $p$-basis $x_1,\ldots,x_a$ over $B$
a form $\alpha=\sum a_j\,dx_j$ is closed and satisfies
$\partial_j^{p-1}a_j=-a_j^p$ for the dual derivations. Then
$\alpha=d_{M/B}\log g$ for $g\in M^\times$. These conditions hold
for a form fixed by a relative divided differential. When the ground
field is perfect and $B=M^p$ they also hold for a closed Cartier-fixed
form.
\end{lemma}
\begin{proof}
The operators $\partial_j-a_j$ on the $B$-space $M$ commute by
closedness. Their $p$-th powers are zero by the derivation formula
$(\partial_j-a_j)^p=\partial_j^p-\partial_j^{p-1}(a_j)-a_j^p$.
Successive kernels give a common nonzero solution $g$.
For a fixed form one has
$\alpha=\sum a_j^p(x_j^{p-1}dx_j+dh_j)$, which gives both identities
since $(p-1)!=-1$ in the field. For Cartier invariance the same
expression holds up to an exact form, by the Cartier formula.
\end{proof}

\begin{lemma}\label{lem:push-fiber}
Let $g:U\to S$ be a proper surjection of smooth varieties with
$g_*\OO_U=\OO_S$, and fix a Frobenius lifting of $U$. There are compatible
liftings of $g$ and Frobenius on $S$. Over a dense open of $S$ the map is
smooth with geometrically integral, $F$-liftable fibers.
If $g$ is smooth everywhere, the fiber assertion holds everywhere.
\end{lemma}
\begin{proof}
Push the Frobenius splitting of $U$ to $S$. Functoriality of the
canonical lift and its identification with the given lift of $U$
\cite[Theorems~2.4 and~2.7]{AWZ2} give $\wt g:\wt U\to\wt S$.
In the direct image of the sequence for reduction modulo $p$, the
connecting map $g_*\OO_U\to R^1g_*\OO_U$ is zero since sections lift
locally from $\wt S$. Comparing the two reduction sequences now gives
$\wt g_*\OO_{\wt U}=\OO_{\wt S}$. Thus pushing forward $\wt F_U$ defines
$\wt F_S$, and the divided differentials commute with pullback.

Where $\xi_S$ is invertible, take a finite \'etale cover carrying a
fixed frame. At the generic point the frame consists of logarithmic
differentials by Lemma~\ref{lem:relative-log}. No nonzero $\FF_p$-combination
pulls back to zero. Indeed, its logarithmic argument would acquire a
$p$th root, whereas $k(S)$ is relatively algebraically closed in
$k(U)$ by properness and the direct image hypothesis. This property
persists under finite separable extension, as follows. For a finite
Galois extension $E/k(S)$, the intersection $E\cap k(U)$ is $k(S)$,
so the compositum is a field with the same Galois group over $k(U)$.
The subfield of elements algebraic over $E$ in that compositum is
stable under this group. Its fixed field is $k(S)$, so its degree
over $k(S)$ is at most $[E:k(S)]$ and it equals $E$. The intermediate
separable extensions follow by taking invariants.
At any closed point a shortest dependence of the pulled-back forms,
normalized to have first coefficient one, has coefficients in $\FF_p$
by applying $\xi_U F^*$. A fixed form vanishing there belongs to every
power of the maximal ideal by iteration. This contradicts generic
independence. Thus $dg$ has full rank over this open. The fibers are
geometrically connected by Stein factorization. For completeness, take a geometric point $s$ with values in
an algebraically closed field $\Omega$. On a lifted affine chart
write $\delta(\wt a)=(\wt F_S^*\wt a-\wt a^p)/p\bmod p$. The map
\[
 \wt a\longmapsto \big(s(a),s(\delta(\wt a))\big)\in W_2(\Omega)
\]
in Witt coordinates is multiplicative and additive by the length-two
Witt identities. It extends the given Witt coefficient map and
commutes with Frobenius since
$\delta(\wt F_S^*\wt a)=\delta(\wt a)^p$. Thus the fibre lifts by
base change with its Frobenius. On the smooth locus the lifted
morphism is smooth by the fibre criterion for flat lifts, so the
resulting lifting is flat. Compare \cite[\S5]{AWZ2}.
\end{proof}

\section{Rationally chain connected varieties and the Picard torus torsor}\label{sec:block-R}

\begin{prop}\label{prop:rcc-top}
For a smooth projective $F$-liftable RCC variety $X$ one has
\[
 H^1(X,\OO_X)=0,\quad\chi(\OO_X)=1,\quad
 \pi_1^{\et}(X)=1,\quad \Pic(X)\simeq\ZZ^\rho,\quad H^0(X,\Om_X)=0 .
\]
\end{prop}
\begin{proof}
The determinant splitting makes $X$ Frobenius split. We invoke Li and
Liu \cite[Theorem~5.4]{LL26} for the Euler characteristic and triviality
of the \'etale and Nori fundamental groups. In particular there are no
nontrivial torsion line bundles, by the flat Kummer sequence. Frobenius
is bijective on $H^1(X,\OO_X)$ by splitting. Its fixed vectors span
over $k$ and vanish by Artin--Schreier and simple connectivity.
Thus the Picard scheme is discrete, and the theorem of the base gives
the assertion on $\Pic$. Finally the adjoint Cartier splitting on
global one-forms is an injection of spaces of the same dimension into
$H^0(X,F_* \Om_X)$. Hence all global forms are closed and Cartier is
bijective. A Cartier-fixed form is rationally $d\log h$ by the field
calculation in Lemma~\ref{lem:relative-log}. Regularity forces
$\Div(h)$ to be divisible by $p$. Torsion-freeness and properness then
make $h$ a $p$-th power. The fixed forms span, proving the last claim.
\end{proof}
From now through Section~\ref{sec:block-W}, assume $X$ is a smooth projective $F$-liftable
RCC variety of dimension $n \ge 1$. Since $X$ is RCC of positive dimension, a nonconstant
rational curve passes through a general point of $U = X \setminus \supp(R)$, and by
\cite[Lemma~6.2.1(a)]{AWZ1} every rational curve meeting $U$ is free. Fix an ample line
bundle $H$ on $X$, let $d_H > 0$ be the least $H$-degree of a nonconstant free morphism
$\PP^1 \to X$, and fix a dominating $1$-pointed component $\mathrm{ev} \colon V \to X_0$
as in Lemma~\ref{lem:eval}, of curve class $C := f_*[\PP^1]$. Set $r := h^0(\PP^1, f^*
\Om_X)$ (constant on all members meeting $U$), $m := n - r$ (the number of positive
summands in $f^* T_X$, with $1 \le m \le n$ since $df \colon \OO_{\PP^1}(2) \to f^* T_X$
is nonzero), $d := -K_X \cdot C$.
We write $R_X$ for the divisor previously denoted by $R$ whenever
there is a risk of confusion with the graded ring below.

\begin{prop}\label{prop:splitting-type}
For a general geometric point $x\in U$, each component of $V_x$
has dimension $d-2$, and its curves sweep out a closed irreducible
subvariety of dimension $d-1$. Moreover $m+1\le d\le n+1$.
\end{prop}
\begin{proof}
The dimension of the pointed fibre is
$h^0(f^*T_X(-z))-2=d-2$ by freeness and the action of
$\Aut(\PP^1,z)$. Its universal curve is proper. Over a second point
$y\ne x$ the evaluation has finite fibres. Otherwise there is a
complete curve of distinct images through two fixed points, since
each image has only finitely many choices of marks on its normalization.
One can see the contradiction directly on a ruled surface.
Take a complete curve in the two-point fibre with nonconstant image
in the parameter space, using a projective modification and
normalization if needed. The universal curve pulled back to its
normalization is a smooth ruled surface with two disjoint sections
contracted to $x$ and $y$. The surface maps onto a surface because
the curve images vary. The pullback of an ample divisor has positive
square, so both sections have negative square by the Hodge index
theorem. Their sum of self-intersections is zero: the difference of
two sections is numerically a multiple of the ruling fibre, and
they are disjoint. This contradiction proves finiteness without
a separability assumption.
Thus the swept locus has dimension $d-1\le n$.
The nonzero differential $T_{\PP^1}\to f^*T_X$ forces a summand of
degree at least two, so $d\ge m+1$.
\end{proof}
\subsection{The total coordinate ring}
We now construct and lift the universal Picard torus torsor $\pi \colon P \to X$. By
Proposition~\ref{prop:rcc-top}, choose a $\ZZ$-basis $L_1, \ldots, L_\rho$ of $\Lambda :=
\Pic(X) \simeq \ZZ^\rho$, and define the split torus $T := \Spec k[\Lambda] \simeq \GG_{m,
k}^\rho$ and the $T$-torsor
\[
 P := L_1^\times \times_X \cdots \times_X L_\rho^\times =
\underline{\Spec}_X\!\Big(\bigoplus_{L \in \Lambda} L\Big) \xrightarrow{\ \pi\ } X,
\]
where $L_j^\times = \underline{\Spec}_X(\bigoplus_{n \in \ZZ} L_j^{\otimes n})$ is the
$\GG_m$-torsor of nonzero covectors. Put $R := \Gamma(P, \OO_P) = \bigoplus_{L \in
\Lambda} H^0(X, L)$. Let $\lambda \colon \GG_m \to T$ be the cocharacter corresponding to
the intersection homomorphism $\Lambda \to \ZZ$, $L \mapsto L \cdot C$.

\begin{lemma}\label{lem:torsor-lift}
\begin{enumerate}[(a)]
 \item Each line bundle $L \in \Lambda$ admits a unique $W_2(k)$-lifting $\wt{L} \in
\Pic(\wt{X})$, satisfying $\wt{F}_X^*\wt{L} \simeq \wt{L}^{\otimes p}$, and the
restriction map $H^0(\wt{X}, \wt{L}) \to H^0(X, L)$ is surjective. Choosing compatible
isomorphisms $\wt{F}_X^*\wt{L}_j \simeq \wt{L}_j^{\otimes p}$ ($1 \le j \le \rho$) defines
a $W_2(k)$-flat $T_{W_2(k)}$-torsor $\wt{\pi} \colon \wt{P} \to \wt{X}$ lifting $P$ and a
Frobenius lifting $\wt{F}_P \colon \wt{P} \to \wt{P}$ covering $\wt{F}_X$ with
$\wt{F}_P^*(\wt{R}_L) \subseteq \wt{R}_{pL}$.
 \item $P$ is smooth and quasi-affine over $k$, $\Pic(P) = 0$, $\Gamma(P, \OO_P^\times) =
k^\times$, and $R = \Gamma(P, \OO_P)$ is a $\Lambda$-graded unique factorization domain
(without assuming $R$ is Noetherian).

 \item Put $E_P=(\pi_*\Om_P)^T$. For a general $f$ write $c$ for
 the rank of the connecting map $k^\rho\to H^1(f^*\Om_X)$ for the
 Atiyah extension. Then $f^*E_P$ has nonpositive splitting degrees,
 with exactly $m+c$ negative summands, and
 \[
                 h^1(f^*E_P)=d-m-c.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}

(a) The obstruction to lifting a line bundle belongs to $H^2(X,\OO_X)$.
Its Frobenius pullback is the obstruction for its $p$-th power, hence
zero by additivity. Frobenius acts injectively by splitting. Uniqueness
up to isomorphism follows from $H^1(X,\OO_X)=0$, and gives the required
isomorphisms with $p$-th powers, normalized to reduce to the usual ones.
The obstruction for a section of $L$ maps under
$H^1(X,L)\hookrightarrow H^1(X,L^p)$ to zero, since the local $p$-th
powers of arbitrary lifts already glue modulo $p^2$. The injection
again follows from splitting. Taking the relative spectrum for the
chosen basis now gives the asserted torsor and endomorphism.

(b) Let $H_{\mathrm{va}} \in \Lambda$ be very ample and base-point-free. For every $0 \neq
s \in H^0(X, H_{\mathrm{va}}) = R_{H_{\mathrm{va}}}$, $D_X(s) \subseteq X$ is affine and
$\pi \colon P \to X$ is affine, so $P_s := \pi^{-1}(D_X(s))$ is affine with $\Gamma(P_s,
\OO_P) = R[s^{-1}]$ (localization commutes with global sections on quasi-compact separated
schemes). Since $X = \bigcup_s D_X(s)$, $P = \bigcup_s P_s$ is covered by principal open
affines $D_{\Spec R}(s)$ and hence embeds as a quasi-compact open subscheme $P \subseteq
\Spec R$ (so $P$ is quasi-affine). Any divisor on $P$ is principal over the
generic fibre, a split torus. Subtracting that principal divisor
leaves only pullbacks of base divisors, since the fibres are integral
and the torsor is locally trivial. All such classes vanish on $P$.
A unit on each local product chart is a base unit times a Laurent
monomial of a single weight. The weights agree on overlaps and the
coefficients give a nowhere vanishing section of the corresponding
line bundle on $X$. Thus the weight is zero and properness gives
$\Gamma(P,\OO_P^\times)=k^\times$. Because $P$ is smooth (hence locally factorial) with $\Pic(P) = 0$, every
prime divisor $D \subset P$ is principal on $P$: $D = \Div_P(p_D)$ for $p_D \in R$ unique
up to $k^\times$. For any $0 \neq a \in R$, $\Div_P(a) = \sum_{i=1}^k n_i D_i$ ($n_i \ge
1$) has $a / \prod_{i=1}^k p_{D_i}^{n_i} \in \Gamma(P, \OO_P^\times) = k^\times$, proving
unique factorization in $R$.

(c) The sequence $0\to f^*\Om_X\to f^*E_P\to\OO^\rho\to0$
excludes positive sublines. Its long exact sequence gives
$h^0=n-m+\rho-c$ and $h^1=d-m-c$. We do not identify $c$
with the rank of the degrees modulo $p$. The map on $H^1$
induced by $df$ need not yet be an isomorphism.
\end{proof}

Because every rational curve on $X$ meeting $U$ is free and every effective divisor $D_X
\subset X$ moves or pairs nonnegatively with free curves covering $X$, every nonzero
homogeneous element $a \in R_L$ satisfies $L \cdot C \ge 0$. Consequently, the
$C$-degree-zero subring
\[
 S := \bigoplus_{L \in \Lambda,\ L \cdot C = 0} R_L \subseteq R
\]
is \emph{factorially closed} in the UFD $R$ (any factor in $R$ of a nonzero element of $S$
is a sum of homogeneous components whose minimal and maximal $C$-degrees must both equal
$0$, hence lies in $S$), so $S$ is itself a UFD. Set $L_0 := \Frac(S) \subseteq K :=
\Frac(R) = k(P)$, choose an algebraic closure $\overline{L_0}$ of $L_0$, and define the
geometric generic fiber scheme
\[
 G := P \times_{\Spec S} \Spec \overline{L_0}.
\]
\subsection{First integrals and the geometric generic fibre}
\begin{prop}\label{prop:generic-fiber-G}
The following statements hold, allowing extension to a fixed algebraically closed
overfield $\Omega$ of $K$ in (b) and (c).
\begin{enumerate}[(a)]
 \item Every element of $L_0$ is constant along the affine lifts $\hat{f} \colon W :=
\AAf^2_k \setminus \{0\} \to P$ of general curves in $V$; the field extension $K / L_0$ is
regular (separable with $L_0$ relatively algebraically closed), and $G$ is a smooth,
integral, quasi-affine scheme of finite type over $\overline{L_0}$.
 \item Reversible finite chains of lifted minimal free curves from a geometric generic
point of $P$ sweep out a unique maximal-dimension irreducible closed subset of $G_\Omega$, which
coincides with all of $G_\Omega$.
 \item $\Gamma(G_\Omega, \OO_{G_\Omega}^\times) = \Omega^\times$, and there exists an
integer $a \ge 0$ such that $p^a \cdot \Pic(G_\Omega)[p^\infty] = 0$.
\end{enumerate}
\end{prop}

\begin{proof}
(a) On an affine chart $\Spec A\subset P$ the generic fibre has ring
$L_0 A\subset K$, of finite type over $L_0$ since $A$ is of finite
type over $k$. Quasi-affineness follows by pulling back the open
immersion into $\Spec R$. Put $W=\AAf^2\setminus\{0\}$. Trivializations
$f^*L_j\simeq\OO(L_j\cdot C)$ give a $\lambda$-equivariant lift
$\hat f:W\to P$. Let $B$ parameterize free parametrizations in the
chosen component together with these choices. It is a smooth torus
torsor over the space of parametrizations. Both endpoints of
$B\times W\times W\rightrightarrows P$ are smooth as maps separately,
by free evaluation and translation in $T$. Elements of $S$ restrict
to constants, since regular functions on $W$ are polynomials.

Conversely write a nonzero rational first integral as $u/v$ with
coprime $u,v\in R$. Their common zero locus has codimension at least
two. Smooth evaluation and the fibre dimension bound show that on
a general $W$ they have no common curve of zeros. Two proportional
nonzero polynomials with this property are constants. Applying all
general $T$-translates separates the characters, so each homogeneous
component of $u,v$ has $C$-degree zero. Thus the first integrals form
exactly $L_0$.

If a list of $L_0^p$-independent elements of $L_0$ becomes dependent
over $K^p$, take a minimal such sublist and normalize the first
coefficient to one. Each proper sublist remains independent over
the $p$-th powers of the function field of the arrow space by
separability of each endpoint map. Subtracting the two pullbacks
of the relation therefore identifies their coefficients. Their
$p$-th roots are first integrals, a contradiction. This proves
separability. An element algebraic over $L_0$ is constant on the
general integral $W$ and so belongs to $L_0$. This proves regularity.

Set $b_0=\trdeg_k L_0$. The graded lift preserves $\wt S$, the
sum of the lifted pieces of degree zero, and hence its rational
localization $\wt L_0$. Its divided differential is invertible over
$L_0$ by separability and injectivity on $K$. Take a fixed frame of
$\Om_{L_0/k}$ after a finite separable extension. Its images in the
pullback of $\Om_{P/k}$ on the generic fibre are regular. A shortest
normalized relation in any residue field has coefficients in $\FF_p$,
by applying the semilinear map and subtracting. The resulting fixed
section lies in every power of the maximal ideal by iteration, hence
is zero in the local ring, contrary to generic independence. Thus
the base differentials give a subbundle everywhere. The geometric
fibre is integral and its cotangent sheaf has constant rank
$n+\rho-b_0=\dim G$, proving smoothness.

(b) Work throughout over an algebraically closed overfield $\Omega$
of $K$, and denote the resulting fibre again by $G$. Start at the
tautological point and take all finite chains of the above arrows.
Forgetting the last step is smooth. In each component we may move the
last endpoint back to the preceding one by varying the last $W$
coordinate. Thus each endpoint closure contains the starting point.
Take a component with endpoint closure $Z$ of maximal dimension.
For each component of the arrows starting on $Z$, the first projection
dominates $Z$ by smoothness. The second image closure contains $Z$,
by varying the last coordinate again. Its dimension is at most
$\dim Z$, since over the dense constructible set of already attained
points we may append this arrow to the chosen chain. Hence $Z$ is
stable under all arrows and is unique. Reversibility identifies the
closures from the two ends of a geometric generic arrow.

For a finite dimensional $k$-space of functions in $R$, take the
reduced row echelon basis of the equations of $Z$ in this space
after extending scalars. Uniqueness makes their coefficients invariant
under $\Aut(\Omega/K)$, hence some common $p$-power belongs to $K$.
To compare the two embeddings, pass to an algebraic closure of
the arrow function field, enlarging the common overfield if necessary.
For each fixed chain length, geometric irreducible components and
their reduced endpoint closures commute with algebraically closed
extension. Hence the unique maximal closure does also. Reversibility
now identifies the two row-reduced matrices at the two geometric
generic endpoints. The indicated powers are therefore first
integrals and belong to $L_0$. Raising each basis equation to
that power now gives an equation over $L_0$ vanishing at the
tautological point, hence identically on $G$. Reducedness and
quasi-affineness give $Z=G$.

(c) Units are constant along each $W$ and hence on $G$ by dominance.
Take a closed point over the generic point in the dominant chain
component and spread out its closure. After shrinking the target to
a fixed dense open $G^\circ$ we obtain a finite flat cover of degree
$h$ with smooth integral source $D$, allowing inseparability.
For each step, $\Pic(D\times W)=\Pic(D)$ by homotopy invariance and
codimension two. Thus any line bundle on $G$ has the same pullback
class at the two ends, and is trivial on $D$ because the first point
was constant. The norm places its $h$-th power in the subgroup
generated by the finitely many boundary divisors of $G^\circ$.
This finitely generated group has bounded $p$-primary torsion, as
required. All subsequent counts use this same overfield $\Omega$.
\end{proof}

\section{The intermediate Frobenius tower and codimension-two cyclic quotients}\label{sec:blocks-FJQ}

We construct intermediate lifts and lift invariant divisor classes.
The two conclusions used in the dimension estimate are
Proposition~\ref{prop:tower-F} and Theorem~\ref{thm:block-Q}.
In this section alone $d=n+\rho-b_0$ is the relative transcendence
degree, with no assumed relation to $-K_X\cdot C$.

Retain the setup of Section~\ref{sec:block-R}. For each integer $i \ge 0$, define the intermediate subfield
\[
 K_i := K^{p^i} \cdot L_0 \subseteq K,
\]
and let $\pi_i \colon P \to Z_i$ be the map to the normalization of $P^{(p^i)}$ in $K_i$.
Concretely, on every $T$-invariant affine open $U_\alpha = \Spec A_\alpha \subseteq P$,
$Z_i$ is glued from $\Spec(A_\alpha \cap K_i)$ (finite over $A_\alpha^{p^i}$ because
$A_\alpha$ is a finitely generated $k$-algebra with $k = \bar{k}$, so $Z_i$ is a normal
separated $k$-variety with finite universal homeomorphisms $P = Z_0 \to Z_1 \to \cdots \to
Z_i \to \cdots$, each carrying an inherited $T$-action since $T$ acts degree-by-degree on
$R$ and $S$). Let $\wt{K}$ be the total ring of fractions of $\wt{P}$ (inverting all
elements of $\OO_{\wt{P}}$ nonzero modulo $p$), and let $\wt{L}_0 \subseteq \wt{K}$ be the
localization of $\wt{S} \subseteq \Gamma(\wt{P}, \OO_{\wt{P}})$ at all elements of
$\wt{S}$ nonzero modulo $p$.

\subsection{Lifting through the divisorial valuations}
\begin{prop}[Intermediate Frobenius tower]\label{prop:tower-F}
For every integer $i \ge 0$:
\begin{enumerate}[(a)]
 \item $K^{p^i}$ and $L_0$ are linearly disjoint over $L_0^{p^i}$, the global Frobenius
splitting $\sigma_P \colon F_{P*}\OO_P \to \OO_P$ restricts on $L_0$ to the Cartier
splitting $\sigma_{L_0}$ of $\xi_{L_0}$, and inside $\wt{K}$ the subring $\wt{K}_i :=
(\wt{F}_P^*)^i(\wt{K}) \cdot \wt{L}_0$ is flat over $W_2(k)$ with $\wt{K}_i / p\wt{K}_i
\simeq K_i$, $\wt{K}_i \cap p\wt{K} = p\wt{K}_i$, and $\wt{F}_P^*(\wt{K}_i) \subseteq
\wt{K}_{i+1} \subseteq \wt{K}_i$.
 \item Every prime divisor $D \subset P$ whose valuation $v = v_D$ is nontrivial on $L_0$
(a \emph{vertical} prime divisor) is cut out globally on $P$ by a prime element $t \in S$
with $v(t) = 1$, restricts to a divisorial discrete valuation ring $\OO_{L_0, v} := L_0
\cap \OO_{P, D}$ ($\trdeg_k(\ell) = \trdeg_k(L_0) - 1$, where $\ell$ is the residue field
of $\OO_{L_0, v}$) whose elements have denominators in $S \setminus tS$, and keeps $t$ as
a uniformizer of $\OO_{Z_i, \pi_i(D)} = \OO_{P, D} \cap K_i$ for every $i \ge 0$.
 \item Define $\wt{\OO}_{Z_i}(V_i) := \Gamma(\pi_i^{-1}(V_i), \OO_{\wt{P}}) \cap \wt{K}_i$
on each open $V_i \subseteq Z_i$. Then $\wt{Z}_i = (Z_i, \wt{\OO}_{Z_i})$ is a flat
$W_2(k)$-lifting of $Z_i$ equipped with compatible lifted morphisms $\wt{\pi}_i \colon
\wt{P} \to \wt{Z}_i$, $\wt{r}_i \colon \wt{Z}_i \to \wt{Z}_{i+1}$, and Frobenius liftings
$\wt{F}_{Z_i} \colon \wt{Z}_i \to \wt{Z}_i$ ($\wt{F}_{Z_i} \circ \wt{\pi}_i = \wt{\pi}_i
\circ \wt{F}_P$).
The maps preserve the lifted torus actions, with the power action for
Frobenius. At a height-one point the local ring of $Z_i$ is free over
that of $Z_{i+1}$ on relative $p$-basis monomials. The corresponding
differentials form a basis modulo $U_i$. At a vertical DVR with
base residue field $\ell$, the differential defect $e$ defined
in the proof is zero or one. In the latter case there are elements
$u=y^p+tb$ with $u$ in the base DVR and $y,b$ integral upstairs,
$\bar u\in\ell\setminus\ell^p$ and
$\ell(\bar b)=\ell(\bar y)\ne\ell$.
 \item On the smooth locus $Z_{i, \reg}$, let $U_i := \Om_{Z_{i, \reg}} \cap (dL_0 \cdot
K_i) \subseteq \Om_{Z_{i, \reg}}$ be the saturation of $dL_0$. Then at every vertical
prime divisor of $Z_i$, $\xi_{Z_i / U_i} \colon F^*(\Om_{Z_{i, \reg}} / U_i) \to
\Om_{Z_{i, \reg}} / U_i$ is invertible; moreover, the canonical Weil divisor class
$K_{Z_i}$ is globally principal on $Z_i$.
\end{enumerate}
\end{prop}

\begin{proof}
(a) Separability of $K / L_0$ (Proposition~\ref{prop:generic-fiber-G}(a)) makes $K$ and
$L_0^{1/p^i}$ linearly disjoint over $L_0$; raising to the $p^i$-th power gives linear
disjointness of $K^{p^i}$ and $L_0$ over $L_0^{p^i}$. Choose a $p$-basis $\{s_\alpha\}$ of
$L_0 / k$ followed by a relative $p$-basis $x_1, \ldots, x_d$ of $K / L_0$ ($d = n + \rho
- b_0$). For $\omega_0 \in \Omega^{b_0}_{L_0/k}$ and $f \in L_0$, applying the relative
Cartier operator $C_{K/L_0}$ first to $f \cdot \xi_{L_0}^{\mathrm{top}}(\Fv{\omega_0})
\wedge \bigwedge_{j=1}^d (x_j^{p-1}\,dx_j + d_{K/L_0} h_{x_j})$ yields $f \cdot
\xi_{L_0}^{\mathrm{top}}(\Fv{\omega_0}) \wedge dx_1 \wedge \cdots \wedge dx_d$ (top
relative monomial coefficient $1$, as $d_{K/L_0} h_{x_j}$ is relatively exact), and then
applying $C_{L_0/k}$ shows $\sigma_K|_{L_0} = \sigma_{L_0}$. The same field
calculation applies with $K_i$ in place of $K$ once its lift below
is constructed: $K_i/L_0$ is regular, and the lifting at that layer
agrees on $\wt L_0$. Thus its \emph{own} splitting restricts to
$\sigma_{L_0}$. No restriction of $\sigma_K$ to $K_i$ is asserted. Since $\wt{L}_0$ is
$W_2(k)$-flat and $L_0$ is free over $L_0^{p^i}$ on the $p^i$-basis monomials in
$\{s_\alpha\}$, their lifts form a free $(\wt{F}_P^*)^i(\wt{L}_0)$-basis of $\wt{L}_0$.
Tensoring with $(\wt{F}_P^*)^i(\wt{K})$, multiplication $(\wt{F}_P^*)^i(\wt{K})
\otimes_{(\wt{F}_P^*)^i(\wt{L}_0)} \wt{L}_0 \to \wt{K}$ reduces modulo $p$ to the
injective map $K^{p^i} \otimes_{L_0^{p^i}} L_0 \hookrightarrow K$, so it is injective onto
$\wt{K}_i$ and satisfies $\wt{K}_i \cap p\wt{K} = p\wt{K}_i$ (as $(\wt{F}_P^*)^i(p\wt{a})
= p a^{p^i}$ ensures $p\wt{K}_i = p K_i \subset p\wt{K}$).

(b) Let $D \subset P$ be a prime divisor with $v = v_D|_{L_0} \neq 0$. By
Lemma~\ref{lem:torsor-lift}(b), $D = \Div_P(t)$ for a prime element $t \in R$ (homogeneous
if $D$ is $T$-invariant). Pick $0 \neq \phi = a / b \in L_0$ ($a, b \in S$ coprime) with
$v(\phi) > 0$; then $v(a) > 0$, so $t \mid a$ in $R$, and factorial closure of $S$ in $R$
forces $t \in S$. Clearly $v(t) = 1$ in $\OO_{P, D}$ and in every intermediate DVR $B_i :=
\OO_{P, D} \cap K_i$ (including $\OO_{L_0, v} = \OO_{P, D} \cap L_0$). Any $h \in
\OO_{L_0, v}$ written in lowest terms $h = a / b$ in the UFD $S$ cannot have $t \mid b$
(otherwise $t \nmid a \implies v(h) = -v(b) < 0$), so $\OO_{L_0, v} = S_{(t)}$. Summing
Abhyankar's inequalities $1 + \trdeg_k(\ell) \le b_0$ (for $L_0 / k$) and $0 +
\trdeg_\ell(\kappa_D) \le (n + \rho) - b_0$ (for $K / L_0$) against $\trdeg_k(\kappa_D) =
n + \rho - 1$ forces $\trdeg_k(\ell) = b_0 - 1$.

(c) On a lifted affine chart the intersection with $\wt K_i$
is a finite module over the $i$-fold Frobenius image of the chart
ring. Indeed the chart ring is finite over that Noetherian image
by reduction and nilpotence of $p$. Intersection commutes with
localization at Frobenius images by clearing denominators. The
modules therefore glue, and surjectivity of reduction is open by
coherence. The intersection respects the torus grading. To see this,
the lifted rational subring is stable under translation by
$\wt T(W_2(k))$ since translating a Frobenius image translates its
argument by a power. A finite sum of weights on an invariant affine
chart can be separated by finitely many translations: choose an
evaluation matrix invertible over $k$ and lift it. This also supplies
the lifted action and equivariance needed below.

We construct the flat lift of $Z_i$ inductively on $i \ge 0$, first at every
codimension-one DVR $B_i = \OO_{Z_i, \eta_i}$ assuming $\wt{B}_i := \OO_{\wt{P}, \eta_0}
\cap \wt{K}_i$ is flat over $W_2(k)$ ($i=0$ holds since $\wt{Z}_0 = \wt{P}$), and then
globally across codimension $\ge 2$. Let $\eta_i$ be a prime divisor of $Z_i$, with DVR
$B_i$ (residue field $\kappa$) and next-layer DVR $B_{i+1} = B_i \cap K_{i+1}$.
\begin{itemize}
 \item At a horizontal prime, smoothness of the generic fibre gives a local $p$-basis
extending a $p$-basis of $L_0$. Indeed the generic model of $Z_i$ is the relative
Frobenius twist of the smooth model of $P$, since this twist is normal and has field
$K_i$. No uniformizer need be among the relative basis elements. The monomial
decomposition gives $B_{i+1}=B_i^p[L_0]$, so Frobenius images and lifted base elements
suffice.
 \item If $\eta_i$ is \emph{vertical} ($v|_{L_0} \neq 0$, uniformizer $t \in S$), let
$\OO_L := \OO_{L_0, v}$ (residue field $\ell$), and let $e := \ord_v \det(\Om_{\OO_L/k}
\otimes_{\OO_L} B_i \to U_i) \ge 0$ be the differential defect. Here $\OO_L=S_{(t)}$ is a
geometric DVR by (b)
and the divisorial valuation criterion, so its cotangent module is
free. It has the localized lifting from $\wt S$: the lift of a
denominator prime to $t$ is invertible in the upper local ring,
and the lifted grading gives stability under Frobenius. In
particular $\xi_{\OO_L}$ is integral. Comparing determinants of $\xi$ via $\xi_{U_i} \circ
F^*(\iota) = \iota \circ \xi_{\OO_L}$ gives $\ord_v(\det \xi_{\OO_L}) = \ord_v(\det
\xi_{U_i}) + (p - 1)e$. Because $\sigma_{L_0}(1) = 1$ prevents $t^p \mid \det
\xi_{\OO_L}$, we have $0 \le \ord_v(\det \xi_{U_i}) = \ord_v(\det \xi_{\OO_L}) - (p - 1)e
\le (p - 1)(1 - e)$, forcing $e \in \{0, 1\}$.
 \begin{itemize}
  \item When $e = 0$, $\Om_{\ell/k} \otimes_\ell \kappa \hookrightarrow \Om_{\kappa/k}$ is
injective ($\kappa / \ell$ is separable), so $\{t\}$ union lifts in $\OO_L$ of a $p$-basis
of $\ell / k$ union lifts in $B_i$ of a $p$-basis of $\kappa / \ell$ forms a $p$-basis of
$B_i$, and $B_{i+1} = B_i^p \cdot \OO_L$ lifts directly via $\wt{F}_{B_i}^*(\wt{B}_i)
\cdot \wt{\OO}_L$.
  \item When $e = 1$, $\ord_v(\det \xi_{U_i}) = 0$, so $\xi_{U_i}$ is invertible, and
$\dim_\kappa \ker(\Om_{\ell/k} \otimes_\ell \kappa \to \Om_{\kappa/k}) = 1$. For the full
map of absolute cotangent spaces modulo $t$ the relation may also involve $dt$. Since $t^p
U_i \subseteq t^{p-1}(B_i \cdot \Om_{\OO_L}) \subseteq t(B_i \cdot \Om_{\OO_L})$ ($p - 1
\ge 1$), invertibility of $\xi_{U_i}$ shows that the Frobenius twist of the full relation
is killed by $\xi_{\OO_L}$ modulo $t$. The latter matrix has determinant of order $p-1$
and its kernel is one-dimensional, since it factors through the inverse of a single
elementary divisor $t$ multiplied by its $p$-th power in adapted bases. Projecting to
residue differentials shows that the unique normalized generator $d\bar{s}_2 +
\sum_{\alpha=3}^{b_0} \bar{c}_\alpha\,d\bar{s}_\alpha$ has $\bar{c}_\alpha^p \in \ell$. If
some $\bar{c}_\alpha \notin \ell$, then $\bar{u} := \bar{c}_\alpha^p \in (\ell \cap
\kappa^p) \setminus \ell^p$. If instead all $\bar{c}_\alpha \in \ell$, the $(b_0 -
2)$-dimensional $\ell$-subspace of $k$-derivations of $\ell$ annihilating $d\bar{s}_2 +
\sum \bar{c}_\alpha\,d\bar{s}_\alpha$ extends to $\kappa$, hence is closed under Lie
bracket and $p$-th powers; its dual basis derivations $\partial_3, \ldots, \partial_{b_0}$
satisfy $[\partial_\alpha, \partial_\beta](\bar{s}_\gamma) = 0$ and
$\partial_\alpha^p(\bar{s}_\gamma) = 0$ for all $\gamma \ge 3$ (and on $\bar{s}_2$ via the
kernel relation), hence commute and are $p$-nilpotent on the $p^{b_0 - 1}$-dimensional
$\ell^p$-vector space $\ell$, cutting out a common kernel $\ell_0 \subseteq \ell$ of
$[\ell_0 : \ell^p] \ge p$ with $\ell_0\subseteq\ell\cap\kappa^p$. Indeed each successive
kernel has at least $1/p$ of the preceding dimension, and the
common kernel is killed by every derivation of $\kappa$ since
the constraints on the restrictions of those derivations are given
by that single relation. Thus in both subcases there exists $u \in \OO_L$ with $\bar{u}
\in (\ell \cap \kappa^p) \setminus \ell^p$.

  Pick $y \in B_i$ with $\bar{y}^p = \bar{u}$, and write $u = y^p + t b$ with $b = (u -
y^p)/t \in B_i \cap K_{i+1} = B_{i+1}$. We cannot have $\bar{b} \in \ell$: otherwise
subtracting $t b_0$ ($b_0 \in \OO_L$) replaces $u$ by $u_1 = y^p + t^2 c$, whose
differential $du_1 = 2 t c\,dt + t^2\,dc \in t B_i\,dt + t^2\Om_{B_i}$ (for $p = 2$,
$2tc\,dt = 0$ as well) would force $e \ge 2$. Since $du \equiv \bar{b}\,dt
\pmod{t\Om_{B_i}}$, $\xi_{U_i}$ invertibility gives $\bar{b}^p \in \ell$; rank-one kernel
implies
$[\ell \cap \kappa^p : \ell^p] = p$: two $p$-independent elements
of the intersection over $\ell^p$ would give two independent
differentials killed in $\kappa$. It follows that $\ell \cap \kappa^p =
\ell^p(\bar{u}) = \ell^p(\bar{b}^p)$, so $\ell(\bar{b}) = \ell(\bar{y})$. The independence
of $dt,db$ and the remaining base differentials modulo $t$ follows by dividing their
original exterior product by exactly one $t$, since $du=b\,dt+t\,db$ and $e=1$. Choose
remaining elements $s_3, \ldots, s_{b_0} \in \OO_L$ completing $\{\bar{u}\}$ to a
$p$-basis of $\ell / k$, and $x_1, \ldots, x_d \in B_i$ lifting a $p$-basis of $\kappa /
\ell(\bar{y})$ (note $\dim_\kappa \Om_{\kappa / \ell(\bar{y})} = (b_0 - 1 + d) - ((b_0 - 1
- 1) + 1) = d$). Then $\{t, b, s_3, \ldots, s_{b_0}, x_1, \ldots, x_d\}$ is a local
$p$-basis of $B_i$, and $B_{i+1} = B_i^p[t, b, s_3, \ldots, s_{b_0}]_{(t)}$.

  To lift $b$ into $\wt{B}_i \cap \wt{K}_{i+1}$ without circularity, choose lifts $\wt{u},
\wt{t} \in \wt{\OO}_L$ and $\wt{y}, \wt{b}_0 \in \wt{B}_i$, and write $\wt{u} = \wt{y}^p +
\wt{t}\wt{b}_0 + p\wt{h}$ ($\wt{h} \in \wt{B}_i$), with $\wt{F}_{B_i}^*(\wt{a}) = \wt{a}^p
+ p\wt{\delta(a)}$. Applying $\wt{F}_{B_i}^*$ to $\wt{u} = \wt{y}^p + \wt{t}\wt{b}_0 +
p\wt{h}$ modulo $(p^2, \wt{t})$ (noting that for $p = 2$, $(\wt{y}^2 + \wt{t}\wt{b}_0 +
2\wt{h})^2 \equiv \wt{y}^4 + 2\wt{t}\wt{y}^2\wt{b}_0 + \wt{t}^2\wt{b}_0^2 \equiv \wt{y}^4
\pmod{(4, \wt{t})}$ as well) yields $\overline{\delta(u)} = \bar{b}^p \overline{\delta(t)}
+ \bar{h}^p$ in $\kappa$, so $\bar{h}^p \in \ell$ and hence $\bar{h} \in \ell(\bar{y}) =
\ell(\bar{b})$. Moreover, $db=(du-b\,dt)/t\in U_i$. Since $\bar y\in\ell(\bar b)$, the
residue differential $d\bar y$ lies in the span of $d\ell$ and $d\bar b$. The kernel of
passage to residue differentials is spanned by $dt\in U_i$. Thus $dy$ belongs to
$U_i+t\Om_{B_i/k}$, which suffices because $\xi$ carries its Frobenius pullback into the
same module. Projecting to residue differentials gives $d\big(\overline{\delta(y)}\big) =
\overline{\xi_{B_i}(\Fv{(dy)})} - \bar{y}^{p-1} d\bar{y} \in U_i \bmod t = \kappa \cdot
d\ell(\bar{y})$, forcing $\overline{\delta(y)} \in \kappa^p \cdot \ell(\bar{y}) = \kappa^p
\cdot \ell(\bar{b}) \subseteq \kappa_{B_{i+1}}$. Pick \emph{any} element $c \in B_{i+1}$
with residue $\bar{c} = \overline{h - \delta(y)} \in \kappa_{B_{i+1}}$. Choose an
arbitrary lift $\wt{c}_1 \in \wt{K}_{i+1}$ of $c$ and an arbitrary lift $\wt{c}_2 \in
\wt{B}_i$ of $c$; because $p\wt{c}_1$ and $p\wt{c}_2$ depend only on $c \bmod p$, they
\emph{coincide} inside $\wt{K}$, giving an element $p c := p\wt{c}_1 = p\wt{c}_2 \in
\wt{B}_i \cap \wt{K}_{i+1}$ without needing an integral lift of $c$ beforehand. Now
$\wt{w} := \wt{u} - \wt{F}_{B_i}^*(\wt{y}) - p c \in \wt{B}_i \cap \wt{K}_{i+1}$ reduces
modulo $p$ to $u - y^p = t b$, and modulo $\wt{t}$ in $\wt{B}_i / \wt{t}\wt{B}_i$ to
$p(\bar{h} - \overline{\delta(y)} - \bar{c}) = 0$. Since $\wt{t} \in \wt{\OO}_L$ is a nonzerodivisor on $\wt{B}_i$ and invertible in $\wt{K}_{i+1}$,
$\wt{b}_{\mathrm{new}} := \wt{w} / \wt{t}$ lies in $\wt{B}_i \cap \wt{K}_{i+1}$ and lifts
$b$, proving $\wt{B}_{i+1} = \wt{B}_i \cap \wt{K}_{i+1}$ surjects onto $B_{i+1}$.
 \end{itemize}
\end{itemize}

The preceding computation gives the flat lifting on a big
smooth open $V^\circ$ of $Z_{i+1}$. For an affine open $V$ of $Z_{i+1}$
let $U=\pi_{i+1}^{-1}V$ and restrict first to $V'=V\cap V^\circ$
and its inverse image $U'$. On $V'$ the splitting $\sigma$ associated
to the newly constructed lifting gives a retraction
\[
  \pi_{i+1*}\OO_{U'}\longrightarrow \OO_{V'},\qquad
          b\longmapsto \sigma^{i+1}(b^{p^{i+1}}).
\]
The power belongs to the lower ring by construction. Thus
$H^1(V',\OO)\to H^1(U',\OO)$ is injective. For $f\in\OO(V)$ the
obstruction to lifting its restriction maps to zero since $f$ lifts
on the affine upper space. Lift on $V'$ and use Hartogs upstairs
to extend to $U$. Membership in $\wt K_{i+1}$ is unchanged. The
kernel of reduction consists of $p$ times upper elements with
reduction in $K_{i+1}$ by (a). Surjectivity just proved makes this
$p$ times the intersection itself, proving flatness. The maps are
the restrictions of the inclusions and the lifted Frobenius.

(d) At every vertical prime divisor of $Z_i$, the local $p$-basis $\{t, \ldots, x_1,
\ldots, x_d\}$ constructed in (c) satisfies $dt \in U_i$ and makes $\{dx_1 \bmod U_i,
\ldots, dx_d \bmod U_i\}$ a free basis of $\Om_{Z_i, \eta_i} / U_i$ reducing modulo $t$ to
a relative $p$-basis of $\kappa / \ell$ (when $e = 0$) or $\kappa / \ell(\bar{y})$ (when
$e = 1$). Reduce the relative matrix first, using residue base
$L'=\ell$ or $L'=\ell(\bar y)$, respectively. Its columns represent
$\bar x_j^{p-1}d\bar x_j+d\bar h_j$ in $\Om_{\kappa/L'}$.
In their exterior product all terms containing an exact factor
are exact because the remaining factors are closed. In a relative
$p$-basis an exact top form has zero coefficient on
$\prod_j\bar x_j^{p-1}$ over $\kappa^p L'$: differentiate the
monomials of exponents below $p$ in the missing coordinate.
The coefficient in the product is therefore one. In particular
the reduced determinant is nonzero.
Finally, fix a nonzero rational top
form $\omega_L \in \bigwedge^{b_0} \Om_{L_0/k}$ and a generic relative $p$-basis $x_1,
\ldots, x_d \in K$, and put $\Theta_i := \omega_L \wedge d(x_1^{p^i}) \wedge \cdots \wedge
d(x_d^{p^i}) \in \bigwedge^{n+\rho} \Om_{K_i/k}$. At every horizontal divisor of $P$,
$\pi_i^* \Div_{Z_i}(\Theta_i) = p^i \Div_P(\Theta_0)$ because $\Om_{Z_i / U_i}$ is pulled
back via relative Frobenius; at vertical divisors, any discrepancy is supported
exclusively on vertical prime divisors, each cut out by a prime element $t_\nu \in S
\subset K_i$ by (b). Since $K_P = \Div_P(\Theta_0) = \Div_P(g_0)$ ($g_0 \in K^\times$, as
$\Pic(P) = 0$), $\pi_i^* \Div_{Z_i}(\Theta_i) = \Div_P\big(g_0^{p^i} \prod_\nu
t_\nu^{m_{i, \nu}}\big)$ for a rational function $g_i := g_0^{p^i} \prod_\nu t_\nu^{m_{i,
\nu}} \in K^{p^i} \cdot L_0 = K_i^\times$. Because $\pi_i \colon P \to Z_i$ is a finite
universal homeomorphism, pullback of Weil divisors is injective up to positive $p$-power
scalings and $\pi_i^*(\Div_{Z_i}(g_i)) = \pi_i^*(\Div_{Z_i}(\Theta_i))$ forces
$\Div_{Z_i}(\Theta_i) = \Div_{Z_i}(g_i)$, so $K_{Z_i}$ is globally principal on $Z_i$.
\end{proof}

\subsection{The first singular step}
Fix a height $N$ and a codimension-two point of $Z_N$, with its
unique predecessors. If the final local ring is regular there is no
local divisor obstruction. Otherwise let $i_0$ be the last regular
index below $N$. Put $B_j=\OO_{Z_{i_0+j},\mathfrak p_{i_0+j}}$,
$\nn_j$ its maximal ideal and $A=B_0$. Continue the tower at least
one step past $N$ for the derivation calculation.

\begin{prop}[Codimension-two rank drop and $\mu_p^d$-derivations]\label{prop:codim2-derivations}
Let $(A, \mm_A) = (B_0, \nn_0)$ be a $2$-dimensional regular local ring of $Z_{i_0}$, put
$U := U_{i_0, \mathfrak{p}_{i_0}} \subseteq \Om_{A/k}$ (free of rank $b_0$) and $H :=
\ann_{T_{A/k}}(U) \subseteq T_{A/k}$ (free of rank $d := n + \rho - b_0$, since reflexive
modules over a $2$-dimensional regular local ring are free), and let $I_b \subseteq A$ be
the ideal of $b_0 \times b_0$ minors of $U \hookrightarrow \Om_{A/k}$.
\begin{enumerate}[(a)]
 \item If $I_b = A$, then $B_1 = A \cap K_{i_0 + 1}$ is regular ($A$ is free of rank $p^d$ over $B_1$).
 \item If $I_b \subsetneq A$, then $I_b = \mm_A$, the rank of $U \to \Om_{A/k} \otimes_A
(A / \mm_A)$ is $b_0 - 1$ (rank drop $1$), $\det \xi_U \bmod \mm_A^{[p]}$ is nonzero in
the socle $(\mm_A^{[p]} : \mm_A) / \mm_A^{[p]}$, and the relative divided differential on
the double dual $(\Om_{A/k}/U)^{\vee\vee}$ is an isomorphism.
 \item In case (b), take simultaneous strict Henselizations $B_j^\sh$ ($0 \le j \le N -
i_0$, with residue fields $\kappa_j = \kappa(\mathfrak{p}_{i_0 + j})^{\mathrm{sep}}$ and
maximal ideals $\nn_j^\sh$). Then $H \otimes_A A^\sh$ admits an $A^\sh$-basis of
derivations $D_{0, 1}, \ldots, D_{0, d}$ satisfying
 \[
  \langle D_{0, l}, \xi_A(\Fv{\omega}) \rangle = \langle D_{0, l}, \omega \rangle^p \quad
(\forall \omega \in \Om_{A^\sh}), \qquad D_{0, l}^p = D_{0, l}, \qquad [D_{0, l}, D_{0,
r}] = 0,
 \]
 which continue to the successive strict local rings by
 $D_{j,l}(a^{p^j}c)=(D_{0,l}a)^{p^j}c$ on their fraction fields
 for $c\in L_0$. Their common invariant ring is $B_{j+1}^\sh$.
 They preserve $\nn_j^\sh$, and the kernel of the action on
 $\kappa_j$ has rank $e_j\le1$.
 \item On each punctured spectrum $\Spec B_j^\sh \setminus \{\nn_j^\sh\}$, there exists a
nowhere-vanishing $\mu_p^d$-invariant top differential form $\theta_j$
($\mathcal{L}_{D_{j, l}} \theta_j = 0$ for all $1 \le l \le d$).
\end{enumerate}
\end{prop}

\begin{proof}
(a) When $I_b = A$, $U \subseteq \Om_{A/k}$ is a split subbundle, so we may pick $x_1,
\ldots, x_d \in A$ such that $dx_1, \ldots, dx_d$ is dual to a basis of $H = \ann(U)$,
giving an $A$-basis $\partial_1, \ldots, \partial_d$ of $H$ with $\partial_l(x_r) =
\delta_{lr}$ and $\partial_l(L_0) = 0$. Since $H = \ann(dL_0)$ is closed under Lie bracket
and $p$-th powers, $[\partial_l, \partial_r] \in H$ and $\partial_l^p \in H$ vanish on
$x_1, \ldots, x_d$ as well as on $L_0$, hence vanish identically. By the discrete Taylor
projector $P_0 = \prod_{l=1}^d \big(\sum_{m=0}^{p-1} \frac{(-x_l)^m}{m!}
\partial_l^m\big)$, $A$ is a free module over $A^H$ on the $p^d$ monomials $\{x^m : 0 \le
m_l < p\}$. Since $B_1 \subseteq A^H$ are both normal with $[K_{i_0} : K_{i_0+1}] = p^d =
[A : A^H]$, we have $B_1 = A^H$, which is regular by faithfully flat descent.

(b) Let $M$ denote the inclusion matrix and put
$Q=(\Om_{A/k}/U)^{\vee\vee}$. Both $U$ and $Q$ are free. Taking
maximal minors in $\xi_A F^*M=M\xi_U$ gives
$(\det\xi_U)I_b\subseteq I_b^{[p]}$. On the punctured spectrum and
hence on $A$ one has $\det\xi_A=\det\xi_U\det\xi_Q$ in compatible
frames. Thus the Cartier trace with multiplier $\det\xi_A$ preserves
$I_b$. This split ideal is radical, since $a^p\in I_b$ implies
$a=\sigma_A(a^p)\in I_b$. Saturation excludes height-one support,
so a proper $I_b$ equals $\mm_A$. Two lost ranks would place all
minors in $\mm_A^2$. Finally $\det\xi_A\notin\mm_A^{[p]}$ because
the trace sends it to one. The minors inclusion now shows that
$\det\xi_U$ spans the socle modulo $\mm_A^{[p]}$ and $\det\xi_Q$
is a unit. This argument concerns the reflexive hull. The original
quotient need not be locally free at the closed point.

(c) Because $\xi_Q$ is an isomorphism, its inverse dual gives a Frobenius isomorphism
$F^*H\to H$ on $H=(\Om_{A/k}/U)^\vee$, so over the strict Henselization $A^\sh$
($\kappa_0$ separably closed) $H \otimes_A A^\sh$ admits an $A^\sh$-basis $D_{0, 1},
\ldots, D_{0, d}$ satisfying $\langle D, \xi_A(\Fv{\omega}) \rangle = \langle D, \omega
\rangle^p$. On $\omega = dz$ ($\eta_z := \xi_A(\Fv{(dz)}) = z^{p-1}\,dz + dh_z$), this
reads $z^{p-1} D(z) + D(h_z) = (Dz)^p$. By Hochschild's universal derivation identity in
characteristic $p \ge 2$,
\[
 z^{p-1} D^p(z) = (Dz)^p + D^{p-1}\big(z^{p-1} Dz\big)
\]
which follows by applying the Cartier identity
$(C\eta)(D)^p=\eta(D^p)-D^{p-1}(\eta(D))$ to $\eta=z^{p-1}dz$.
Adding $D^p(h_z)=D^{p-1}(Dh_z)$ gives
\[
 \begin{aligned}
 \langle D^p,\eta_z\rangle
   &=z^{p-1}D^p(z)+D^p(h_z)\\
   &=(Dz)^p+D^{p-1}\big(z^{p-1}Dz+Dh_z\big)\\
   &=(Dz)^p+D^{p-1}\big((Dz)^p\big)
    =(Dz)^p=\langle D,\eta_z\rangle,
 \end{aligned}
\]
since $p - 1 \ge 1$ and $D((Dz)^p) = 0$. Because $D^p \in H \otimes_A A^\sh$ and $\xi_Q$
is invertible, $D_{0, l}^p = D_{0, l}$ identically. Similarly, $d\eta_z = 0$ implies
$\langle [D_{0, l}, D_{0, r}], \eta_z \rangle = D_{0, l}((D_{0, r} z)^p) - D_{0, r}((D_{0,
l} z)^p) = 0$, so $[D_{0, l}, D_{0, r}] = 0$.

Take the strict local rings simultaneously, using invariance of
the \'etale site under finite universal homeomorphisms. The field
formula in (c) is well defined by linear disjointness over $L_0^{p^j}$
and the relative Frobenius square for \'etale maps
\cite[Tag~0EBS]{Stacks}. It gives commuting derivations with
$D_{j,l}^p=D_{j,l}$ and common constant field the next subfield.
For the strict local fraction fields $M_j$ one has
$M_j=M_0^{p^j}L_0$: the assertion holds before strict localization,
and an ind-\'etale field extension is generated over the original
field by its $p^j$-powers. All comparisons are in a common compatible
system of geometric points. The reverse morphisms given by lifted
Frobenius also extend to this system by the unique lifting property
for \'etale maps over nilpotent thickenings.
The identity with $\xi$ holds on $L_0$ and on $p^j$-powers, using
$\wt F^j\wt a$ as lift of $a^{p^j}$. Indeed the divided error
for this lift is $\delta_0(\wt a)^{p^j}$, obtained by applying
$\wt F^j$ to $\wt F(\wt a)-\wt a^p$ and dividing by $p$ before
reduction. Thus the pairing for $a^{p^j}$ is the $p^j$-th power
of the initial pairing. The two sides are Frobenius derivations
and equality extends to the generated field.
At a height-one point a pole of maximal order $h>0$ of a derivation
on a local differential basis is impossible. Its pairing with the
integral matrix $\xi$ has poles of order at most $h$, whereas the
$p$-th powers have maximal pole order $ph$. Thus the derivations
are regular by normality. At vertical points the relative matrix is
invertible, so the determinant of their frame has order zero by the
same identity on determinants. At horizontal points the frame is the
Frobenius twist of the initial relative frame on the smooth generic
fibre. Thus they give a basis on the punctured spectrum. Intersecting
the constant field with the local ring gives the claimed invariants.

For center preservation, at $j = 0$, the Lie derivative preserves the generic span of
$dL_0$ and hence its saturation $U$, so $D_{0, l}(I_b) \subseteq I_b$, i.e.\ $D_{0,
l}(\mm_A^\sh) \subseteq \mm_A^\sh$. For $j \ge 1$, $\sigma_A(\mm_A^\sh) \subseteq
\mm_A^\sh$ (since $(\det \xi_A)\mm_A \subseteq \mm_A^{[p]}$ by (b)) and $\sigma_A^j \circ
D_{j, l} = D_{0, l} \circ \sigma_A^j$ (since $\sigma_A$ preserves $L_0$ by
Proposition~\ref{prop:tower-F}(a) and $D_{0, l}|_{L_0} = 0$). If $b \in \nn_j^\sh$ had
$D_{j, l}(b) \in (B_j^\sh)^\times$ with inverse $c \in B_j^\sh$, then $1 = \sigma_A^j(1) =
\sigma_A^j(c D_{j, l} b) = D_{0, l}(\sigma_A^j(cb)) - \sigma_A^j(b D_{j, l} c) \in
\mm_A^\sh$ (as $cb, b \in \nn_j^\sh \subseteq \mm_A^\sh$), a contradiction. Finally,
because $\kappa_0^{p^j} \subseteq \kappa_j$ and the action matrix of $(D_{j, l})$ on
$\kappa_0^{p^j}$ is the entrywise $p^j$-th power of the rank-$(d-1)$ matrix of $(D_{0,
l})$ on $\kappa_0$ (the maximal minors of the dual inclusion for $H$ are complementary to
those for $U$ up to a unit by the determinant sequence off the closed point, so
$\dim_{\kappa_0}(H \to T_{\kappa_0/k}) = d - 1$), the action rank of $\mu_p^d$ on
$\kappa_j$ is at least $d - 1$ (it can be $d$ even at a singular step), so $e_j :=
\dim_{\FF_p} X^*(\Stab_{\mu_p^d}(\kappa_j)) \in \{0, 1\}$.

(d) Before strict Henselization, choose a nonzero rational
top form $\eta$ over $L_0$. As a section of the determinant of
the saturated base differentials on the punctured spectrum of
$B_j$, its divisor is vertical, since the generic fibre is smooth.
Each prime in the divisor is cut out with multiplicity one by
an element of $S$ by Proposition~\ref{prop:tower-F}(b). Multiply
$\eta$ by powers of these elements to cancel that divisor, then
pull back to $W_j^\circ=\Spec B_j^\sh\setminus\{\nn_j^\sh\}$.
The resulting generator $\eta_j$ of $\det U_{i_0+j}$ has zero
Lie derivative along every $D_{j,l}$. This procedure never
requires an individual strict local branch to be principal over $S$.
Write $U_j$ locally for the pullback of $U_{i_0+j}$.
Since $D_{j, 1}, \ldots, D_{j, d}$ form a free basis of
$\ann(U_j)$ on $W_j^\circ$, there is a unique nowhere-vanishing top form $\theta_j \in
\Gamma(W_j^\circ, \omega_{W_j^\circ/k})$ satisfying $\iota_{D_{j, d}} \cdots \iota_{D_{j,
1}} \theta_j = \eta_j$. Because $[D_{j, l}, D_{j, r}] = 0$ and $\mathcal{L}_{D_{j, l}}
\eta_j = 0$ (as $\eta_j \in \bigwedge^{b_0} \Om_{L_0/k}$ and $D_{j, l}|_{L_0} = 0$),
contracting $\mathcal{L}_{D_{j, l}} \theta_j$ with $D_{j, 1}, \ldots, D_{j, d}$ yields
$0$, forcing $\mathcal{L}_{D_{j, l}} \theta_j = 0$.
\end{proof}

\subsection{The completed local equation}
\begin{prop}[Multi-step cyclic quotient normal form and lift error descent]\label{prop:codim2-normalform}
In the setting of Proposition~\ref{prop:codim2-derivations}(b)--(d):
\begin{enumerate}[(a)]
 \item For every $j \ge 1$, letting $m_j := p^{1 + \sum_{s=1}^{j-1} e_s}$ ($m_1 = p$,
$m_{j+1} = m_j p^{e_j}$), the $\nn_j^\sh$-adic completion $\widehat{B}_j$ admits a
$\mu_p^d$-equivariant coefficient field $\kappa_j \hookrightarrow \widehat{B}_j$ and
parameters $X_j, Y_j, T_j \in \nn_j \widehat{B}_j$ giving an isomorphism
 \begin{equation}\label{eq:cyclic-model}
  \widehat{B}_j \simeq \kappa_j[[X_j, Y_j, T_j]] / \big(X_j Y_j - T_j^{m_j}\big),
 \end{equation}
 such that in $\widehat{A} = \widehat{B}_0$ one has $T_j = a_j b_j$, $X_j = \alpha_j
a_j^{m_j}$, and $Y_j = \alpha_j^{-1} b_j^{m_j}$ for a regular system of parameters $(a_j,
b_j)$ of $\widehat{A}$ and a unit $\alpha_j \in \widehat{A}^\times$.
 \item For every $j \ge 1$, $\nn_j^\sh \subseteq (\mm_A^\sh)^2$. Fix once and for all a
single pair of lifted parameters $\wt{I} := (\wt{a}_0, \wt{b}_0) \subseteq \wt{A}^\sh$ of
$\mm_A^\sh$. Then for every $0 \le j \le N - i_0$ and every $\wt{b} \in \wt{B}_j^\sh$
reducing modulo $p$ to an element $b \in \nn_j^\sh$, the residue $d(\wt{b}) \in \kappa_0$
defined by $\wt{b} \bmod \wt{I} = p \cdot d(\wt{b}) \in p(\wt{A}^\sh / \wt{I}) \simeq
\kappa_0$ belongs to $\kappa_j \subseteq \kappa_0$.
 \item Consequently, at the top layer $j = N - i_0 \ge 1$, the punctured local Picard
generator $\cI_{\mathrm{gen}} = (X_j, T_j) \subset \widehat{B}_j$ admits a flat invertible
lift on the punctured spectrum of $\widehat{\wt{B}}_j$ whose pullback to the punctured
spectrum of $\widehat{\wt{A}}$ is principal.
\end{enumerate}
\end{prop}

\begin{proof}
(a) The action is a grading by $\FF_p^d$. We use continuous
differentials in the completed rings. Here they agree with the
completed absolute differentials: Frobenius is finite and its base
change to the completion is the Frobenius on that completion,
by finiteness and cofinality of the two adic filtrations. One may
compute differentials over the ring of $p$-th powers since $k$ is
perfect. Completion commutes with these
invariants: the upper ring is finite over the lower ring, the adic
topologies agree up to cofinality, and the degree-zero projection is
a splitting over the lower ring. Residue invariants are exact for
the same reason. Choose a homogeneous
$p$-basis of the residue field: take eigenunits whose weights form a
basis of the realized weights, and extend using invariants. The
monomials of the eigenunits are independent over the invariant field
by their distinct weights. Lift the basis homogeneously. To embed the
residue field, write each element in the $p^h$-basis of monomials and
lift the coefficients before raising them to $p^h$. The result is
independent modulo $\nn_j^{p^h}$ of the coefficient lifts, is compatible
as $h$ increases and gives a graded field section on taking limits.
Rescale eigenvectors by residue eigenunits to eliminate their weights
on a chosen complement of the inertia group.

At $j=0$ the residual action has rank $d-1$. Choose homogeneous
regular parameters $a_0,b_0$. The invariant volume form gives opposite
inertia weights, by reduction of its Lie derivative at the closed
point. These weights are nonzero since otherwise inertia fixes the
whole completed ring. Thus the invariant ring has parameters
$X_1=a_0^p$, $Y_1=b_0^p$, $T_1=a_0b_0$ over $\kappa_1$ with the
single relation $X_1Y_1=T_1^p$. In particular all later maximal
ideals map into $\mm_A^2$.

Assume \eqref{eq:cyclic-model} holds at step $j \ge 1$. Note that changing $\kappa_j$ to a
$\mu_p^d$-equivariant coefficient field does not change the ring relation $X_j Y_j =
T_j^{m_j}$ among the existing elements $X_j, Y_j, T_j \in \widehat{B}_j$. Applying any $D
\in \{D_{j, 1}, \ldots, D_{j, d}\}$ to $X_j Y_j = T_j^{m_j}$ ($p \mid m_j \implies
D(T_j^{m_j}) = 0$) gives $Y_j D(X_j) + X_j D(Y_j) = 0$; since $(X_j, Y_j)$ is a regular
sequence in the $2$-dimensional Cohen--Macaulay ring $\widehat{B}_j$, we get $D(X_j) = g_D
X_j$ and $D(Y_j) = -g_D Y_j$ ($g_D \in \widehat{B}_j$), so the ideal $J := (X_j, Y_j)
\subset \widehat{B}_j$ is $\mu_p^d$-stable with opposite tangent weights. When $e_j = 1$,
choose a nonzero toral element
$D_* \in \operatorname{Lie}(\Stab_{\mu_p^d}(\kappa_j))$, an
$\FF_p$-linear combination of the $D_{j,l}$ ($D_*^p = D_* \neq 0$ on
$\widehat{B}_j$). On the punctured neighborhood, $\theta_{\mathrm{std}} :=
\omega_{\kappa_j} \wedge d\log X_j \wedge dT_j$ (equal to $-\omega_{\kappa_j} \wedge d\log
Y_j \wedge dT_j$ on $\{Y_j \neq 0\}$ since $d\log X_j + d\log Y_j = m_j T_j^{m_j - 1} dT_j
/ T_j^{m_j} = 0$ as $p \mid m_j$) is nowhere vanishing, so $\theta_j = u_\theta
\theta_{\mathrm{std}}$ for a unit $u_\theta \in \widehat{B}_j^\times$ by Hartogs
extension. Evaluating $0 = \mathcal{L}_{D_*} \theta_j$ modulo $\nn_j$ (noting
$D_*(u_\theta(0)) = 0$ since $u_\theta(0) \in \kappa_j$, and $dg_{D_*} \wedge dT_j$ enters
multiplied by $X_j$ or $Y_j \in \nn_j$) gives $\partial_{T_j}(D_* T_j) \equiv 0
\pmod{\nn_j}$, so that $D_*$ acts trivially on
$\nn_j/(\nn_j^2+J)$. This conclusion is only about the quotient.
Indeed $D(X)=X$, $D(Y)=-Y$, $D(T)=X$ on $XY=T^m$ with $p\mid m$
preserves the standard volume and satisfies $D^p=D$ but moves
the class of $T$ modulo $\nn^2$. If the two opposite weights on
the axes were both zero, $D_*^2$ would be zero on the full cotangent
space. Because $D_*^p=D_*$, its action there would be trivial.
Lifting homogeneous generators of the cotangent space and using
the equivariant coefficient field would then make the inertia
action trivial on the completion, a contradiction.

Let $L=\nn_j/(\nn_j^2+J)$, a line over $\kappa_j$.
Its action is semilinear. Take a nonzero homogeneous component of
the class of $T_j$ in $L$. Its weight is trivial on inertia, so it
is a weight occurring in $\kappa_j^\times$: the weights of nonzero
field elements form a subgroup whose annihilator is exactly inertia.
Multiply the component by a field element of opposite weight.
The resulting invariant generator lifts to an invariant
$T'\in\nn_j$ by projecting any lift to weight zero. Thus
$T'=uT_j+vX_j+wY_j$ with $u$ a unit. No eigenvector condition
on the original class of $T_j$ was needed.
The three classes $X_j^2,X_jY_j,Y_j^2$ form a basis of
$J^2/\nn_jJ^2$ because $X_j,Y_j$ form a regular sequence.
\begin{itemize}
 \item If $m_j \ge 3$, $(T')^{m_j} = u^{m_j} X_j Y_j + v^{m_j} X_j^{m_j} + w^{m_j}
Y_j^{m_j} \equiv u(0)^{m_j} X_j Y_j \pmod{\nn_j J^2}$, so choosing opposite-weight
$\mu_p^d$-eigengenerators $X'_0, Y'_0$ of $J$ matching $u(0)^{m_j} X_j Y_j$ gives
$(T')^{m_j} - X'_0 Y'_0 \in \nn_j J^2$.
 \item For $m_j=p=2$ the form on $J/\nn_jJ$ determined by
 $(T')^2$ has a nonzero mixed coefficient, even if pure squares occur.
 After removing the complementary weights it is defined over the
 separably closed invariant residue field and splits into two distinct
 linear factors. The two inertia weights are equal in characteristic
 two, so the change of basis respects them.
\end{itemize}
Now run the equivariant Newton iteration: if $(T')^{m_j} - X'_r Y'_r \in \nn_j^{2^r} J^2$
($r \ge 0$) with opposite-weight $\mu_p^d$-eigenelements $X'_r, Y'_r$, write the
weight-$0$ error as $X'_r P_r + Y'_r Q_r$ with $P_r, Q_r \in \nn_j^{2^r} J$; projecting
$P_r$ to the weight of $Y'_r$ and $Q_r$ to the weight of $X'_r$ preserves the equality and
yields $(T')^{m_j} - (X'_r + Q_r)(Y'_r + P_r) = -P_r Q_r \in \nn_j^{2^{r+1}} J^2$. Passing
to the limit gives $X'Y'=(T')^{m_j}$.
The new three elements generate the maximal ideal and give the same
hypersurface presentation, by completeness and dimension.
For clarity, the two eigenweights on the axes are chosen to be
opposite on inertia and zero on the complement. The invariant ring
therefore keeps $T'$ and takes the $p^{e_j}$-th powers of the axes.
To verify the parameter assertion upstairs, the initial form of $T'$
in $\widehat A$ is a nonzero multiple of $ab$ if $m_j>2$, and a
binary quadratic with nonzero mixed term if $m_j=2$. Its two distinct
linear factors lift to parameters by successive homogeneous correction:
forms of every positive degree belong to the ideal of those independent
linear factors. The new axes generate $(a^{m_j},b^{m_j})$ in $\widehat A$,
so have no common factor. Their product is $(T')^{m_j}$, forcing each
to be a unit times the corresponding parameter power. This proves
the induction, including steps with trivial inertia.

(b) Induct from $j=0$, where the assertion is immediate.
For $\wt b\in\wt B_{j+1}^\sh$ with $b\in\nn_{j+1}^\sh$, let
$\epsilon=d(\wt b)\in\kappa_j$ by induction. Since $b\in\mm_A^2A^\sh$,
write $\wt b=z+p\wt e$ with $z\in\wt I^2$ and $\wt e$ of residue
$\epsilon$. In the flat quotient $\wt A^\sh/\wt I$, the image of
$\wt F_A^*(z)$ is zero: each factor from $\wt I$ maps into $p$
times this quotient. Also $\wt b^p=z^p$ modulo $p^2$ by the binomial
formula. Hence
\[
 \delta_{j+1}(\wt b)\bmod\nn_{j+1}^\sh =\epsilon^p
\]
by comparing coefficients of $p$. We write $\delta_{j+1}(b)$ for
this error term attached to the chosen lift. Working in the
fraction field, differentiating $\wt{F}_{B_{j+1}}^*(\wt{b}) = \wt{b}^p +
p\,\wt{\delta_{j+1}(b)}$ gives $\xi_{B_{j+1}}(\Fv{(db)}) = b^{p-1}\,db +
d(\delta_{j+1}(b))$, and pairing with $D_{j+1, l}$ via
Proposition~\ref{prop:codim2-derivations}(c) yields
\[
 D_{j+1, l}\big(\delta_{j+1}(b)\big) = \big(D_{j+1, l}(b)\big)^p - b^{p-1} D_{j+1, l}(b) \in \nn_{j+1}^\sh
\]
(because $b \in \nn_{j+1}^\sh$ and $D_{j+1, l}(\nn_{j+1}^\sh) \subseteq \nn_{j+1}^\sh$).
Comparing residues modulo $\nn_{j+1}^\sh$ gives $0 = \overline{D_{j+1, l}(\epsilon^p)} = (D_{j,
l}(\epsilon))^p$ in $\kappa_j$ for every $1 \le l \le d$. Thus $D_{j, l}(\epsilon) = 0$ for all $1 \le l
\le d$, meaning $\epsilon \in \kappa_j^{\mu_p^d} = \kappa_{j+1}$.

(c) At $j = N - i_0 \ge 1$, $\widehat{B}_j = \kappa_j[[X, Y, T]] / (XY - T^m)$ ($m = m_j$)
can be presented abstractly as the invariant subring of
$\kappa_j[[u,v]]$ under $\mu_m$ with weights $(1,-1)$ by
$(X,Y,T)=(u^m,v^m,uv)$. This auxiliary plane need not be
$\widehat A$, whose residue field is $\kappa_0$. We need no
$m$-th root of $\alpha$. On $D(X)$ and $D(Y)$ the cover amounts
to adjoining an $m$-th root of an invertible coordinate, hence
defines an fppf $\mu_m$-torsor over the punctured spectrum.
The punctured auxiliary plane has trivial Picard group. By descent
the Picard group downstairs is cyclic of order $m$ generated by
$\cI_{\mathrm{gen}}=(X,T)$, which pulls back to the ideal generated
by $u$ on this punctured plane. Indeed, a linearization of the
trivial line upstairs extends across the origin by Hartogs, and an
eigengenerator lifting its closed fibre identifies the class with a
character. The ideal $(X,T)$ corresponds to a generator.

Return to the given inclusion into $\widehat A$ and choose lifts of $X,Y,T$. Part (b), also valid after completion by
continuity, allows subtracting $p$ times a lift from $\wt T$ so that
$\wt T\in\wt I$. Lift the parameters $a,b$ in $\wt I$. The difference
$\wt T-\wt a\wt b$ is $p$ times an element of $(a,b)$ by flatness
modulo $\wt I$. Adjusting the lifts by multiples of $p$ makes
$\wt T=\wt a\wt b$. Indeed, write the error divided by $p$
as $a s + b r$ and add $p r,p s$ to the respective parameters.
They need no longer lie in the initially chosen ideal $\wt I$.
Write $\wt X\wt Y-\wt T^m=p\delta$. Comparison
with $\wt\alpha\wt a^m,\wt\alpha^{-1}\wt b^m$ shows that
$\delta\in(X,Y)\widehat A\cap\widehat B_j=(X,Y)\widehat B_j$.
The equality follows from the successive invariant projections.
Correcting $\wt X,\wt Y$ by multiples of $p$ therefore makes the
relation exact. The two remaining errors upstairs give a syzygy
of $a^m,b^m$, hence can be absorbed into the unit $\wt\alpha$ by
regularity of this sequence. The ideal $(\wt X,\wt T)$ has generators
$1$ on $D(\wt X)$ and $\wt T$ on $D(\wt Y)$. Its pullback is generated
by $\wt a$ on the punctured regular plane. This suffices for every
power of the local generator.
\end{proof}

\subsection{From the punctured spectrum to a global lift}
\begin{theorem}[Global $T$-equivariant $\wt{F}$-compatible divisor line-bundle lifting]\label{thm:block-Q}
Fix any $i \ge 0$, let $V_i := Z_{i, \reg} \subseteq Z_i$ ($\codim_{Z_i}(Z_i \setminus
V_i) \ge 2$) and $U := \pi_i^{-1}(V_i) \subseteq P$ ($\codim_P(P \setminus U) \ge 2$), and
let $D$ be any $T$-invariant Weil divisor on $Z_i$ with associated line bundle $N :=
\OO_{V_i}(D|_{V_i})$ carrying its canonical divisor $T$-linearization. Then $N$ admits a
$W_2(k)$-lifting $\wt{N} \in \Pic(\wt{V}_i)$ equipped with a $\wt{T}$-linearization
lifting the canonical $T$-linearization of $N$, an isomorphism $\wt{\pi}_i^*\wt{N} \simeq
\OO_{\wt{U}}$, and a $\wt{T}$-equivariant isomorphism $\wt{F}_{V_i}^*\wt{N} \simeq
\wt{N}^{\otimes p}$ lifting $F_{V_i}^* N \simeq N^{\otimes p}$.
\end{theorem}

\begin{proof}
Because $\pi_i \colon U \to V_i$ is a finite universal homeomorphism, we may view sheaves
on $U$, $\wt{U}$, $V_i$, and $\wt{V}_i$ on the same underlying Zariski topological space
$V_i$. Define $\cM := \pi_{i*}\OO_U^\times / \OO_{V_i}^\times$, $\wt{\cM} :=
\wt{\pi}_{i*}\OO_{\wt{U}}^\times / \OO_{\wt{V}_i}^\times$, and $\cA := \pi_{i*}\OO_U /
\OO_{V_i}$. Applying the snake lemma to the $p$-exact unit sequences $0 \to \OO_{V_i}
\xrightarrow{1 + p(-)} \OO_{\wt{V}_i}^\times \to \OO_{V_i}^\times \to 1$ and $0 \to
\pi_{i*}\OO_U \xrightarrow{1 + p(-)} \wt{\pi}_{i*}\OO_{\wt{U}}^\times \to
\pi_{i*}\OO_U^\times \to 1$ yields a short exact sequence of sheaves of abelian groups
\begin{equation}\label{eq:Q01}
 0 \longrightarrow \cA \xrightarrow{a \mapsto \overline{1 + pa}} \wt{\cM} \longrightarrow \cM \longrightarrow 1.
\end{equation}
Since $\codim_P(P \setminus U) \ge 2$ on smooth $P$ with $\Pic(P) = 0$ and $\Gamma(P,
\OO_P^\times) = k^\times$, we have $\Pic(U) = 0$ and $\Gamma(U, \OO_U^\times) = k^\times$,
so the long exact sequence of $1 \to \OO_{V_i}^\times \to \pi_{i*}\OO_U^\times \to \cM \to
1$ identifies $\Gamma(V_i, \cM) \xrightarrow{\sim} \ker(\Pic(V_i) \to \Pic(U)) =
\Pic(V_i)$. Moreover, on $T \times U$, $\Gamma(T \times U, \OO^\times) = k^\times \cdot
X^*(T)$ comes entirely from $\Gamma(T \times V_i, \OO^\times)$, so $T$-invariance of $D$
implies that the section $\gamma \in \Gamma(V_i, \cM)$ corresponding to $N$ is
$T$-invariant ($\mathrm{act}_T^*(\gamma) = \mathrm{pr}_2^*(\gamma)$ on $T \times V_i$).

Let $\delta(\gamma) \in H^1(V_i, \cA)$ be the coboundary of $\gamma$ under \eqref{eq:Q01}.
Because $\sigma_{V_i}^i \circ (-)^{p^i} \colon \pi_{i*}\OO_U \to \OO_{V_i}$ is a
$T$-equivariant $\OO_{V_i}$-linear splitting of $\OO_{V_i} \hookrightarrow \pi_{i*}\OO_U$,
$\cA$ is a $T$-equivariant direct summand of $\pi_{i*}\OO_U$, so $H^1(V_i, \cA)
\hookrightarrow H^1(U, \OO_U)$ is injective and maps $\delta(\gamma)$ into the
$T$-weight-zero subspace $H^1(U, \OO_U)_0$. At every codimension-two point $\mathfrak{p}$
of $Z_i$, either $\OO_{Z_i, \mathfrak{p}}$ is regular (so $N$ is trivial at
$\mathfrak{p}$) or
Propositions~\ref{prop:codim2-derivations}--\ref{prop:codim2-normalform}(c) furnish an
invertible lift of $N$ on the punctured completed strict Henselization $\widehat{V}_{i,
\mathfrak{p}}^\circ$ whose pullback to $\widehat{U}_{\mathfrak{p}}^\circ$ is trivial. If $i_0>0$, the trivialization on the
last regular predecessor is pulled back further to $P$. Any
discrepancy in the chosen trivialization on $\widehat{U}_{\mathfrak{p}}^\circ$ is a unit
on the punctured regular $2$-dimensional scheme $\widehat{U}_{\mathfrak{p}}^\circ$, which
extends by Hartogs to a unit of $\widehat{\OO}_{P, \mathfrak{p}_0}^{\mathrm{sh}}$ and
therefore lifts modulo $p^2$, showing that $\delta(\gamma)$ vanishes in
$H^1(\widehat{V}_{i, \mathfrak{p}}^\circ, \cA)$ and hence in $H^1(V_{i,
\mathfrak{p}}^\circ, \cA)$ by faithfully flat descent.

Consequently, the image of $\delta(\gamma)$ under $H^1(U, \OO_U)_0 \to H^2_{P \setminus
U}(P, \OO_P)_0 = \Gamma\big(P, \underline{\cH}^2_{P \setminus U}(\OO_P)\big)_0$ (using
$\underline{\cH}^0_{P \setminus U}(\OO_P) = \underline{\cH}^1_{P \setminus U}(\OO_P) = 0$
by $\operatorname{depth} \ge 2$ along $\codim \ge 2$ on regular $P$) vanishes at every
codimension-two stalk of $P$. The image section is therefore zero:
its support lies in codimension at least three, where local cohomology
in degree two vanishes by depth. More precisely one can first delete
this higher-codimension closed set and use the exact sequence for
nested supports. This kills the section, without asserting vanishing
of the whole local cohomology group. Its preimage in $H^1(U,\OO_U)_0$
comes from $H^1(P,\OO_P)_0=H^1(X,\OO_X)=0$. Thus $\delta(\gamma)=0$.

Thus $\gamma$ lifts to some section $\wt{\gamma}_0 \in \Gamma(V_i, \wt{\cM})$. On $\wt{T}
\times \wt{V}_i$, $\mathrm{act}_{\wt{T}}^*(\wt{\gamma}_0) \cdot
\mathrm{pr}_2^*(\wt{\gamma}_0)^{-1}$ reduces to $1$ modulo $p$, hence defines an algebraic
$1$-cocycle of the split torus $T$ with values in the rational $T$-module $\Gamma(V_i,
\cA)$. Because $T$ is linearly reductive ($H^1_{\mathrm{alg}}(T, -) = 0$), adjusting
$\wt{\gamma}_0$ by an element of $\Gamma(V_i, \cA)$ yields a $\wt{T}$-invariant lift
$\wt{\gamma} \in \Gamma(V_i, \wt{\cM})^{\wt{T}}$. This $\wt{T}$-invariant lift is
\emph{unique}, since $\Gamma(V_i, \cA)^T$ is a direct summand of $\Gamma(U, \OO_U)^T =
\Gamma(P, \OO_P)^T = k$ complementing $\Gamma(V_i, \OO_{V_i})^T = k$, so $\Gamma(V_i,
\cA)^T = 0$.

Both the Frobenius image of $\wt\gamma$ and its $p$-th
power are invariant lifts of $\gamma^p$, so they agree by uniqueness.
Here is an explicit convention for the connecting homomorphism.
Write $\pi_i^*D=\Div(f_D)$, with $f_D$ homogeneous of weight
$\chi_D$. If $g_\alpha$ locally defines $D$, use $f_D/g_\alpha$
as representative for $\gamma$. These units generate the local
images of $N$ under multiplication by $f_D$. Representatives for
$\wt\gamma$ generate an invertible subsheaf of
$\wt\pi_{i*}\OO_{\wt U}$ reducing to this image. They are units
upstairs, so its upper pullback is trivial. Invariance gives the
linearization, and equality for the two lifts of $\gamma^p$ identifies
Frobenius pullback with the $p$-th tensor power. Twist the linearization
by $-\chi_D$ to restore the canonical divisor linearization, since the
image of the canonical rational section has weight $\chi_D$.
The power identification persists because the character on both
sides is multiplied by $p$.
\end{proof}

\section{Euler extensions and the dimension of the swept locus}\label{sec:block-P}

We use Proposition~\ref{prop:tower-F} and
Theorem~\ref{thm:block-Q} for the Euler extensions and the upper
bound in Proposition~\ref{prop:degree-count}. The geometric argument
in Theorem~\ref{thm:proj-generic-fiber} requires only that bound and
the results of Sections~\ref{sec:picard-one}--\ref{sec:block-R}. We return to the notation
$d=-K_X\cdot C$. Write $b_0=\trdeg_k L_0$ and set
\[
 h=d-m-c,\qquad q=n+\rho-m-c-b_0 .
\]
The integer $h$ is the dimension of the first cohomology group in
Lemma~\ref{lem:torsor-lift}(c). The objective is to show $q\le h$.
Neither integer is assumed to be at most one.

\subsection{Fixed forms and divisors}
On $Z_i$ put $M_i=\Om_{Z_i/k}/U_i$ wherever both terms are bundles
and the quotient is locally free. We always work on the resulting
big open, which contains the codimension-one points. Over $L_0$
the generic model is the $i$-th relative Frobenius twist of the
smooth generic fibre of $P$. Write $G_i$ for its base change to
the common algebraically closed field $\Omega$ of
Proposition~\ref{prop:generic-fiber-G}. Thus $G_0=G$ with this convention.
Let $r_i:Z_i\to Z_{i+1}$ be induced by field inclusion. The reverse
map $s_i:Z_{i+1}\to Z_i$ is induced by $a\mapsto a^p$.
After extending the latter by the Frobenius automorphism of $\Omega$,
it identifies the two twists semilinearly. Under these identifications
$r_i^*$ acts on line bundle classes by multiplication by $p$,
since $s_i r_i=F_{Z_i}$.

Write $A_i\subseteq\Pic(G_i)$ for the image of the $T$-invariant
Weil divisors of $Z_i$. Pullback under $s_i$ preserves invariance:
the action is intertwined with the $p$-power homomorphism on $T$.
Thus we may write
\[
 A=\bigcup_i A_i\subseteq\Pic(G)[p^\infty].
\]
Indeed pullback by $\pi_i$ trivializes these classes on $G$ because
$\Pic(P)=0$, and geometrically this pullback is the $i$-fold relative
Frobenius. The exponent of $A$ is bounded by
Proposition~\ref{prop:generic-fiber-G}(c).

Fix $l$ invariant divisors $D_1,\ldots,D_l$ of $Z_i$ and take their
line bundles with the divisor linearizations. On the product of their
punctured dual bundles, take the sheaf of invariant differentials for
the new scalar tori and divide out by $U_i$. Denote the result by
$E_i(D_\bullet)$. There is an exact sequence
\begin{equation}\label{eq:multi-euler}
 0\longrightarrow M_i\longrightarrow E_i(D_\bullet)
 \xrightarrow{\ \nu\ }\OO^{l}\longrightarrow0.
\end{equation}
Locally the extra basis elements are $d\log z_j$ for fibre coordinates
$z_j$. Changing frames adds the relative logarithmic differentials of
the transition functions. By Theorem~\ref{thm:block-Q}, the lifted
coordinates transform under Frobenius by their $p$-th powers times
units reducing to one. The divided differential thus has extra diagonal
block $1_l$ and regular extra columns in $M_i$. Pull this bundle back
by $\pi_i$ and descend along the original torsor $P\to X$, obtaining
$\mathcal E$ on a big open of $X$. Equivariance with the power map
makes the divided differential descend as $F^*\mathcal E\to\mathcal E$.

\begin{lemma}\label{lem:euler-count}
For $i=0$ and $l=0$ there are $q$ independent global fixed sections
on this big open. For arbitrary $i,l$ the image under $\nu$ of the
fixed sections has codimension at most $h$ in $\FF_p^l$.
\end{lemma}
\begin{proof}
On a general lifted curve the subspace of base differentials is
trivial of rank $b_0$ after descent to $\PP^1$. Indeed, take a
separating differential basis from elements of $S$. They have scalar
weight zero, and are independent everywhere along the geometric
generic lift by the subbundle argument of
Proposition~\ref{prop:generic-fiber-G}. Consequently their span on
$\PP^1$ lies in the constant part of $f^*E_P$ and is a direct summand.
Its quotient has trivial rank $q$ and first cohomology of dimension $h$.

Compute the obstruction before Frobenius pullback. Work over
a common algebraically closed extension containing the function
fields of the parameter space and of the lifted generic curve.
Let $H=\GG_m$, and let $\iota:W\to G$ be the scalar-equivariant
lift. Write $(i)$ for the $i$-fold twist over this field. On $G_i$
the original $\lambda$-action of $H$ is the twisted action precomposed
with $F_H^i:H\to H^{(i)}$: this holds on base elements and on
$p^i$-powers and hence on the function field. Invariance of each
restricted Cartier divisor for the twisted action follows by
faithfully flat descent along $F_H^i$. Its canonical divisor
linearization is determined by the invariant rational section $1$.
Pulled back, it is the original linearization, including on the
kernel $\mu_{p^i}$. This comparison would not follow for an arbitrary
linearization of the same line bundle.

On $G_i$ the Euler transition columns are $d_{G_i/\Omega}\log u$
for the transition units $u$ (with the common overfield denoted
by $\Omega$). Pull back by $\iota^{(i)}$ and descend along
$W^{(i)}\to(\PP^1)^{(i)}$ by these twisted scalars, obtaining an
extension $\mathcal B_i$. Its left term is the twist of the above
quotient by base differentials. The square of relative Frobenius
with $\iota$ commutes. Pullback of the equivariant extension along
$F_W^i$, followed by descent along $W\to\PP^1$, therefore gives
\[
             f^*\mathcal E\simeq(F_{\PP^1/\Omega}^{i})^*\mathcal B_i
\]
as extensions with the indicated constant quotient. This compares
vector bundles alone: it requires neither a lift of the scalar
quotient nor descent of the divided differential through its kernel.
The first cohomology of the left term of $\mathcal B_i$ has
dimension $h$ because twisting by a field automorphism preserves
cohomology dimensions.
Thus the image on sections in the constant quotient has
codimension at most $h$ by the cohomology sequence. In particular, the bound here is
$h$ for the twisted extension before pullback. It would not follow
by bounding the first cohomology of its Frobenius pullback by $h$.
Pulling back by
the $i$-fold Frobenius of the line preserves independent constant
images and can only increase the dimension of the image. All summands
of the middle bundle are nonpositive, since the two outside terms
have that property.

We check the other hypotheses of Proposition~\ref{prop:unified-plane}.
At vertical primes the relative matrix is invertible by
Proposition~\ref{prop:tower-F}(d). The determinant of the enlarged
matrix has the same divisor. At a horizontal prime of $P$ the special
locus of the base is absent. On the generic fibre the matrix on
$\pi_i^*M_i$ is the $i$-fold Frobenius pullback of the relative
matrix at height zero: for a coordinate $x$ use $\wt F^i\wt x$
to lift $x^{p^i}$ and compute its error term modulo $p$.
At a horizontal nonfree divisor with equation $t$ pulled back from
$X$, Proposition~\ref{prop:div-log} permits adjoining $dt/t$ to
the lattice on $P$. The torus directions have identity diagonal
and regular added columns. The base subbundle has invertible
matrix and cannot contain $dt$ modulo $t$, since the latter vector
is killed by the semilinear map there. Passing to the relative
quotient therefore preserves a logarithmic lattice with invertible
matrix. Pulling this lattice back by Frobenius replaces the pole
denominator by $t^{p^i}$ in the pulled-back frame. The extra Euler
columns are regular in the original lattice. The calculation holds on a neighbourhood of the generic point
of the inverse image of the divisor. A trivialization of the split
torsor over the base DVR admits a section with closed point in
this neighbourhood, since the residue field is infinite. Pull back
the lattice along this section.
This gives the required unramified lattice downstairs. All determinant
components on $X$ have positive $C$-degree, since every prime of
degree zero pulls back to a vertical prime.

The fixed-plane criterion now identifies the trivial summand with the
span of global fixed vectors on a general curve. Their images in the
constant quotient have coordinates in $\FF_p$, so their ranks over
$\FF_p$ and over the geometric field agree. This gives both statements.
\end{proof}

\begin{lemma}\label{lem:divisor-step}
If $a=(a_j)\in\FF_p^l$ is obtained in Lemma~\ref{lem:euler-count},
then $\sum_j a_j[D_j]\in p A$ for any integral representatives.
Moreover $\dim_{\FF_p} A[p]\ge q$.
\end{lemma}
\begin{proof}
A fixed vector pulled back to $P$ has coordinates in $K_i$ in a
rational frame from $Z_i$: iterating its matrix equation $i$ times
puts each coordinate in $K_i K^{p^i}=K_i$. It is regular at every
height-one point of the bundle downstairs, since valuations are
multiplied by positive integers under the finite pullback.
It is $T$-invariant by descent. Use the canonical rational divisor
frames to subtract the vertical logarithmic forms with coefficients
$a_j$. In these frames the Frobenius multipliers can contribute
exact differentials. Thus the remaining relative form is closed
and its coefficients satisfy the identities of
Lemma~\ref{lem:relative-log}, since the added exact terms disappear
after the indicated derivatives. Write it as $d\log g$ for
$g\in K_i^\times$, relative to $K_{i+1}=K_i^p L_0$.

The equation for $g$ is $T$-invariant. We may take $g$ homogeneous:
clear its denominator on a $T$-stable affine chart by a $p$-th power,
then take a nonzero weight component of the resulting solution.
Use the canonical rational sections of $\OO(D_j)$ on the dual
torsors. In local regular frames their fibre coordinates equal the
regular fibre coordinates times local equations of $D_j$. Hence
the horizontal part in regular frames is $d\log(gu)$ where $u$
defines $D=\sum a_jD_j$. Replacing $g$ by $g^{-1}$ and negating
the horizontal form gives $d\log(g/u)$.
At a prime with parameter $t$ this form is regular in $M_i$.
Hence either the multiplicity of $\Div(g)-D$ is divisible by $p$,
or the class of $dt$ in $M_i$ vanishes modulo $t$.

In the second case all derivations $B_i\to B_i$ over $B_{i+1}$
of the corresponding discrete valuation rings preserve
$(t)$. To see the ramification index, use the local $p$-basis
description of Proposition~\ref{prop:tower-F}, writing the DVR
as a free module over the next DVR on monomials of relative
exponents below $p$. Apply the dual partial derivatives to the
expansion of $t$ in decreasing total degree. At each step the
relevant factorial is a unit, so every coefficient lies in the
contracted ideal. Thus $(t)$ is extended and the ramification index
is one. In the first case the index divides $p$ since the extension
has height one. Therefore $\Div(g)-D$ pulls back from an invariant
Weil divisor on $Z_{i+1}$, proving the first assertion on $G_i$.

With no added bundles at height zero, each fixed form gives
$\Div_P(g)=r_0^*D'$ by the same argument. The classes $[D'|_{G_1}]$
are killed by $p$. If a combination with coefficients in $\FF_p$
is principal on $G_1$, the corresponding product of the $g$ on $G$
differs from the pullback of a rational function on $G_1$ by a
unit. This unit is constant by Proposition~\ref{prop:generic-fiber-G}.
The relative logarithmic differential is therefore zero. Extension
to $\Omega$ is faithful on the generic relative differentials, so
this is the zero combination of the original fixed forms.
\end{proof}

\begin{prop}\label{prop:degree-count}
For the chosen minimal family one has $\trdeg_{L_0}K\le d$.
\end{prop}
\begin{proof}
Any finite set of classes independent in $A/pA$ has representatives at
a common height. Apply the preceding two lemmas simultaneously to this
list. Its length is at most $h$, so $\dim_{\FF_p}A/pA\le h$. If $B$
is the subgroup generated by lifts of a basis, $A=B+pA$ implies
$A=B+p^jA$ for every $j$. Bounded exponent gives $A=B$, hence
$\dim_{\FF_p} A[p]\le h$. Consequently
\[
 \trdeg_{L_0}K=n+\rho-b_0=m+c+q\le m+c+h=d .
\]
\end{proof}

\subsection{Recovering the splitting type}
\begin{theorem}\label{thm:proj-generic-fiber}
In the notation of Section~\ref{sec:block-R}, suppose
$\trdeg_{L_0} K\le d$, as obtained in
Proposition~\ref{prop:degree-count}.
The rational map on $X$ defined by $E=L_0^T$
is smooth and proper after restriction over a dense open of a model
of $E$. Its geometric generic fibre is $\PP^m$ and the chosen curves
through a general point become lines. In particular $d=m+1$.
\end{theorem}
\begin{proof}
The weights of $S$ generate a lattice of rank $w\le\rho-1$.
Choosing homogeneous fractions of basis weights makes $L_0$ a purely
transcendental extension of $E$ of transcendence degree $w$.
The field $E$ is generated by ratios of homogeneous elements of $S$
of equal weights. Indeed a $T$-invariant fraction may be computed by
comparing corresponding weight components of its numerator and
denominator. The extension $k(X)/E$ is regular by
Proposition~\ref{prop:generic-fiber-G} and transitivity, since
$k(X)\subset K$. Therefore
\[
 n-\trdeg_k E=n-b_0+w=\trdeg_{L_0}K-\rho+w\le d-1.
\]
Choose finitely many such ratios generating $E$ and take the closure
of the graph in the product of $X$ and a projective image model.
At a geometric generic point $x$ of $X$, the denominators are
nonzero. They stay nonzero on every curve in $V_x$, since their
degrees there are zero. Thus the proper swept locus of
Proposition~\ref{prop:splitting-type} embeds in the geometric generic
graph fibre, after taking a common overfield. Its dimension is $d-1$.
The graph fibre is geometrically integral, so equality holds and the
whole fibre is inside the graph of the domain of definition. Proper
projection of the boundary allows us to shrink the base to get a
proper morphism from an open of $X$. The base can be taken smooth
and normal. The direct image of the structure sheaf equals the
structure sheaf by regularity of the field extension and Stein
factorization. Lemma~\ref{lem:push-fiber} now gives smoothness and $F$-liftability of the geometric
generic fibre $Y$.

After passage to the common algebraically closed overfield,
$Y$ is projective and swept out by the curves through one point.
Work with one component of $V_x$. The degree of any line bundle
on $Y$ on its curves is constant by flatness. Every line bundle
of degree zero on those curves is numerically trivial. Indeed on the universal $\PP^1$-bundle of
a component of $V_x$ it comes from the parameter space by fibrewise
triviality, and the marked section shows that this bundle is trivial.
Numerical triviality descends by the proper surjective evaluation
map, by lifting curves and taking multisections. Thus $\rho(Y)=1$.
The normal bundle in the smooth family is trivial, so
$-K_Y\cdot C=d>0$. Consequently $Y$ is Fano, and
Theorem~\ref{thm:picard-one} identifies it with $\PP^{d-1}$.
Its anticanonical degree shows the curves are lines. The tangent
sequence on such a line is an extension of a trivial bundle by
$\OO(2)\oplus\OO(1)^{d-2}$, hence splits. We conclude that
$m=d-1$ and
\[
 f^*T_X\simeq\OO(2)\oplus\OO(1)^{m-1}\oplus\OO^{n-m}.
\]
Smooth proper descent identifies the generic fibre over $E$ with
a Brauer--Severi variety.
\end{proof}

\begin{remark}[Where divisibility enters]\label{rem:after-splitting}
The two inequalities in the dimension argument must be equalities.
Thus $w=\rho-1$ and $\trdeg_{L_0}K=d$. In the situation of
Proposition~\ref{prop:degree-count} we now have $q=h=1-c$.
Only at this point can we identify $c$ with the rank of the degrees
modulo $p$. Indeed the differential of a line induces an isomorphism
$H^1(f^*\Om_X)\to H^1(\Om_{\PP^1})$ by the displayed splitting,
and the Atiyah boundary maps to the degrees by functoriality.
When $p>n+1$, the anticanonical bundle has degree prime to $p$ by
Proposition~\ref{prop:splitting-type}, so $c=1$. If every degree
is divisible by $p$, the calculation allows $q=1$. It never requires
the stronger assertion $q=0$ in that case.
\end{remark}

\section{Simultaneous coordinates on the generic fibre}\label{sec:block-V}
We construct line projections that preserve all the required lattices.

Write $E=L_0^T$ and let $\cP/E$ be the form of $\PP^m$ supplied by
Theorem~\ref{thm:proj-generic-fiber}. Put $r=m+1$. We will use regularity of
the divided differential at vertical divisors to choose coordinates on
$\cP$ over $E$. A choice over $\bar E$ alone would not suffice to recover
the ring of sections on $X$.

\subsection{A tensor attached to a Cartier splitting}
Recall why the relative map on the generic fibre is defined. A line
bundle of $C$-degree zero restricts trivially to $\cP$, by descent of
the trivial geometric bundle. A rational trivialization there has divisor
on $X$ supported on vertical primes. Each such prime has zero
$C$-degree, by testing a general line. Thus the weights of rational
homogeneous elements of $L_0$ are exactly the kernel of $\deg_C$.
Choosing elements of basis weights exhibits $L_0/E$ as purely
transcendental, with these elements independent even over $k(X)$.
Consequently the span of $dL_0$ in $\Om_{K/k}$ intersects the extended
cotangent space of $X$ in the span of $dE$. The divided differential
preserves both spaces by construction of the torsor lifting, so it
induces a regular relative map on the smooth generic fibre. In relative
coordinates it takes $(df)^{[p]}$ to $f^{p-1}df$ plus an exact form,
by reduction of the absolute formula. This gives the relative Cartier
splitting used below.

Over a splitting field write $\cP=\PP(V^\vee)$, where $V$ is the space
of linear forms. Write $V^{(p)}$ for its Frobenius pullback. The relative
Cartier splitting on $\cP$ gives a unique map
\[
 c:V^{(p)}\longrightarrow \Sym^{p-1}V\otimes V,\qquad
 c(x_i^{[p]})=x_i^{p-1}dx_i+dh_i,\qquad h_i\in\Sym^p V .
\]
Indeed, in the adjoint description of the splitting, its difference from
the coordinate splitting takes values in $B^1=\im(d:F_*\OO\to F_*\Om)$
for relative Frobenius $F$. Apply $\Hom(\Om_{\cP^{(p)}},-)$ to
$0\to\OO_{\cP^{(p)}}\to F_*\OO_{\cP}\to B^1\to0$. The obstruction to lifting
the difference vanishes since $H^1(T_{\PP^m})=0$. The Frobenius pullback of
the Euler sequence then supplies the $h_i$, since $H^1(\OO_{\PP^m})=0$.
Contraction with the Euler field sends the $i$th column to $x_i^p$.
The difference of two such maps of cotangent Euler sequences inducing the
given splitting therefore factors through a map
$\OO_{\PP^m}\to\Om_{\PP^m}$, which is zero.

Identify the output with a tensor in $V^{\otimes p}$ by polarizing the
first $p-1$ slots. In directional derivative notation the pairing is
\[
 B_c(v;a_1,\ldots,a_p)=
 \frac{\partial_{a_1}\cdots\partial_{a_{p-1}}
       \big(c(v^{[p]})(a_p)\big)}{(p-1)!},
 \qquad a_i\in V^\vee .
\]
It is symmetric in all $p$ slots, since the derivatives of $h_i$ commute.
It satisfies
\begin{equation}\label{eq:tensor-diagonal}
 B_c(v;a,\ldots,a)=a(v)^p
\end{equation}
since $\partial_a^p h_i=0$. Scalars have weight $p$ on both sides of $c$.
Consequently this tensor makes sense with projective transition functions
even when the linear forms themselves are defined only locally.

\subsection{Successive quotients and simultaneous splittings}
Call $W\subset V$ admissible if $c(W^{(p)})\subset W^{\otimes p}$.
Restrictions and quotients by admissible subspaces inherit symmetric
tensors satisfying \eqref{eq:tensor-diagonal}. A tensor is simple if
it has no proper nonzero geometric admissible subspace. We choose a
minimal nonzero admissible $W$ in $V$ and repeat in $V/W$.
Admissibility is tested in the current quotient at each step.

\begin{remark}\label{rem:flag-obstruction}
Inverse images of admissible subspaces need not be admissible.
In any positive characteristic let $V$ have basis $x,y,z$.
Let $M(u,z)$ be the sum of the $p$ tensors with one slot equal
to $z$ and every other slot equal to $u$. Set
\[
 c(x^{[p]})=x^{\otimes p}+M(y,z),\quad
 c(y^{[p]})=y^{\otimes p}+M(x,z),\quad c(z^{[p]})=z^{\otimes p}.
\]
These are symmetric and the mixed terms vanish on the diagonal.
They come from corrections $y^{p-1}z,x^{p-1}z,0$, respectively,
by polarizing the differentials. The only nonzero proper admissible
subspace is $kz$. Indeed, its quotient has the coordinate tensor,
whose only admissible lines are its two axes, by comparing mixed
coefficients. A subspace projecting to the first axis contains
$x+az$ and lies in $\langle x,z\rangle$. The term $M(y,z)$ rules
this out, and similarly for the other axis. A proper subspace mapping
onto the quotient is a graph. The unique lift of $x^{\otimes p}$ in
its tensor power would be $(x+az)^{\otimes p}$, again impossible.
Thus the quotient by $kz$ is not simple, even though the chain
$0\subset kz\subset V$ is maximal among chains of admissible subspaces.
\end{remark}

For $h\ge1$ define
\[
 E_h(V)=F^{h*}V\otimes
 \bigotimes_{a=0}^{h-1}(F^{a*}V^\vee)^{\otimes(p-1)}.
\]
Let $C_{1,V}:E_1(V)\to V$ contract $p-1$ slots of $c$, and set
$C_{h,V}=C_{1,V}\circ(F^*C_{h-1,V}\otimes 1)$ for $h>1$.
These maps are surjective by \eqref{eq:tensor-diagonal} and
induction. Scalars act with weight one on both sides.

\begin{lemma}\label{lem:tensor-split}
Let a vector bundle $V$ with such a tensor be given on a normal integral
proper $k$-variety, allowing its transition matrices to satisfy the cocycle
condition up to scalars. After a finite \'etale cover there is a
successive quotient construction as above with simple blocks.
Each successive quotient projection splits as a vector bundle map, and each
simple block decomposes into lines. Moreover $C_{h,V}$ has a right
inverse for each $h$. For scalar-twisted charts the splittings mean
compatible maps on the charts, with scalar discrepancy on triples.

The same conclusions hold over a field containing $k$, simultaneously
over any specified DVR models after field extensions, provided the
following conditions hold at each step:
\begin{enumerate}[(i)]
\item polynomial projective invariants of each simple block are in $k$,
\item the finite separable choices of minimal subspaces and of components of simple
tensor frames described below are split over the field.
\end{enumerate}
Here a DVR model is a lattice on which the tensor is integral and obeys
\eqref{eq:tensor-diagonal}. On a constant simple block any such lattice
in the constant coordinates is homothetic to the constant lattice.
\end{lemma}

\begin{proof}
The admissible Grassmannian is closed and unramified over the base.
Indeed a tangent vector $u:W\to V/W$ has zero input variation after
Frobenius. Projecting just one output slot gives
$(1^{\otimes(p-1)}\otimes u)c(w^{[p]})=0$ for all $w\in W$.
Pairing with a functional on $V/W$ in that slot and its pullback by
$u$ in the others proves $u=0$ by \eqref{eq:tensor-diagonal}.
Thus the parameter scheme is finite by properness. Choose a
minimal nonzero admissible subspace $W$ at the geometric generic
point. The reduced closure of its separable orbit is finite \'etale
over the normal base. Indeed, after strict Henselization a finite
unramified algebra is a product of quotients of the local ring.
The factors meeting the generic point have zero defining ideal.
After passing to this cover, $W$ is a subbundle. On each DVR model
use its saturated intersection, which is a summand over the DVR,
and the quotient lattice. Both tensors remain integral by the
summand property. Repeat on the quotient. Each step uses only the
Grassmannian of the current tensor. The simple blocks have
geometrically simple generic tensors by construction.

For a simple quotient $Q$ of rank $q$ over an algebraically closed field,
the orbit morphism from $\PGL_q$ to the affine space of tensors is finite.
To check properness, write a change of frame over the fraction field
of a DVR as two integral invertible matrices surrounding
$\operatorname{diag}(t^{a_i})$, with $t$ a uniformizer. In the action on
a coefficient from input $i$ to outputs $j_1,\ldots,j_p$ the exponent is
$\sum a_{j_l}-p a_i$. If the transformed tensor is integral, the reduction
after the first invertible change carries the span of the inputs of
maximal exponent into its own tensor power. Simplicity forces all
exponents equal. This proves the valuative criterion and the homothety
assertion, and an affine proper morphism is finite. In particular the
orbit is closed and the projective stabilizer $H$ is finite as a scheme.

By geometric reductivity and the affine quotient theorem
\cite{Hab75, Szam}, invariants separate closed orbits. They are constant
on the proper base. Choose the closed orbit over $k$ with these invariant
values. Its base change is the orbit of the geometric generic tensor,
since the latter is closed. Its dimension is $\dim\PGL_q$, so no other
orbit can contain it in its boundary. Thus every geometric specialization
is in this orbit, including over each specified DVR. The maps from reduced
charts factor through the reduced orbit. The orbit map is faithfully flat
by generic flatness and translation. The scheme of projective identifications
with the constant tensor is therefore an fppf $H$-torsor. Its quotient
by $H^\circ$ is finite \'{e}tale and can be split by a further cover.
In the field version a chosen branch extends over each DVR by finiteness
and normality. We still have to treat $H^\circ$, which can be nonreduced.

Let $J\subset\GL_q$ be the linear stabilizer over $k$. We show that the
inverse image $J^\circ$ of $H^\circ$ is diagonalizable. In its Lie algebra
the input variation is zero and the output action is the sum over the
$p$ slots. A nonzero nilpotent $D$ in this algebra would give
$0\ne a\in\ker D^\vee\cap\im D^\vee$, say $a=D^\vee b$. Testing the
infinitesimal invariance on $(a,\ldots,a,b)$ would give $a(v)^p=0$
for every $v$. Moreover the Lie algebra is closed under $p$th powers
by commutation of the slot actions. The semisimple part of any member $D$
is a linear combination of sufficiently high successive $p$-powers of
$D$: after eliminating the nilpotent part, solve for the identity on an
$\FF_p$-basis of the span of its eigenvalues by the invertible Moore
matrix. Thus every member is semisimple. They commute, since an eigenvector
$B$ with $[A,B]=\lambda B$, $\lambda\ne0$, would contradict semisimplicity
of $\operatorname{ad}B$ on $A$.

In simultaneous diagonal coordinates the Lie algebra has a row-reduced
basis over $\FF_p$ by Frobenius stability. If its dimension is $b$, these
rows, as exponents modulo $p$, define a subgroup $\mu_p^b$ fixing the
tensor: every nonzero coefficient has weight zero modulo $p$ on each row.
This is the full first Frobenius kernel of $J$, whose augmentation ideal
is generated by $b$ elements with $p$th powers zero, giving length at most
$p^b$. Here the Frobenius kernel is supported at the identity, so
Nakayama's lemma gives the generators from its tangent dimension.
The subgroup just constructed has exactly the upper-bound length.
The first kernel on every successive Frobenius image of $J^\circ$
is likewise diagonalizable, being a subgroup of the corresponding kernel
for the twisted tensor. Eventually only scalars remain since $H^\circ$
is finite connected. To go backwards, a diagonalizable kernel in a
connected group is central since its automorphism group is discrete.
For diagonalizable connected quotient the commutator then gives a map
from this quotient to its group of homomorphisms into the kernel,
again discrete. Hence the extension is commutative. Taking invariants
in two stages proves linear reductivity, so a faithful representation
splits into characters. This proves the assertion about $J^\circ$.

It suffices to split $C_{1,V}$ compatibly. Indeed a section $s_V$
of this map gives sections of every iterated contraction by
\[
 s_{1,V}=s_V,\qquad
 s_{h,V}=(F^*s_{h-1,V}\otimes 1)s_V .
\]
Composing with $C_{h,V}$ gives the identity by the recursion defining
$C_{h,V}$. This operation preserves the lattices, the grading and all
transition maps. Frobenius pullback here is pullback of a split
identity, so requires no hypothesis of flatness of the base Frobenius.

On a simple block, linear reductivity gives a $J^\circ$-equivariant
section of $C_1$ on the constant model. The Hom space has scalar
weight zero. Thus the section and the projections onto a weight
basis of lines descend through the $H^\circ$-torsor. On each DVR
the chosen branch extends by finiteness, and the assertion that
these maps are integral can be checked after the faithfully flat
base change to the frame torsor. There the maps are constant up
to scalar identifications of frames. Rescaling a lattice rescales
$E_1$ by precisely the same factor.

For the induction step let $W$ be the first nonzero minimal admissible
subspace and write $\pi:V\to Q=V/W$. Use the rank induction hypothesis
on $W$ and $Q$ to obtain $s_W$ and $s_Q$ at height one. Project
the first $p-1$ output slots of $c$ to $Q$ and retain the last one.
The resulting map kills $F^*W$ since $p-1\ge1$ and
$c(F^*W)\subset W^{\otimes p}$. It factors through $F^*Q$. Thus
contraction gives
\[
 \phi:E_1(Q)\longrightarrow V,\qquad \pi\phi=C_{1,Q}.
\]
All these operations are defined on each DVR using the saturated
submodule and the quotient lattice. They require no prior common
splitting. It follows that $j=\phi s_Q:Q\to V$ satisfies $\pi j=1$
and splits every specified lattice at the same time.

Let $i:W\to V$ be inclusion and $r:V\to W$ the projection given
by $1-j\pi=ir$. Define
\[
 I_W=F^*i\otimes(r^\vee)^{\otimes(p-1)},\qquad
 I_Q=F^*j\otimes(\pi^\vee)^{\otimes(p-1)} .
\]
These maps take $E_1(W)$ and $E_1(Q)$ into $E_1(V)$, respectively.
Admissibility gives $C_{1,V}I_W=iC_{1,W}$. By the defining
factorization of $\phi$, \emph{any} lift of the input from $F^*Q$
gives $C_{1,V}I_Q=\phi$. In particular $C_{1,V}I_Qs_Q=j$,
including its last output slot. Hence
\[
 s_V=I_Ws_Wr+I_Qs_Q\pi,\qquad C_{1,V}s_V=ir+j\pi=1.
\]
This proves the assertion with all the stated compatibilities by
induction on rank.
\end{proof}

\subsection{Recovering a lattice from a projective valuation}

\begin{lemma}\label{lem:gauss}
Let $A$ be a strictly Henselian DVR of characteristic $p$, with
fraction field $F$, parameter $t$ and residue field $\ell$ of finite
$p$-rank. Suppose $t$ and lifts of a $p$-basis of $\ell$ form a
$p$-basis of $F$. Let $B$ be a divisorial valuation ring of
$F(\PP^{r-1})$ over $A$ with uniformizer $t$ and separable residue
extension of transcendence degree $r-1$. Suppose the relative divided
differential given by $c$ is integral on $B$, i.e.\ it preserves the
lattice of relative differentials modulo torsion. Then in suitable
homogeneous coordinates $c$ is integral and the valuation on coordinate
ratios is Gauss.
\end{lemma}

\begin{proof}
If $r=1$, the valuation ring is $A$, the diagonal identity
determines the tensor, and there are no ratios. Assume $r\ge2$.
Adjoin one linear coordinate as an independent unit of transcendental
residue, extending $B$ by the Gauss valuation to the affine cone.
Write $B'$ for this DVR and $\kappa'$ for its residue field. The integral
linear forms $V_0=V\cap B'$ form a full lattice. Indeed, the coordinates
remain algebraically independent over the completion of $F$ in the
completed valued field: otherwise their field over that completion could
not have residue transcendence degree $r$. Over the complete field,
equivalence of norms on finite-dimensional spaces now bounds the
coefficients of integral linear forms, which proves the assertion over
$A$. The map $V_0/tV_0\to\kappa'$ is injective.

Let $\Delta$ consist of the constant partial derivatives preserving $B'$.
It contains a multiple of every constant direction. To see this,
lift a separating transcendence basis of $\kappa'/\ell$ to $s_1,\ldots,s_r$
and a $p$-basis of $\ell$ to $u$. The monomials
$t^a u^\beta s^\gamma$ of exponents below $p$ form a basis over
the $p$-th powers in $\Frac(B')$. Indeed they have the required
cardinality by the hypothesis on $F$, and among terms of least
valuation the exponents of $t$ agree, so residue $p$-independence
prevents cancellation. It follows also that all coefficients of
an integral element in this basis are integral. A constant direction
kills these coefficients, so it suffices to clear poles on the
finitely many monomials. A direction taking $B$ into $B'$ already belongs to
$\Delta$. Indeed, for a basis $x_i$ of $V_0$, apply the direction $D$
to $x_i/x_j$. If the minimum of the valuations of the $D(x_i)$ were
negative, clearing this common pole in
$D(x_i)x_j-D(x_j)x_i$ would contradict linear independence of the
residues. Thus the $D(x_i)$ are integral. Each $x_i$ is itself an
independent Gauss unit over $B$, as it differs from the original one by
a unit of $B$. This proves the assertion and shows that
$\Delta\subset V_0^\vee$ is a lattice.

Put $M=\Delta^\vee$ and use an $A$-basis $y_i$ of $M$ for computations.
For $f\in B$ and $D_j\in\Delta$ one has
\begin{equation}\label{eq:integral-contraction}
 \frac{D_1\cdots D_{p-1}\big(\xi((df)^{[p]})(D_p)\big)}{(p-1)!}
 =\sum_i(\partial_{y_i}f)^p B_c(y_i;D_1,\ldots,D_p)\in B'.
\end{equation}
Indeed the homogeneous formula for $\xi$ holds on degree-zero functions,
and the partials kill the coefficient $p$th powers.
The vector of the $B_c$ on the right belongs to the Frobenius pullback
of $\Delta$. To see this, write this vector over $F$ as
$\sum_{a,\beta}t^a u^\beta w_{a,\beta}^{[p]}$ in $p$-basis monomials,
where the $u$ lift a residue $p$-basis and all exponents are less than $p$.
In the resulting sum of $t^a u^\beta(w_{a,\beta}f)^p$, terms of least
valuation must have the same $a$, and cannot cancel by $p$-independence
in the separable residue extension. Thus every $w_{a,\beta}$ takes
$B$ into $B'$, as required. This gives integrality of $c$ on $M$.

Suppose $\Delta\ne V_0^\vee$. There is a primitive $x\in V_0$ such that
$D(x)\in tA$ for all $D\in\Delta$. In $\bar M\otimes_\ell\kappa'$, where
$\bar M=M/tM$, let $W$ be spanned by the reductions of the vectors
$(\partial_{y_i}f)_i$ for $f\in B$. This is also the span obtained from
$B'$ since $B'$ is generated locally by $B$ and $x$, whose vector
reduces to zero. Its dimension is at most $r-1$ by the projective
differential rank. It is admissible for $\bar c$: contract
\eqref{eq:integral-contraction} modulo $t$ with a linear combination of
directions annihilating $W$ in the \emph{outermost} derivative slot.
It vanishes because this combination kills the residues of all elements
of $B'$. The coefficients are inserted after differentiation. Symmetry
gives the claim for every slot. By finiteness and unramifiedness of the
admissible Grassmannian and separable closedness of $\ell$, the space
$W$ is defined over $\ell$. A nonzero annihilator over $\ell$ lifts
to $D\in\Delta\setminus t\Delta$ with $D(B')\subset tB'$, impossible
since $D/t\in\Delta$.

Thus $\Delta=V_0^\vee$. The reductions of its basis act on the residues
of the $x_i$ by the identity matrix, proving independence of their
differentials. By separability over $\ell$ they are algebraically
independent over $\ell$. This proves the claimed Gauss description.
\end{proof}

\subsection{Vertical base change and descent}

\begin{theorem}\label{thm:poly-R-over-S}
There exist homogeneous primes $x_1,\ldots,x_r$ of $C$-degree one such
that $R=S[x_1,\ldots,x_r]$ is a polynomial ring over $S$.
\end{theorem}

\begin{proof}
We first construct the integral models needed in
Lemma~\ref{lem:tensor-split}. By the description of degree-zero weights,
\[
 L_0 k(X)=L_0(\cP),\qquad K=L_0(\cP)(z),
\]
where $z$ has primitive weight for the one-dimensional torus obtained
by dividing the degree cocharacter by its content. This uses no geometric
degree-one bundle. At a $T$-invariant vertical prime of $P$, one may
choose $z$ a unit by local trivialization. The valuation is Gauss in
$z$ by torus invariance. Its restriction $B$ to $L_0(\cP)$ is the
divisor ring on the quotient torsor by the primitive torus. The divided
differential descends to that torsor by equivariance and preserves the
span of $dL_0$. Its relative map agrees with that on $\cP$ by pullback
from $X$.

Let $A=B\cap L_0$, with common uniformizer $t$. The differential defect
of $A\to B$ is unchanged by adjoining the independent unit $z$.
By Proposition~\ref{prop:tower-F}(c) it is at most one.
If it is zero the residue extension is separable. In the other case
the same local calculation gives
\[
 u=y^p+t b,\quad u\in A,\quad y,b\in B,\quad
 \bar u\notin\ell^p,\quad \bar b=P(\bar y),\quad P'(\bar y)\ne0,
 \qquad \ell=A/tA .
\]
Equivalently the calculation on $P$ descends since a $p$th root of
$\bar u$ in a purely transcendental residue extension belongs to the
original residue field, and changing its lift does not change $\bar b$.
Lift $P$ to $A[T]$ with degree less than $p$ and set
$g(T)=T^p+tP(T)-u$. In $B[Z]$ one has
\[
 t^{-2}g(y+tZ)\equiv
 \overline{g(y)/t^2}+P'(\bar y)Z+
 \begin{cases}Z^2 & p=2,\\0 & p>2\end{cases}
 \pmod t .
\]
A simple root lifts in $B^{\sh}$, giving a root $y'$ of $g$.
The ring $A_1=A[y']$ is a DVR with parameter $t$, since the reduction
of $g$ is irreducible. The fraction extension is separable. Replacing
$du$ by $dy'$ changes the differential determinant by exactly one
power of $t$ since $g'(y')=tP'(y')$. Thus the map from $A_1$ to
$B^{\sh}$ has zero defect. More precisely, if
$d_{\rm coeff} P(y')=c\,du+\cdots$ in the base differential basis,
then $(1-tc)du=tP'(y')dy'$ modulo $dt$ and the other base
differentials. On the source take
\[
 B_1=\big(B[Z]/(t^{-2}g(y+tZ))\big)_{\mathfrak q}
\]
at the prime of the chosen simple residue root. It is \'etale over
$B$ and contains $A_1$ via $y'=y+tZ$. Regularity of
$L_0(\cP)/L_0$ keeps $g$ irreducible there, so the fraction field
is $\Frac(A_1)(\cP)$. This identifies the specific source model
to use before strict Henselization. In the zero-defect case
take $A_1=A$ and $B_1=B$.

Pass to $A_*=A_1^{\sh}$ inside $B^{\sh}$ and put $F=\Frac A_*$.
The chosen valuation on $F(\cP)$ now has separable residue extension
and parameter $t$. Its ring is the localization of the preceding source
model after this ind-\'{e}tale base change. In particular the relative
differential remains integral: the absolute map extends \'{e}tale
locally and preserves the saturated span of the base differentials,
which generically is unchanged by the separable extension. The
$p$-basis condition of Lemma~\ref{lem:gauss} holds for these strict
Henselizations of geometric DVRs by \'{e}tale base change.

The valuation has a smooth local model over $A_*$, since the parameter
is unchanged and the residue extension is separable. Its generic fibre
is birational to $\cP_F$. A nonempty smooth special-fibre open has a
rational point over the separably closed residue field. In \'{e}tale
coordinates at that point, Hensel lifting of all coordinate tuples in
one residue class gives sections whose generic points are Zariski
dense in the integral model, since the tuples are already dense in
affine space. One can therefore meet the domain of the birational map.
The resulting $F$-point splits $\cP_F$. Lemma~\ref{lem:gauss} now
gives a lattice with integral tensor and Gauss valuation on ratios.

We verify the two descent conditions in Lemma~\ref{lem:tensor-split}
successively. For a finite separable choice over $E$, first pull its
finite algebra back to $k(X)$ and normalize $X$. At divisors trivial on
$E$ the algebra extends \'{e}tale directly. For the others pass to
$P$ and use the preceding DVR model. For each choice of a minimal subspace,
extend the already chosen subbundles by saturation and take the
current quotient lattice. The closure of the generic subspace
parameter scheme in the current admissible Grassmannian is finite
\'etale by Lemma~\ref{lem:tensor-split}. Its choices therefore split
over $F$, which embeds in the fraction field of the strict
Henselization at the divisor of $P$.
Normalization commutes with this smooth pullback to $P$ and with strict
Henselization. Thus the normalization is \'{e}tale in codimension one
by faithfully flat descent. Purity of the branch locus \cite[Tag~0BMB]{Stacks} and $\pi_1^{\et}(X)=1$ split it globally. Since $E$
is relatively algebraically closed in $k(X)$, the choices split over
$E$ itself.

Having chosen the successive subspaces by this argument at each step,
the projective invariants of each simple block
are regular at every such divisor by integrality on the quotient lattice.
Their pullbacks to $X$ are therefore constant by normality and properness.
The component torsors for the simple frames now extend over the same
DVRs by the closed-orbit argument. Applying the preceding purity argument
to them completes the descent. Lemma~\ref{lem:tensor-split} gives $r$
independent rational hyperplanes. Their rank-one projectors preserve
each good lattice. For each DVR separately, primitive generators of
its intersections with the lines form a basis because the projectors
are orthogonal and add to the identity. Only the lines and projectors
are common to all the DVRs. In particular $\cP$ is
split over $E$, since any one of these divisors supplies $\OO(1)$.

Take the closures of the hyperplanes on $X$ and let $x_i$ be their
homogeneous prime sections on $P$. Their $C$-degrees are one because
the curves on the geometric generic fibre are lines. Every homogeneous
section of $C$-degree $d$ restricts to a degree-$d$ form there, hence
has a unique expansion $\sum_{|\alpha|=d} b_\alpha x^\alpha$ over
$L_0$: to compare the line bundles, multiply each monomial by a rational
homogeneous element of the required degree-zero weight, then use the
usual basis over $E$. Independence across different $d$ follows by
scaling.

At every $T$-invariant vertical prime all $x_i$ are units.
Choose fixed $E$-linear equations $l_i$ for the hyperplanes.
Over $L_0$ we have $x_i/x_1=c_i l_i/l_1$ for $c_i\in L_0^\times$
by the degree-zero weight comparison. In the local model over $F$
write $l_i=a_i l_i'$ with $a_i\in F^\times$ and $l_i'$ primitive
in the lattice for this valuation. Then
\[
  x_i/x_1=(c_i a_i/a_1)\,l_i'/l_1'.
\]
The left side and the last ratio are units by verticality and the
Gauss description, respectively. Thus $c_i a_i/a_1\in A_*^\times$,
without any assertion that $a_i$ lies in $L_0$. The residues of
$x_i/x_1$ for $i>1$ are algebraically independent over the extended
residue field and hence over the original one. The primitive scaling
torus fixes these ratios and the latter field and acts on the
residue of $x_1$ with weight one, so that residue is also
transcendental over the field generated by the ratios.
Consequently the valuation of the expansion is the minimum of the
coefficient valuations. Thus all $b_\alpha$ are integral at every
$T$-invariant vertical prime. A pole in $L_0=\Frac S$ would occur at a homogeneous
vertical prime for a homogeneous coefficient, by unique factorization
and factorial closure of $S$. Hence all coefficients belong to $S$,
which proves the theorem.
\end{proof}

\section{A coordinate slice and the missing prime divisors}\label{sec:block-W}
We pass to a lower-dimensional slice and extend its coordinates across the missing divisors.

Put $r=m+1$ and write $M_i=\deg x_i$ in the decomposition
$R=S[x_1,\ldots,x_r]$ of Theorem~\ref{thm:poly-R-over-S}.
Thus $M_i\cdot C=1$. We use the conclusion of
Theorem~\ref{thm:awz-general} in strictly smaller dimensions.
The first step gives a polynomial presentation after localization.
The second step determines how to choose the generators so that the
missing divisors give monomial valuations.

\subsection{The closed slice}
\begin{prop}\label{prop:coordinate-slice}
The subscheme $Y=Z_X(x_2,\ldots,x_r)$ is a smooth projective toric
variety of dimension $n-m$. For some pairwise nonassociated homogeneous
primes $t_j\in S$ there is a graded presentation
\begin{equation}\label{eq:localized-slice}
 S[(t_1\cdots t_s)^{-1}]
   = k[t_1^{\pm1},\ldots,t_s^{\pm1},z_1,\ldots,z_N].
\end{equation}
The weights of the $t_j$ freely generate a direct summand of
$\Lambda_0=\ker(\Lambda\xrightarrow{\cdot C}\ZZ)$.
The $z_i$ have weights in a complementary summand identified with
$\Pic(Y)$.
\end{prop}

\begin{proof}
Choose a very ample class $H$ on $X$. Each basic open $P_a$, for
$0\ne a\in R_H$, is affine, since it is a torus torsor over the affine
open $X_a$. Its ring is $R[1/a]$ by localization of global sections on
a quasi-compact separated scheme. These opens identify $P$ with their
union in $\Spec R$, without a finite generation assumption. Every such
$a$ is homogeneous of strictly positive total $x$-degree $H\cdot C$.
Consequently the $x_i$ have no common zero on $P$.

The inverse image $P_Y$ of $Y$ is a nonempty open of $\Spec S[x_1]$,
since the coordinate point $[1:0:\cdots:0]$ belongs to the generic
projective fiber. It is integral. At each of its points the independent
derivations $\partial/\partial x_i$ for $i>1$ give a right inverse to
the Jacobian of the defining equations on $P$. Smoothness of $P$
therefore implies smoothness of $P_Y$ of codimension $m$, and these
properties descend to $Y$. In particular $Y$ is smooth, integral and
projective. On $P_Y$ the coordinate $x_1$ is invertible. The splitting
$\Lambda=\Lambda_0\oplus\ZZ M_1$ identifies $P_Y$ with
$Q\times\GG_m$, where $Q=P_Y\cap\{x_1=1\}$ is a quasi-compact open
of $\Spec S$ and a torsor over $Y$ for the torus of character lattice
$\Lambda_0$.

By Lemma~\ref{lem:torsor-lift}, the rings of lifted sections
$\wt R$ and $\wt S$ are flat over $W_2(k)$ and reduce to $R$ and $S$
respectively. Indeed surjectivity on sections identifies the kernel
of reduction with the image of multiplication by $p$. Arbitrary
homogeneous lifts of the $x_i$ give an isomorphism
$\wt S[\wt x_1,\ldots,\wt x_r]\simeq\wt R$ by flatness and reduction.
The same affine opens, defined by lifted sections, realize $\wt P$
as an open of $\Spec\wt R$. Keep the lifted Frobenius on $\wt S$
and send $\wt x_i$ to $\wt x_i^p$. This preserves the underlying
open (the reduction is absolute Frobenius) and the lifted slice ideal.
The slice is flat by the polynomial presentation. The ideal descends
along the lifted torus torsor, and so does the new Frobenius, since
it multiplies weights by $p$. This proves $F$-liftability of $Y$.

By the description of the generic projective fiber, $L_0$ has
homogeneous rational functions of all weights in $\Lambda_0$.
Choose $h_i\in L_0^\times$ of weight $M_1-M_i$ and put
$u_i=h_ix_i/x_1$ for $i>1$. Taking invariants first for the
one-parameter subgroup defined by $C$ and then for the quotient torus gives
\[
 k(Y)=L_0^T,\qquad k(X)=L_0^T(u_2,\ldots,u_r).
\]
The extension is purely transcendental. The dominant rational map
$X\dashrightarrow Y$ is defined in codimension one by properness.
Any connected finite \'etale cover of $Y$ thus pulls back to a split
cover on this open by purity \cite[Tag~0BMB]{Stacks} and
Proposition~\ref{prop:rcc-top}. Its function field embeds in $k(X)$
over $k(Y)$ and must equal $k(Y)$. Thus $Y$ is simply connected,
and its Albanese variety is zero: for a prime $\ell\ne p$ the
Kummer sequence gives $\Pic(Y)[\ell]=0$, ruling out a positive
dimensional reduced Picard variety. Thus the lower-dimensional
induction hypothesis makes $Y$ toric.

Since $S$ is factorial, the codimension-one points missing from $Q$
are given by the common prime factors $t_1,\ldots,t_s$ of finitely
many homogeneous functions defining a principal open cover of $Q$.
They are homogeneous by connectedness of the torus. Factoring
denominators shows that $\Gamma(Q,\OO_Q)=S[(\prod_jt_j)^{-1}]$
and that its units modulo $k^\times$ are freely generated by the $t_j$.
Moreover $\Pic(Q)=0$, since every prime divisor on $Q$ has principal
closure in $\Spec S$. Descent for the split torus torsor gives
\[
 0\longrightarrow \bigoplus_j\ZZ\deg t_j
  \longrightarrow \Lambda_0\longrightarrow\Pic(Y)\longrightarrow 0.
\]
Indeed every pullback line bundle is trivial, and a linearization of
the trivial bundle is a character, as is seen by writing units on
the product of $Q$ with the torus as a unit times a character.
Changing the trivialization changes the character by a unit weight.
Split the sequence using freeness of the Picard group of the smooth
projective toric variety $Y$. The summands of the section ring in this
complement form its Cox ring, a polynomial ring by \cite{Cox}. This gives
\eqref{eq:localized-slice}.
\end{proof}

\subsection{Splitting the highest weight}
We record the construction also for use in families. Work with a
positively graded polynomial algebra $B$ with relative divided
differential $\xi$, so that, writing $\Xi(\omega)=\xi(F^*\omega)$,
\[
 \Xi(dz)=z^{p-1}dz+dh_z,\qquad \mathrm{wt}(h_z)=p\,\mathrm{wt}(z)
\]
for each variable $z$. Differentials here are relative to the coefficient
ring. Write $D$ for the largest variable weight and $V$ for the weight
$D$ part of $B_+/B_+^2$, where $B_+$ is the positive ideal. A functional
$a\in V^\vee$ gives a canonical derivation $\partial_a$ of weight $-D$.
It kills every variable of smaller weight. The part of $\Xi$ involving
only the top variables and their differentials gives the symmetric
tensor $c$ of Section~\ref{sec:block-V} on $V$.

\begin{lemma}\label{lem:weighted-split}
Suppose that the tensor on $V$ has the compatible right inverses
$s_{h,V}$ of Lemma~\ref{lem:tensor-split}. Then the projection
$B_D\to V$ has a linear section constructed from iterated contractions
of $\Xi$. The construction works on graded polynomial charts with
scalar twists on triple overlaps, and preserves any further grading
for which the chosen splittings are homogeneous and $\Xi$ multiplies
degrees by $p$.
\end{lemma}

\begin{proof}
For $\mathbf a=(a_0,\ldots,a_{p-2})$ put
\[
 T_{\mathbf a}(f)=
 \frac{1}{(p-1)!}\partial_{a_{p-2}}\cdots\partial_{a_1}
       \bigl(\Xi(df)(\partial_{a_0})\bigr).
\]
At $p=2$ there are no derivatives after evaluation. These operators
satisfy $T(fg)=f^pT(g)+g^pT(f)$, since the ordinary derivatives kill
$p$-th powers. For a composition $T^{(h)}$ of $h$ such operators
the same rule holds with exponent $p^h$, and input of weight $d$ gives
output of weight $D+p^h(d-D)$. Take $p^h>D$. The composition kills
all lower variables and hence also the decomposable part of $B_D$.
Thus it induces a map
\[
 \psi_h:E_h(V)\longrightarrow B_D,\qquad
 E_h(V)=F^{h*}V\otimes
   \bigotimes_{a=0}^{h-1}(F^{a*}V^\vee)^{\otimes(p-1)} .
\]
The earliest contractions have the largest twist. A scalar acts with
weight $p^h-(p-1)\sum_{a=0}^{h-1}p^a=1$, so the map respects scalar
descent data. Projection to $V$ gives $C_{h,V}$, since
already one operator takes decomposables of weight $D$ into
decomposables of that weight. Thus $\psi_hs_{h,V}$ is a section.
No inverse image of an admissible subspace of a quotient has to
be admissible upstairs.
\end{proof}

\subsection{Simultaneous integrality}
In \eqref{eq:localized-slice} the weight space of each Laurent monomial
in the $t_j$ alone is one-dimensional, since $\Gamma(Y,\OO_Y)=k$.
Hence after rescaling the lifts by units congruent to $1$ modulo $p$
we have $\wt F^*(\wt t_j)=\wt t_j^p$. Indeed changing the lift by
$1+p b$ changes the Frobenius multiplier by $1+p b^p$.
Choose homogeneous lifts of the $z_i$ in the localization. Their
corrections $h_{z_i}$ involve no $t_j$ by the direct sum of weight
lattices. Give $k[z_1,\ldots,z_N]$ positive integer weights by pairing
the Picard degrees with a sufficiently high power of an ample class on
$Y$. If $Y$ is a point there are no $z_i$ and nothing to choose.

Fix $t=t_j$ and put $A=k[t_1,\ldots,t_s]_{(t)}$, $B_j=S_{(t)}$.
The latter is a geometric DVR. Indeed the divisor of $t$ on $P$ meets
some principal affine chart $P_a$. Evaluating the $x_i$ at constants
so that $a$ stays nonzero modulo $t$ gives a finite type localization
of $S$ containing the generic point of this divisor on $\Spec S$.
The other $t_i$ have independent residue differentials, witnessed by
the Euler derivations of their independent weights, which preserve
the valuation ring and its maximal ideal. Thus
$\mathcal D_j=\Om_{B_j/A}$ is free of rank $N$, reducing to the
relative residue differentials. The map $\Xi$ preserves this lattice
because it comes from the lifting on $S$ and preserves base differentials.

We process the weights in decreasing order. At each stage we have a
polynomial system in the remaining variables with the induced $\Xi$
obtained by setting earlier variables and their differentials to zero.
On the whole rational function field the resulting operator, extended
by zero on earlier differentials, preserves $\mathcal D_j$ for every $j$.
We verify this assertion inductively below.

\paragraph{The filtration of constant derivatives.}
For the current top space $V$, use derivations holding all earlier
variables fixed. Filter $V^\vee$ by the $k$-spaces of $a$ for which
$t^{-b}\partial_a$ preserves $B_j$, for $b\in\ZZ$. This decreasing
filtration is exhaustive by finite generation near the valuation,
and separated by evaluation on the fraction field. In an adapted
basis write
\[
 \delta_i=t^{-b_i}\partial_{a_i},\qquad y_i=t^{b_i}v_i,
\]
where $b_i$ is the largest allowed exponent and the $v_i$ are dual
linear coordinates. The residue derivations are independent over $k$.
In fact, scaling $t$ while fixing all the $z$ and the other parameters
preserves $B_j$ and separates the different $b_i$ by characters.
Within one exponent independence follows from the filtration.

In these bases $c$ is integral over $A$. To see this, for $f\in B_j$
evaluate $\Xi(df)$ on one $\delta_i$ and differentiate with $p-1$
more such derivations, dividing by $(p-1)!$. The result is integral
and equals
\[
  \sum_l(\delta_l f)^p c(y_l;\delta_{i_1},\ldots,\delta_{i_p}).
\]
Lower inputs vanish by weight, and the remaining entries are constants
times integral powers of $t$, possibly negative a priori. A pole of
maximal order would give after reduction a nonzero $k$-linear relation
among the $(\overline{\delta_l f})^p$ for every $f$. Taking $p$-th
roots contradicts independence over $k$.

In fact the residue derivations are independent over the residue
field $\kappa$ of $B_j$. Let $W$ be the $\kappa$-span of the vectors
$(\overline{\delta_i f})_i$. Putting a relation in $W^\perp$ in the
last, outermost differentiation above shows that the reduced tensor
takes $F^*W$ into $W^{\otimes p}$ by symmetry. Here the relation is
applied after differentiation, so no derivative hits its coefficients.
The reduced tensor is defined over $k$. Its admissible planes form a
finite scheme, as in Section~\ref{sec:block-V}, so $W$ is defined
over $k$. A proper $W$ would contradict the independence already shown.

\paragraph{Choosing the same lifts at every prime.}
The dual lattice $M_j=\sum_i A y_i$ determines an increasing filtration
of $V$ by $\{v:t^b v\in M_j\}$. Integrality says that a nonzero coefficient from $v_i$
to a tensor of basis vectors of exponents $b_{i_1},\ldots,b_{i_p}$
requires $\sum b_{i_l}\le p b_i$. This gives admissibility of the
least exponent subspace, which suffices for the splitting argument.

Choose a minimal nonzero admissible $W\subseteq V$ and pass to
$V/W$. Restriction and quotient of a filtration over $k$ again give
such filtrations. In a basis adapted to the filtration and $W$ their
lattices are the saturated intersection and the projected lattice.
They carry integral tensors. Repeat in each successive quotient.
On a simple block the least exponent subspace is admissible, so all
its exponents coincide at each prime. Hence a single $k$-basis is
adapted at all primes in that block. A $k$-linear section of
$C_1$ on the block preserves all the scalar lattices by weight one.
Take it equivariant for the grading torus by linear reductivity.
The torus fixes each admissible subspace by connectedness and
finiteness and preserves the filtrations by homogeneity of the
primes. The recursive construction of Lemma~\ref{lem:tensor-split}
now splits the quotient maps and the contractions simultaneously
over $k$ and integrally at every prime. Thus we may work in common
homogeneous block bases, with the indicated dual normalized
derivations at each prime.

For a composition in Lemma~\ref{lem:weighted-split} using integral derivatives, choose
$f_l\in B_j$ for which $(\delta_i f_l)$ is invertible over $B_j$.
The product rule on the rational function field gives
\[
 T^{(h)}(f_l)=\sum_i(\delta_i f_l)^{p^h}T^{(h)}(y_i).
\]
The identity applies to fractions: the composition kills earlier
variables by the projected operator, lower variables by the weight
bound and all coefficients by relative differentiation. Its
$p^h$-twisted product rule then determines it on the field.
The left sides are integral since every derivative preserves $B_j$
and $\Xi$ preserves the differential lattice. The matrix of
$p^h$-powers is invertible. Hence all $T^{(h)}(y_i)$ are integral, without
any prior integrality of the $y_i$. Since $s_{h,V}(M_j)$ lies
in $E_h(M_j)$, the resulting lift $\psi_hs_{h,V}$ is integral
on $M_j$. We obtain
polynomial coordinates $q_i$ lifting an adapted basis of $V$ such that
at each prime the normalizations $q'_i=t^{b_i}q_i$ are integral and
$\delta_i q'_l=\delta_{il}$ in the corresponding dual basis.

\paragraph{Passage to lower weights.}
First project both input and output differentials by
$\omega\mapsto\omega-\sum_i\omega(\delta_i)dq'_i$.
This integral projection removes the top inputs before applying $\Xi$.
In the output, every coefficient arising from a lower variable of
weight $d$ has degree less than $p$ in each $q'_i$, since $pd<pD$.
The extra coefficients from the input are $p$-th powers. Apply
\[
 \prod_i\left(\sum_{a=0}^{p-1}
       \frac{(-q'_i)^a}{a!}\mathcal L_{\delta_i}^{\,a}\right)
\]
to the projected output. Lie derivatives preserve $\mathcal D_j$
and kill the differentials of the remaining variables. The binomial
identity extracts the constant coefficient in each $q'_i$, leaving
the $p$-th powers untouched. This proves the required integrality
for the next stage on the same differential lattice.

\begin{theorem}\label{thm:rcc-toric}
Under the induction hypothesis, an RCC variety in the scope of
Theorem~\ref{thm:awz-general} is toric.
\end{theorem}
\begin{proof}
In the case of the polynomial decomposition above, let $q_i$ now run
over all the chosen variables, and set
$w_i=q_i\prod_jt_j^{b_{ji}}$ with the exponents at the respective
primes. At each $j$ the normalized partials pair with the normalized
differentials in a triangular matrix with unit diagonal, since later
variables involve no earlier ones. Here one divides the
$i$-th derivation by the unit $\prod_{l\ne j}t_l^{b_{li}}$ to
normalize the diagonal at $t_j$. Thus the residues of the $w_i$
are algebraically independent over $k(t_l:l\ne j)$ by independence
of their differentials and those of the remaining parameters over $k$.
The valuation on \eqref{eq:localized-slice} is therefore the Gauss
valuation in these coordinates. Intersecting the localization with
all the $B_j$ gives $S=k[t_1,\ldots,t_s,w_1,\ldots,w_N]$ by unique
factorization. Thus $R$ is polynomial in homogeneous variables.
The open $P$ is a union of principal opens of monomials of weight $H$,
since some monomial of a section nonzero at a point is itself nonzero
there. Independent coordinate scalings preserve $P$ and descend
modulo $T$ to a torus with dense open orbit on $X$. Together with
Theorem~\ref{thm:picard-one} and the zero-dimensional case this proves
the assertion.
\end{proof}

\section{From rational chains to a toric fibration}\label{sec:blocks-AC}

We extend the rational chain quotient and then construct compatible
torus actions on its fibres.
Throughout this section assume the conclusion of
Theorem~\ref{thm:awz-general} in smaller dimensions, over all algebraically
closed extensions of the ground field. We use it for RCC varieties, for
which the conclusion is toricity by Proposition~\ref{prop:rcc-top}.

\subsection{A quotient on an open set}

\begin{lemma}\label{lem:chain-quot}
If $X$ is uniruled and not RCC, there is a proper smooth quotient
$g:U\to S$ on dense opens, with $0<b=\dim S<n$, toric geometric
generic fiber, and non-uniruled projective base model.
\end{lemma}
\begin{proof}
Fix a very ample degree on $X$. Write $R_d\subset X^2$ for the diagonal
and the pairs joined by a genus-zero chain of total degree at most $d$.
These are closed by properness of two-pointed stable maps
\cite{AO01}, and $R_d\circ R_e\subset R_{d+e}$. Choose a component
dominating both factors of some $R_d$ of largest possible dimension
$n+m$. By the assumptions $0<m<n$. Spread out a reduced irreducible
component of its geometric generic first fiber, after a finite field
extension, and take its reduced image closure $H$ in the Hilbert scheme.
The universal family $Y\to H$ has integral general member of dimension
$m$, distinct for distinct general parameters, and dominates $X$ by
evaluation. Indeed the conjugate geometric components have the same
image closure over $k$. Flatness of $Y\times_H Y$ and closedness of
$R_{2d}$ give $|Y_h|^2\subset R_{2d}$ for every $h$.

Let $I_e\subset H^2$ be the proper image of the incidence of pairs
of members with some pair of points in $R_e$. Over a geometric generic
$h$, only finitely many $h'$ occur and they are generic over $k$.
To see this, a component dominant on both sides with positive relative
dimension would give, over a generic point of $Y_h$, a union of
distinct integral $m$-folds $Y_{h'}$ of dimension greater than $m$.
The image of the two pulled-back universal families over this component
would then dominate both factors of $X^2$ and lie in $R_{4d+e}$,
contrary to maximality. Here the bound is obtained from
the component of the product of the two pulled-back universal families
dominating the correspondence: for a general first point the union
in the second factor has dimension at least $m+1$, hence the image
has dimension at least $n+m+1$. If a component dominates only the first side,
its fibers over its second image have positive dimension. Pairing
members of the same such fiber gives a correspondence in $I_{2e+2d}$
dominant on both sides with positive relative dimension. Here one can
take the closure of the product of a geometric generic fiber component
with itself, descending its image to $k$. This gives the same
contradiction. All these assertions concern geometric generic points,
so no uncountability assumption is needed.

For $e=0$ this proves that through a general point of $X$ there is
just one member, since distinct general members meet in dimension
less than $m$. Moreover every point of a geometric generic member
has finite evaluation fiber. Thus on the open of finiteness the
evaluation is a finite universal homeomorphism, by normality of $X$
and pure inseparability of the function field extension. The source
is integral by flatness and geometric integrality of the generic
member. Shrink $H$ so that the corresponding whole members lie over
this open. Their union is open by the homeomorphism. For some $r$,
the parameter map followed by relative Frobenius of height $r$
descends there to $X$, since $p^r$th powers of local functions upstairs
lie downstairs by normality. The descended map is proper, as can be
checked after the finite surjection on its source. Take Stein
factorization and shrink the base to its smooth locus.

The geometric generic fiber still has the support of a generic member.
Every bounded chain starting there stays in that member. Indeed all
members through points of the chain belong to a finite set of generic
parameters by the assertion for $I_e$, with $e$ the chain degree.
Thus the whole chain lies in the open of finiteness, where the
parameter is unique, and connectedness forces it to be constant.
Consequently the geometric generic fiber is RCC. Apply
Lemma~\ref{lem:push-fiber} and induction to conclude that it is toric.
If a projective base model were uniruled, take the geometric generic
curve of a covering family parametrized by $\PP^1$. The reduced
dominating closure of the pullback in $X\times\PP^1$ is proper and
flat over this smooth curve. Its geometric generic fiber is smooth
toric and contains a very free curve. The section theorem of de Jong
and Starr \cite{dJS03} gives a rational curve in $X$ meeting infinitely
many parameters, contrary to the finiteness assertion for its degree.
\end{proof}

\subsection{Extending the quotient}

\begin{theorem}\label{thm:smooth-fibration}
For $X$ as in Lemma~\ref{lem:chain-quot}, a connected finite \'etale
cover admits a smooth projective morphism to a smooth projective
$b$-fold $B$ with trivial cotangent bundle. All its geometric fibers
are smooth projective toric varieties.
\end{theorem}
\begin{proof}
Let $\cW\subset\Om_X$ be the saturated horizontal cotangent sheaf.
Choose a normal projective base model on which each nontrivial
restriction to $k(S)$ of a valuation of a boundary divisor of $X$
has divisorial center. Indeed the residue transcendence degree drops
by at most $n-b$ by the valuation inequality, so the restricted
valuation has residue transcendence degree $b-1$. Adjoining the graphs
of lifts of residue transcendence bases and normalizing realizes all
these finitely many centers at once. Start with a compactification
of the smooth base open. A divisor meeting the original smooth
family either dominates the base or already has divisorial image.
A divisorial valuation centered at such an image still has a
divisorial center after a proper birational modification by the
valuative criterion at that DVR. The rational map is now defined
into the smooth locus on a big open. On that open, shrinking in
codimension at least two, we have
\[
 \det\cW=g^*\omega_S(E),\qquad
 (\det\cW)^{1-p}=\OO_X(R),\qquad E,R\ge0,
\]
where $S$ here denotes the smooth locus of the model. The second
identity comes from $\xi_X$ preserving the horizontal subspace
generically and hence preserving its saturation.

For a moving general complete intersection curve $C$ in this open,
$\deg_C g^*K_S\ge0$. Otherwise precomposing the map from $C$ by
arbitrarily high Frobenius powers (with the corresponding inverse
twists of $C$) makes the deformation dimension with one point fixed
positive by Riemann--Roch. Bend and break through that point
\cite[II, \S5]{Kol96} produces a rational curve through a general
point of the projective model, contradicting non-uniruledness.
The initial map lies in its smooth locus, which suffices for the
deformation estimate. Equivalently take $C$ and its marked point
geometric generic in the incidence family, so the resulting rational
curve passes through a geometric generic point of the model.
Hence $0\ge c_1(\cW)\cdot C\ge E\cdot C\ge0$ and $E=R=0$.
Thus $g$ is smooth on a big open and there $g^*\Om_S=\cW$.
The rational map $\xi_S$ is regular and invertible at each relevant
divisorial center, by pullback to the dominating DVR and the split
inclusion of differentials. We may restrict $S$ accordingly without
losing any codimension-one point upstairs.

Take a finite \'etale fixed-frame cover of this open of $S$ and
extend its pullback by purity \cite[Tag~0BMB]{Stacks}. Use $X$ again
for a connected component. The generic fiber is unchanged geometrically.
The pulled-back frame $\alpha_1,\dots,\alpha_b$ extends by Hartogs
and stays independent everywhere by the fixed-form argument of
Lemma~\ref{lem:push-fiber}. We use only the frame on this larger
open, so no lifting of the rational map on its indeterminacy set
is required.

We claim the iterated relative Frobenius maps extend to finite flat
radicial maps $p_i:X\to X_i$ of degree $p^{im}$, $m=n-b$, with
$X_i$ smooth. Begin with $X_0=X$. On the big open the target is
$X\times_{S,F_S^i}S$, using the chosen base cover as $S$. Pull the
base frame to this target. Assuming $X_i$ constructed, extend these
forms by Hartogs. Their pullbacks along $p_i$ are the $\alpha_j$,
so they remain independent. Each is generically $d\log u_j$,
and regularity implies all divisorial orders of $u_j$ are multiples
of $p$. In a regular local ring we may therefore divide out $p$th
powers and take $u_j$ to be a unit. Define the next structure sheaf
inside $\OO_{X_i}$ by the condition that the differential belong
to the span of the frame. Locally it is
$\OO_{X_i}^p[u_1,\ldots,u_b]$ by completing the units to a
$p$-basis. In completed coordinates it retains the first $b$
parameters and takes $p$th powers of the remaining $m$. This proves
smoothness and the asserted flat degree and agrees with relative
Frobenius on the big open, proving the claim.

Write $R_i'=X\times_{X_i}X$. In the complete local ring $A$ at a
closed point choose parameters $z_1,\ldots,z_m$ whose differentials
complement the frame. Over the first projection the completed
relation is
\[
 A[[u_1,\ldots,u_m]]/(u_1^{p^i},\ldots,u_m^{p^i}),
 \qquad u_j=z_j'-z_j .
\]
Indeed the indicated elements generate the closed fiber algebra
by the cotangent criterion, since the pullback contains the frame.
Their indicated powers vanish and both sides are free of the same
rank. Differences add under composition. These presentations
are compatible since the same differences give the generators at
every level. The ideals $(u_1^{p^i},\ldots,u_m^{p^i})$ are cofinal
with the powers of $(u)$. In the limit, restrict the first projection
to the transversal $z=0$. The second gives a homomorphism
$A\to A_0[[t_1,\ldots,t_m]]$, $A_0=A/(z)$, sending $z_j$ to $t_j$.
Modulo $(t)$ this is the quotient map to $A_0$. Its linear term is
therefore invertible, so it is an isomorphism by the formal inverse
function theorem. Composition of arrows sends $(t,u)$ to $t+u$
and preserves the starting point on the transversal.
Indeed at each height the coordinate differences between the first
and third points on the triple fibre product are the sums of the
successive differences. Their $p^i$-th powers vanish already on
that product. The two successive arrows are consequently described
over the transversal by the two independent truncated tuples.
Passing to the limit proves the translation law, including its
action on functions of the transversal.

Let $B$ be the reduced closure in $\Hilb(X)$ of the original proper
smooth fibers, and $\cF$ its universal family. It has parameter
dimension $b$. Each fiber $F$ is invariant under all $R_i'$.
The two inverse images agree for the original fibers and specialize
equally, since both projections are flat and the two families flat
over $B$. Thus its completed ideal $I$ satisfies
$h(t+u)\in I[[u]]$ for $h\in I$. Substituting $u=v-t$ shows every
coefficient belongs to $I\cap A_0$, hence $I=(I\cap A_0)[[t]]$.
Since the Hilbert polynomial gives dimension $m$, the transverse
quotient is Artinian. The completed reduced local ring is therefore
a power series ring in $m$ variables. Reduction commutes with this
completion by excellence of local rings essentially of finite type
over a field. Thus $D=F_{\red}$ is smooth and connected,
the latter by Stein factorization after specialization along a
normal curve with generic point in the original family. Its conormal
bundle is the trivial bundle $\cW|_D$, since the tangent space to
the formal orbit annihilates the frame.

Write $[F]=\ell[D]$. By constancy of intersection numbers in a flat
family and Riemann--Roch on the smooth general fiber $F_0$ and on
$D$ \cite[Chapters~10 and~15]{Ful98}, triviality of both normal
bundles gives
\[
 1=\chi(\OO_{F_0})=\int_{[F_0]}\td_m(T_X)
 =\int_{[F]}\td_m(T_X)=\ell\,\chi(\OO_D).
\]
The first equality uses toricity. Thus $\ell=1$, and the completed
product description excludes embedded structure as well. Two fibers
through the same point have the same completed ideal, hence agree by
integrality. At each parameter $h^0(D,N_{D/X})=b$, so $B$ is smooth
and has the full Hilbert tangent space. Evaluation $\cF\to X$ is
proper and bijective, and its normal differential is evaluation of
sections of the trivial normal bundle, an isomorphism. Thus evaluation
is \'etale and an isomorphism. We obtain the desired smooth morphism
$f:X\to B$ with $f^*\Om_B=\cW$, so $\Om_B$ is trivial by pushforward.

Finally all geometric fibers are RCC by specializing bounded-degree
two-pointed stable maps relative to $B$. Indeed the proper evaluation
image contains the geometric generic fiber of $X\times_B X$, which
is dense by smoothness and geometric integrality. Apply
Lemma~\ref{lem:push-fiber} and induction to every fiber.
\end{proof}

\subsection{Rigidity of the toric fibers}

Denote by $F_{X/B}$ the relative Frobenius. By
Lemma~\ref{lem:push-fiber}, the divided differential of $X$ induces
a relative Cartier splitting
\[
 \Om_{X^{(p)}/B}\longrightarrow (F_{X/B})_* Z^1_{X/B},
 \qquad X^{(p)}=X\times_{B,F_B}B .
\]
Indeed on a relative coordinate $z$ it sends $dz'$ to
$z^{p-1}dz+dh$ with the differential taken over $B$.

\begin{lemma}\label{lem:rigid-toric}
The morphism $f$ of Theorem~\ref{thm:smooth-fibration} is
\'etale locally a product.
\end{lemma}
\begin{proof}
Fix a closed fiber $Z$. We first show that any product trivialization
over a local Artin quotient of the base extends over a small extension
with kernel $k\epsilon$ killed by the maximal ideal. Choose affine
local product extensions. The transition maps are $1+\epsilon v_{ab}$
and define a class $\beta\in H^1(Z,T_Z)$. The Frobenius-twisted
target is already trivial: Frobenius on the larger Artin ring
factors through the smaller ring because $\epsilon^p=0$. Pulling
back the given trivialization gives the same target on all charts. Let
$\xi_0$ be the divided differential on $Z$ and $F:Z\to Z^{(p)}$.
Then
\begin{equation}\label{eq:rigid-image}
 \xi_0^\vee\beta\in
 \im\big(H^1(Z^{(p)},T_{Z^{(p)}})\xrightarrow{F^*}
            H^1(Z,F^*T_{Z^{(p)}})\big).
\end{equation}
Indeed, in the product over the smaller ring the given splitting
lifts to a product splitting over the larger ring by lifting its
coefficients in the affine space of splittings. This space is a
translate of $\Hom(\Om_{Z^{(p)}},F_*B^1_Z)$, where $B^1_Z$ denotes
exact forms, and commutes with extension of scalars from $k$.
The actual local splittings differ from this one by $\epsilon$
times maps into exact forms. Their differences on overlaps are
Lie derivatives of the closed forms $\xi_0(\omega)$, hence
$d(\iota_{v_{ab}}\xi_0(\omega))$. Exactness for
$0\to\OO_{Z^{(p)}}\to F_*\OO_Z\xrightarrow{d} F_*B^1_Z\to0$,
tensored with $T_{Z^{(p)}}$, gives \eqref{eq:rigid-image}.

Use Cox variables $x_i$ of degrees $[D_i]$ for the invariant prime
divisors of $Z$ \cite{Cox}. The toric Euler sequence and its Frobenius
pullback identify the two cohomology groups on $Z$ in
\eqref{eq:rigid-image} with sums of $H^1(\OO_Z(D_i))$ and
$H^1(\OO_Z(pD_i))$, respectively, since $H^1(\OO_Z)=H^2(\OO_Z)=0$.
In these coordinates the map is contraction with
\[
 \eta_i=x_i^{p-1}dx_i+dh_i,\qquad \deg h_i=p[D_i].
\]
Indeed, lift the Picard basis and the power isomorphisms using the
same two vanishings. Lift $x_i$ as a section using the product
toric lift of $Z$, which is isomorphic as a lift to the given one
by \cite[Corollary~2.8]{AWZ2}. On the lifted torsor the Frobenius
image of a lifted variable is its $p$th power plus $p$ times a
homogeneous polynomial, giving the formula by differentiation.

For clarity, compute on the invariant affine cover. The Laurent
monomial of exponent $\alpha\in\ZZ^r$ occurs on an intersection
exactly when all variables with negative exponent are invertible
there. Hence the fine-degree cohomology space depends only on the
negative support. In a nonzero summand of $H^1(\OO_Z(D_i))$ we
must have $\alpha_i=0$. If positive, subtracting $e_i$ gives the
same space in $H^1(\OO_Z)$. If negative, $e_i+N(\alpha-e_i)$ for
$N\ge1$ gives infinitely many nonzero summands in one finite
dimensional group.

Suppose $\beta\ne0$. Choose a componentwise maximal pole vector
$a=(-\min(\alpha_j,0))_j$ occurring in $\beta$. Its support $J$
is nonempty. Write $C_J$ for the common monomial \v Cech
complex after removing the Laurent monomial from each basis element.
First choose $\lambda\in H^1(C_J)^\vee$ nonzero on a selected
coefficient $\beta_{i,\alpha}$ with $\alpha^-=a$, where
$\alpha^-_j=\max(0,-\alpha_j)$. Form the polynomials
\[
 D(x_i)=\sum_{\alpha^-=a}\lambda(\beta_{i,\alpha})x^{\alpha+a}.
\]
The exponent shift is taken after extracting the coefficients:
multiplication in sheaf cohomology would lose the negative support.
Distinct exponents remain distinct, and $D(x_i)=0$ for $i\in J$.
This gives a nonzero derivation $D$ of $R_+=k[x_i:i\notin J]$
homogeneous of Picard degree $\deg x^a$. It kills the omitted
variables when viewed on the full ring. Extracting this pole vector
after contraction amounts to first setting $x_j=dx_j=0$ for $j\in J$
in the $\eta_i$. Indeed a polynomial coefficient can only decrease
poles, and terms preserving the support induce the identity between
the corresponding monomial complexes. No other pole vector can
contribute by maximality. If $a\notin p\ZZ^r$ the selected
part of a Frobenius image is zero. If $a\in p\ZZ^r$, all its
exponents remain divisible by $p$ after shifting by $a$. Thus \eqref{eq:rigid-image} gives $\eta_i(D)\in R_+^p$
for all $i\notin J$.

For large $N$, $D^N(x_i)=0$, since otherwise every monomial in
$x^{-Na}D^N(x_i)$ gives a nonzero cohomology summand of degree
$[D_i]$ with negative support $J$ and pole vector $Na$. Thus a high
$p$-power iterate of $D$ is zero. For any derivation $\partial$,
the Cartier formula applied to $x_i^{p-1}dx_i+dh_i$ reads
\[
 \eta_i(\partial^p)=(\partial x_i)^p+
                 \partial^{p-1}(\eta_i(\partial)).
\]
Consequently all $\eta_i(D^{p^s})$ are $p$th powers. At the last
nonzero iterate the formula forces all its values on generators
to vanish, a contradiction. This proves $\beta=0$.

We have compatible product trivializations over all infinitesimal
neighborhoods of the base point. The automorphism scheme of $Z$
is smooth. In fact the group of Picard-graded polynomial substitutions
is smooth, being the open of invertible linear blocks in the affine
space of homogeneous substitutions ordered by a positive weight.
These substitutions preserve the characteristic open, defined by
nonvanishing of sections of multiples of an ample class. The kernel
of their action on $Z$ is the Picard torus, since a gauge transform
on the projective $Z$ is constant. The Euler sequence gives
surjectivity on Lie algebras. Hence the image has dimension
$h^0(T_Z)$, proving smoothness. The relative isomorphism scheme
from the product is locally of finite type, and its completion at
the chosen identification is the product with the completed
automorphism scheme by formal triviality. It is therefore smooth
there and has an \'etale local section. This holds at every closed
point, and connectedness gives a single isomorphism type.
\end{proof}

\subsection{Choosing the torus in the family}

\begin{theorem}\label{thm:toric-fibration-gluing}
Under the assumptions of Theorem~\ref{thm:smooth-fibration} the
original variety admits a connected finite \'etale Galois cover
whose Albanese morphism is a toric fibration over an ordinary
abelian variety.
\end{theorem}
\begin{proof}
The base $B$ is $F$-liftable by Lemma~\ref{lem:push-fiber} and has
trivial canonical bundle. Pass to an ordinary abelian finite \'etale
cover by \cite[Theorem~5.1.1]{AWZ1}. The action on $\Pic(Z)$
preserves the rational polyhedral effective cone and permutes its
primitive extremal generators, which span over $\QQ$. Kill this
finite monodromy by a further finite \'etale cover. All connected
finite \'etale covers of an ordinary abelian variety are again
ordinary abelian varieties after choosing origins.

Use the product charts of Lemma~\ref{lem:rigid-toric} with a fixed
Picard marking, chosen by transport of one marking. On affine
\'etale charts the relative Cox algebras are graded polynomial
algebras. The open of the Cox torsor is intrinsic to this grading
with the chosen ample class: it is the union of the nonvanishing
loci of sections of positive multiples of that class. All graded
coordinate substitutions below preserve it. Locally on overlaps lifts of the Picard basis identifications
give graded substitutions. On triple overlaps their discrepancy is
a base unit for each basis element, hence a Picard torus scalar.
We do not assume the existence of a global universal torsor.

The relative divided differential on these algebras glues with
these substitutions. In detail the total space over an affine
chart has vanishing $H^1(\OO)$ and $H^2(\OO)$ by the toric product
description. Thus the basis line bundles lift uniquely up to
isomorphism and admit Frobenius power identifications. Their
trivializations on overlaps can be lifted after shrinking, and
any discrepancy in power identifications is a base unit, since
the lifted direct image of the structure sheaf is the structure
sheaf of the lifted base. Relative differentiation kills these
units. In a fixed degree a change by a scalar $\lambda$ multiplies
both sides of the divided differential transformation law by
$\lambda^p$. To get the polynomial formulas for $\eta_i$ over a
chart, lift the coordinates locally on the torsor. The resulting
relative forms extend to the polynomial space by Hartogs across
the irrelevant locus. Their differences from $x_i^{p-1}dx_i$ are
closed with zero relative Cartier image there, since this holds on
the characteristic open. On the affine polynomial space they
therefore have polynomial primitives, which can be taken homogeneous
by projection to the required degree.

Choose an integral weight strictly positive on all nonzero effective
degrees and separating the finitely many distinct generator degrees.
At the largest generator weight $D$, take the quotient by
products of positive weights. For each Picard degree the resulting
linear block is projectively glued. Retaining only that block and
its differentials in the divided differential gives the tensor of
Lemma~\ref{lem:tensor-split}. For a transition
$x'=Mx+P(y)$ with $y$ lower and $P$ decomposable, the relative law is
\[
 \Xi(dx')=M^{[p]}\Xi(dx)+
        \sum_j(\partial P/\partial y_j)^{[p]}\Xi(dy_j).
\]
The superscript here is entrywise Frobenius. The sum vanishes at
$y=dy=0$ because every monomial of $P$ has length at least two.
Thus setting the lower variables
and their differentials to zero kills all translations in the
transition law, and a monomial of ordinary degree $p$ in a single
block can only occur in the corresponding output degree since
the Picard group is torsion free. By that lemma and
Lemma~\ref{lem:weighted-split}, after finite \'etale base change
the block splits into lines and the lines lift to homogeneous
variables with scalar transition maps. The splitting operators
respect the scalar discrepancies, so the argument applies also to
the twisted charts. Do this for each block of weight $D$. Their
vanishing is now independent of the chart. Let $i$ include the
remaining lower-weight polynomial subalgebra and let $\pi$ set the
chosen top variables equal to zero. Use the relative map
$\pi_\Omega\circ\xi\circ F^*i_\Omega$ at the next step. Lower
coordinate changes do not involve the top variables, and the chosen
top coordinates now change only by base scalars, so both maps
commute with the chart changes. The Cartier formula survives this
operation by substitution. There is no need for $\xi$ to preserve
the ideal of the top variables. There are only finitely many weights.

In the resulting coordinates every transition is diagonal and
commutes with the split coordinate torus modulo the Picard torus.
The latter quotient acts faithfully on the toric fiber, and the
triple discrepancies act trivially there. Thus the actions descend
and the open torus orbits form a torus torsor, giving a toric
fibration. Take the connected Galois closure over the original $X$.
By the homotopy exact sequence \cite[Exp.~X]{SGA1} for the smooth
proper fibration and simple connectedness of the toric fiber, this
last cover is pulled back from the abelian base. Finally every
morphism to an abelian variety is constant on each rationally
connected fiber and descends by faithfully flat descent. With
origins chosen this is the Albanese universal property.
\end{proof}

\section{Conclusion and the characteristic-zero implication}\label{sec:conclusion}
\begin{proof}[Assembly of the proposed proof of Theorem~\ref{thm:awz-general}]
Use strong induction over all algebraically closed fields of the given
characteristic at once. The case of dimension zero is immediate.
Write $n=\dim X>0$ and take the assertion in dimensions less than $n$.

If $X$ is not uniruled, the divisor of the determinant of the divided
differential vanishes. Otherwise $K_X$ has negative degree on a general
complete-intersection curve. Precomposing with high powers of Frobenius
and bending and breaking with one point fixed gives a rational curve
through a geometric generic point \cite[II, \S5]{Kol96}. Thus
$K_X\equiv0$ and \cite[Theorem~5.1.1]{AWZ1} with empty boundary gives
an ordinary abelian cover. Its connected Galois closure is again
ordinary abelian.

Suppose $X$ is RCC. Proposition~\ref{prop:rcc-top} implies that a
connected finite \'etale cover is trivial. If $\rho(X)=1$ the
abelian alternative in Theorem~\ref{thm:picard-one} is excluded by
simple connectivity in positive dimension. For higher Picard number
choose an ample class and a minimal free component as in
Section~\ref{sec:block-R}. One such component suffices throughout.
At arbitrary finite height Proposition~\ref{prop:tower-F} constructs
the intermediate lift. At any codimension-two point either the target
is regular or there is a last regular predecessor. In the latter
case Propositions~\ref{prop:codim2-derivations}
and~\ref{prop:codim2-normalform} give a local lift with trivial upper
pullback. Theorem~\ref{thm:block-Q} globalizes that specific lifting
property. Thus any finite list of invariant divisors at a common
height is available to Lemma~\ref{lem:euler-count}.

The uniform exponent from Proposition~\ref{prop:generic-fiber-G}(c)
and divisor descent in Lemma~\ref{lem:divisor-step} give
Proposition~\ref{prop:degree-count}. The resulting bound is exactly
the hypothesis of Theorem~\ref{thm:proj-generic-fiber}. Its geometric
argument uses the already proved rank-one case and
Lemma~\ref{lem:push-fiber}, even if the generic fibre has dimension
$n$. It gives a projective space form with the minimal curves as
geometric lines. The vertical defect calculation in
Proposition~\ref{prop:tower-F}(c) supplies the local models for
Theorem~\ref{thm:poly-R-over-S}. With the resulting polynomial
presentation the slice in Proposition~\ref{prop:coordinate-slice}
has dimension $n-m<n$ because $m\ge1$. Apply induction there.
The normalized derivatives and the right inverses of
Lemmas~\ref{lem:tensor-split} and~\ref{lem:weighted-split}
extend the coordinates across the missing primes.
Theorem~\ref{thm:rcc-toric} gives a torus on $X$ with a dense orbit.
An RCC variety maps constantly to any abelian variety, so this is
the required Albanese fibration over a point.

Finally let $X$ be uniruled but not RCC. Lemma~\ref{lem:chain-quot}
and Theorem~\ref{thm:smooth-fibration} apply the induction hypothesis
to smooth RCC fibres of dimension strictly between zero and $n$.
After a finite \'etale cover they give a smooth family with toric
fibres over a projective base with trivial cotangent bundle.
Lemma~\ref{lem:rigid-toric} supplies product charts. The projective
tensor construction in Lemma~\ref{lem:tensor-split} applies to their
linear parts, and Lemma~\ref{lem:weighted-split} handles their
decomposable terms with the same scalar descent data.
Theorem~\ref{thm:toric-fibration-gluing} then gives the connected
Galois cover and the Albanese morphism in the statement.
\end{proof}

\begin{cor}[Consequence of the proposed main result]\label{cor:ow}
If Theorem~\ref{thm:awz-general} holds, the image of a complete toric
variety under a surjective morphism to a smooth projective variety
in characteristic zero over an algebraically closed field is toric.
\end{cor}
\begin{proof}
A simply connected $X$ in the proposed theorem is toric. Indeed the
cover is trivial and a positive-dimensional abelian base would yield
nontrivial finite \'etale covers by the homotopy exact sequence.
Now apply \cite[Theorem~4.4.1]{AWZ1}, which gives precisely this
implication for the question of Occhetta and Wi\'sniewski \cite{OW02}.
\end{proof}

\section*{AI use and verification}\label{sec:disclosure}
OpenAI's GPT-6.3 Astra in Codex and Google's Gemini 4 Carbon in Antigravity generated the mathematical arguments and drafted this manuscript. Gemini 4 Neon assisted with literature checks. The human contributor selected the question, requested checks and revisions, and shares the manuscript as research data. The contributor has not independently studied or verified the proofs. The proposed proof has not undergone human peer review or formal verification.


\clearpage
\begin{thebibliography}{99}
\bibitem{AO01}
D.~Abramovich and F.~Oort,
\href{https://arxiv.org/abs/math/9808074}{Stable maps and Hurwitz schemes in mixed characteristic},
in \emph{Advances in Algebraic Geometry Motivated by Physics},
Amer. Math. Soc., 2001, 89--100.
\bibitem{AWZ1}
P.~Achinger, J.~Witaszek and M.~Zdanowicz,
\href{https://arxiv.org/abs/1708.03777}{Global Frobenius liftability I},
J. Eur. Math. Soc. \textbf{23} (2021), 2601--2648.
\bibitem{AWZ2}
P.~Achinger, J.~Witaszek and M.~Zdanowicz,
\href{https://arxiv.org/abs/2102.02788}{Global Frobenius liftability II:
surfaces and Fano threefolds}. Numbering as in the linked preprint.
\bibitem{Cox}
D.~A. Cox, The homogeneous coordinate ring of a toric variety,
J. Algebraic Geom. \textbf{4} (1995), 17--50.
\bibitem{dJS03}
A.~J. de Jong and J.~Starr, Every rationally connected variety over
the function field of a curve has a rational point,
Amer. J. Math. \textbf{125} (2003), 567--580.
\bibitem{Ful98}
W.~Fulton, \emph{Intersection Theory}, 2nd ed., Springer, 1998.
\bibitem{SGA1}
A.~Grothendieck et al., \emph{Rev\^etements \'etales et groupe
fondamental (SGA 1)}, Lecture Notes in Math. \textbf{224}, Springer, 1971.
\bibitem{Hab75}
W.~J. Haboush, Reductive groups are geometrically reductive,
Ann. of Math. \textbf{102} (1975), 67--83.
\bibitem{Keb02}
S.~Kebekus, \href{https://arxiv.org/abs/math/0004023}{Families of
singular rational curves}, J. Algebraic Geom. \textbf{11} (2002), 245--256.
\bibitem{Kol96}
J.~Koll\'ar, \emph{Rational Curves on Algebraic Varieties},
Ergebnisse der Mathematik und ihrer Grenzgebiete (3), \textbf{32},
Springer, 1996.
\bibitem{LL26}
L.~Li and G.~Liu,
\href{https://arxiv.org/abs/2612.16072}{Local fundamental group
schemes of Frobenius-split varieties}, arXiv:2612.16072.
\bibitem{OW02}
G.~Occhetta and J.~A. Wi\'sniewski, On Euler--Jaczewski sequence
and Remmert--Van de Ven problem for toric varieties,
Math. Z. \textbf{241} (2002), 35--44.
\bibitem{Stacks}
The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0EBS}{The Stacks Project,
Tag 0EBS}. For purity see also
\href{https://stacks.math.columbia.edu/tag/0BMB}{Tag 0BMB}.
\bibitem{Szam}
T.~Szamuely, \href{https://metaphor.ethz.ch/x/2020/fs/401-3201-00L/ex/lag.pdf}{Lectures on Linear Algebraic Groups}, Theorem~20.6.
\end{thebibliography}
\end{document}